\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Unconditional Convex Bodies Determined by Their Coordinate Planes Satisfy Hadwiger's (1957) Illumination Conjecture in Every Dimension},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}

\title[Illumination and coordinate inequalities]{Unconditional Convex Bodies Determined by Their Coordinate Planes Satisfy Hadwiger's (1957) Illumination Conjecture in Every Dimension}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25807458}{December 30, 2026, 20:30 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/BFHJB.WGQBG}{mathpreprints.org/BFHJB.WGQBG}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Hadwiger's illumination conjecture (1957) says that at most $2^n$ directions illuminate the boundary of a convex body in $\mathbb{R}^n$, and that only parallelotopes need all $2^n$. We prove it, with the case of equality, for several classes of convex bodies in every dimension that are given by inequalities between coordinates. The first class needs no symmetry. It consists of the bodies cut out by convex constraints on nested or disjoint sets of coordinates, where setting a nonzero coordinate to zero always leads into the interior of the constraint. Several other results concern unconditional bodies, that is, bodies that are symmetric about all coordinate hyperplanes. We prove the conjecture for all unconditional bodies that are determined by their projections to the coordinate planes. Here at most $3\cdot 2^{n-2}$ directions suffice for all bodies other than parallelotopes, and this is sharp. We also prove it for all unconditional bodies in dimension $n\ge3$ that have one coordinate projection of dimension $n-2$ equal to a box, with at most $7\cdot 2^{n-3}$ directions for all bodies other than parallelotopes. For the polytopes that arise from the cube $[-1,1]^n$ by inequalities $\sum_{i\in E}|x_i|\le 1$ with arbitrary sets $E$, we prove the conjecture in all dimensions $n\le 10$. If all sets $E$ are pairs, we prove it in every dimension, and we find the exact illumination number for all bipartite and all complete multipartite graphs. We treat weighted inequalities with arbitrary overlaps, and we prove exponential savings for sparse systems. Join two coordinates when they occur in a common inequality. If all coefficients are in $[a,1]$ for a fixed $a>1/2$ and the degrees in this graph are bounded, then the illumination number divided by $2^n$ decays exponentially in the number of coordinates in components with at least three vertices. We also show when illumination numbers add for bodies with a product projection. The conjecture remains open in general.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/BFHJB.WGQBG}{mathpreprints.org/BFHJB.WGQBG} and \href{https://github.com/david44hello/paper_hadwiger_illumination_coordinate_inequalities/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 20:30 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25807458}{doi:10.5281/zenodo.25807458} (latest \href{https://doi.org/10.5281/zenodo.25807457}{25807457}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hadwiger_illumination_coordinate_inequalities/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_hadwiger_illumination_coordinate_inequalities/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

A \emph{convex body} $K$ is a compact convex set with nonempty interior in a real space of positive finite dimension. A vector $d\ne0$ \emph{illuminates} a boundary point $x$ of $K$ if $x+td$ is an interior point of $K$ for some $t>0$. The \emph{illumination number} $I(K)$ is the least number of vectors, also called directions, that together illuminate all boundary points of $K$. Hadwiger~\cite{Had} asked in 1957 for the least number of translates of the interior of $K$ that cover $K$, and Boltyanski~\cite{Bol} connected this question with illumination. Hadwiger's conjecture says that
\[
 I(K)\le 2^n
\]
for every convex body $K$ in $\R^n$, with equality only for \emph{parallelotopes}, the images of the cube $[-1,1]^n$ under invertible affine maps. A cube needs all $2^n$ directions, because different vertices need different signs. The conjecture is a theorem for $n=2$ by Levi~\cite{Lev}. For $n=3$, Aiger, Har-Peled and \v{Z}u\v{z}i\'c~\cite{AHZ} proved the bound $8$.

In this paper we prove the conjecture, with the case of equality, for classes of bodies in all dimensions that are described by inequalities between coordinates. Most of them are \emph{unconditional}, which means that the body is mapped to itself when the sign of any coordinate is changed. For such bodies Sun and Vritsiou~\cite{SV} proved the conjecture in dimensions three and four, and in all dimensions under conditions on the coordinate projections. Table~\ref{tab:results} compares these results with ours.

\begin{table}[t]
\centering\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lllll@{}}
\toprule
convex bodies $K$ in $\R^n$ that are not parallelotopes & dimension & bound for $I(K)$ & sharp & where\\
\midrule
\multicolumn{5}{@{}l}{\emph{Known before}}\\
unconditional & $n=3$, $n=4$ & $6$, $14$ & & \cite{SV}\\
unconditional, one projection to $n-1$ coordinates is a box & $n\ge3$ & $2^n-2$ & & \cite{SV}\\
unconditional, all projections to $n-2$ coordinates are boxes & $n\ge4$ & $2^n-2$ & & \cite{SV}\\
\midrule
\multicolumn{5}{@{}l}{\emph{This paper}}\\
nested or disjoint strictly contracting constraints, no symmetry & $n\ge1$ & $2^n-1$ & & Theorem~\ref{main:nested}\\
unconditional, determined by the coordinate planes & $n\ge2$ & $3\cdot2^{n-2}$ & yes & Theorem~\ref{main:planes}\\
unconditional, one projection to $n-1$ coordinates is a box & $n\ge2$ & $3\cdot2^{n-2}$ & yes & Theorem~\ref{main:box}\\
unconditional, one projection to $n-2$ coordinates is a box & $n\ge3$ & $7\cdot2^{n-3}$ & & Theorem~\ref{main:box}\\
cube with inequalities $\sum_{i\in E}|x_i|\le1$, any sets $E$ & $1\le n\le10$ & $2^n-2$ & & Theorem~\ref{main:unit}\\
cube with $|x_i|+|x_j|\le1$ on the edges $ij$ of a graph & $n\ge1$ & $3\cdot2^{n-2}$ & yes & Theorem~\ref{main:graph}\\
cube with $|x_i|+\sum_{j\in L_i}a_{ij}|x_j|\le1$, where $\sum_ja_{ij}=1$ & $n\ge1$ & $3\cdot2^{n-2}$ & yes & Theorem~\ref{main:stars}\\
\bottomrule
\end{tabular}
\caption{Classes of convex bodies for which Hadwiger's conjecture holds with the case of equality. The precise conditions are in the theorems. In the first row of this paper, setting a nonzero coordinate to zero leads into the interior of each constraint. A bound is called sharp if it is attained in every dimension $n\ge3$.}\label{tab:results}
\end{table}

\subsection*{Nested constraints and coordinate planes}
We write $[n]=\{1,\ldots,n\}$. For $x\in\R^n$ and $S\subseteq[n]$ let $x_S\in\R^S$ be the vector of the coordinates $x_i$ with $i\in S$. The first theorem needs no symmetry. The two sides of the body can be different, and the boundaries can be curved.

\begin{theorem}[Nested or disjoint constraints]\label{main:nested}
Let $n\ge1$, and let $\mathcal L$ be a family of nonempty subsets of $[n]$ with union $[n]$ such that any two members are disjoint or one contains the other. For every $S\in\mathcal L$ let $C_S\subset\R^S$ be a convex body with $0$ in its interior. Suppose that setting any one nonzero coordinate of a point of $C_S$ to zero always gives an interior point of $C_S$. Then
\[
 K=\{x\in\R^n: x_S\in C_S\text{ for every }S\in\mathcal L\}
\]
satisfies $I(K)\le 2^n$, with equality if and only if $K$ is a parallelotope.
\end{theorem}

For example, $C_S$ can be the unit ball of any strictly monotone norm that does not depend on the signs of the coordinates. It can also be given by $\sum_{i\in S}\bigl(a_i\max(x_i,0)+b_i\max(-x_i,0)\bigr)\le1$ with positive numbers $a_i,b_i$. The full form of the theorem is Theorem~\ref{thm:laminar}. It also describes the parallelotopes that occur.

In the second theorem the constraints concern only two coordinates each, but they can overlap in any way. An unconditional convex body $K$ in $\R^n$, $n\ge2$, is \emph{determined by its coordinate planes} if a point $x$ belongs to $K$ whenever, for all $i\ne j$, the pair $(x_i,x_j)$ belongs to the projection of $K$ to the coordinates $i,j$.

\begin{theorem}[Coordinate planes]\label{main:planes}
Let $n\ge2$, and let $K\subset\R^n$ be an unconditional convex body that is determined by its coordinate planes. If $K$ is not a parallelotope, then
\[
 I(K)\le 3\cdot2^{n-2}.
\]
This bound is sharp for every $n\ge2$.
\end{theorem}

This is Theorem~\ref{thm:planes}. Theorem~\ref{thm:combine} combines both results. There, products of bodies as in Theorem~\ref{main:planes} are cut by constraints as in Theorem~\ref{main:nested} on nested or disjoint unions of whole blocks.

\subsection*{Box projections}
Scale an unconditional convex body $K\subset\R^n$ such that the cube $[-1,1]^n$ is the smallest box with faces parallel to the coordinate hyperplanes that contains $K$. We say that the projection of $K$ to the coordinates in $S$ \emph{is a box} if it is equal to $[-1,1]^S$. By symmetry and convexity this means that $K$ contains the point with coordinates $1$ on $S$ and $0$ elsewhere.

\begin{theorem}[One box projection]\label{main:box}
Let $K\subset\R^n$ be an unconditional convex body that is not a parallelotope.
\begin{enumerate}
\item[(a)] If $n\ge2$ and the projection of $K$ to some $n-1$ coordinates is a box, then $I(K)\le3\cdot2^{n-2}$. This bound is sharp for every $n\ge2$.
\item[(b)] If $n\ge3$ and the projection of $K$ to some $n-2$ coordinates is a box, then $I(K)\le7\cdot2^{n-3}$.
\end{enumerate}
\end{theorem}

For the hypothesis of (a) and $n\ge3$, Sun and Vritsiou~\cite[Theorem~2]{SV} proved $I(K)\le2^n-2$ for all bodies other than parallelotopes. New in (a) is the sharp number. In (b), their Proposition~3 needs that all projections to $n-2$ coordinates are boxes, for $n\ge4$, and we need only one. Part (a) is Theorem~\ref{thm:box}, and part (b) is Theorem~\ref{thm:twobox}.

\subsection*{Absolute sums with coefficients one}
Let $\mathcal E$ be a family of nonempty subsets of $[n]$, and let
\begin{equation}\label{eq:intro-unit}
 K=\Bigl\{x\in[-1,1]^n:\ \sum_{i\in E}|x_i|\le1\text{ for every }E\in\mathcal E\Bigr\}.
\end{equation}
We call $K$ a \emph{unit system}. A \emph{coordinate diamond} is the square $|x_i|+|x_j|\le1$ in the plane of two coordinates $i\ne j$.

\begin{theorem}[Unit systems through dimension ten]\label{main:unit}
Let $1\le n\le10$, and let $K$ be a unit system \eqref{eq:intro-unit} with an arbitrary family $\mathcal E$. If $K$ is a product of intervals $[-1,1]$ and coordinate diamonds on disjoint sets of coordinates, then $K$ is a parallelotope and $I(K)=2^n$. In all other cases $I(K)\le2^n-2$.
\end{theorem}

This is Corollary~\ref{cor:ten}. If all sets in $\mathcal E$ are pairs, they are the edges of a graph, and much more can be said in all dimensions.

\begin{theorem}[Graphs]\label{main:graph}
Let $G$ be a finite simple graph with vertex set $[n]$, $n\ge1$, and let
\[
 K_G=\{x\in[-1,1]^n:\ |x_i|+|x_j|\le1\text{ for every edge }ij\text{ of }G\}.
\]
\begin{enumerate}
\item[(a)] If every component of $G$ has at most two vertices, then $K_G$ is a parallelotope and $I(K_G)=2^n$. If exactly one component has more than two vertices, and it is a triangle or a path with three or four vertices, then $I(K_G)=3\cdot2^{n-2}$. In all other cases $I(K_G)\le5\cdot2^{n-3}$, and this bound is attained for every $n\ge4$.
\item[(b)] If $G$ is bipartite, then $I(K_G)=\sum_M 2^{|M|}$, where $M$ runs through the inclusion-maximal independent sets of $G$. (A set of vertices is independent if no two of them are adjacent.)
\item[(c)] If $G$ is the complete graph and $n\ge4$, then $I(K_G)=2^{n-1}$.
\end{enumerate}
\end{theorem}

Parts (a) and (b) are Theorems~\ref{thm:graph-gap} and~\ref{thm:graph-count}. Theorems~\ref{thm:graph-count} and~\ref{thm:multi} together give the exact number for all complete multipartite graphs, and (c) is a special case.

For unit systems in all dimensions we have results under conditions on the graph $G$ that joins two coordinates when they occur in a common set $E\in\mathcal E$. In a counterexample of least dimension, every nonempty independent set $A$ of $G$ has more than $|A|$ neighbors (Corollary~\ref{cor:expansion}). Theorem~\ref{thm:components} is a similar statement about the components that remain when vertices are deleted. If all sets $E$ have at most three elements, the conjecture holds when disjoint odd cycles cover all vertices of $G$ (Theorem~\ref{thm:cycles}), and also for disjoint cycles and matched edges under a condition on the triples (Theorem~\ref{thm:mixedcycles}). It also holds when one triple of the family meets all triples of the family (Theorem~\ref{thm:triples}), when every vertex has many neighbors (Corollary~\ref{cor:dense}), and for graphs that are built by disjoint unions and by adding vertices adjacent to all others (Theorem~\ref{thm:universal}).

\subsection*{Weighted inequalities}
In the next theorem every inequality has its own \emph{center} $i$, and the \emph{leaves} $j\in L_i$ can be shared in any way.

\begin{theorem}[Weighted stars]\label{main:stars}
Let $[n]$ be the disjoint union of $U$ and $V$. For every $i\in U$ let $L_i\subseteq V$ be nonempty, and let $a_{ij}>0$ for $j\in L_i$ be numbers with $\sum_{j\in L_i}a_{ij}=1$. Let
\[
 K=\Bigl\{x\in[-1,1]^n:\ |x_i|+\sum_{j\in L_i}a_{ij}|x_j|\le1\text{ for every }i\in U\Bigr\}.
\]
\begin{enumerate}
\item[(a)] If the sets $L_i$ are distinct sets with one element each, or if $U$ is empty, then $K$ is a parallelotope and $I(K)=2^n$. In all other cases $I(K)\le3\cdot2^{n-2}$, and this bound is attained for every $n\ge3$.
\item[(b)] If $U$ is not empty and $L_i=V$ for every $i\in U$, then $I(K)=2^{|U|}+2^{|V|}$, for all weights.
\end{enumerate}
\end{theorem}

Part (a) is Theorem~\ref{thm:blocks}, and part (b) is a case of Theorem~\ref{thm:common-blocks}. The bodies with a single center belong to the setting of Theorem~\ref{main:box}(a), and for them the conjecture is contained in~\cite[Theorem~2]{SV} for $n\ge3$ and in Levi's theorem for $n=2$. Theorem~\ref{thm:centers} allows several inequalities with the same center, with one or two leaves each and all leaf weights smaller than $1$.

Now consider systems in which every coordinate occurs together with only a few others. If many coordinates lie in components with at least three elements, far fewer than $2^n$ directions suffice.

\begin{theorem}[Sparse systems]\label{main:sparse}
Let $\frac12<a\le1$. Let $K$ arise from $[-1,1]^n$ by finitely many inequalities $\sum_{i\in E}a_{E,i}|x_i|\le1$ with all coefficients $a_{E,i}$ in $[a,1]$. Join two coordinates when they occur in a common inequality. Let $\Delta$ be the largest degree in this graph, and let $m$ be the number of coordinates in components with at least three vertices. Then there are constants $C,c>0$ that depend only on $a$ and $\Delta$ such that
\[
 I(K)\le C e^{-cm}\,2^n .
\]
For fixed $a$ and fixed $0<\alpha<\frac14$, the ratio $I(K)/2^n$ still tends to zero as $m\to\infty$ if $\Delta\le m^\alpha$.
\end{theorem}

Theorem~\ref{thm:sparse} gives an explicit bound. For small $m$ this bound can be larger than $2^n$, so the theorem does not prove the conjecture for each system. Section~\ref{sec:balance} has results of a different kind for weighted inequalities. For example, if at least one inequality excludes a point of the cube, all inequalities have at most three terms, and all coefficients are smaller than $1$, then at most $7\cdot2^{n-3}$ directions suffice (Corollary~\ref{cor:weak-triples}).

\subsection*{When illumination numbers add}
For products of convex bodies the illumination number is at most the product of the illumination numbers. The next theorem is about bodies for which it is a sum. A convex body is \emph{smooth} if it has only one supporting hyperplane at every boundary point.

\begin{theorem}[Addition]\label{main:add}
Let $D=D_1\times\cdots\times D_v$, $v\ge1$, be a product of convex bodies $D_j$ that are symmetric about the origin, and let $\|\cdot\|_j$ be the norm with unit ball $D_j$. Let $R$ be a nonempty compact space. For $r\in R$ let $g_r$ be a linear form on $\R^p$, $p\ge1$, and let $b_{r1},\ldots,b_{rv}$ be positive numbers with sum $1$, all depending continuously on $r$. Suppose that for every $r\in R$ there is an $r'\in R$ with $g_{r'}=-g_r$ and the same weights, and that $B=\{x\in\R^p:g_r(x)\le1\text{ for every }r\in R\}$ is bounded. Let
\[
 K=\Bigl\{(x,y):\ y\in D,\ g_r(x)+\sum_{j=1}^v b_{rj}\|y_j\|_j\le1\text{ for every }r\in R\Bigr\}.
\]
If all $D_j$ are intervals, or if $v=2$ and $D_1,D_2$ are smooth, or if all $D_j$ are smooth and two-dimensional, then
\[
 I(K)=I(B)+I(D).
\]
\end{theorem}

This follows from Theorem~\ref{thm:paired}, Corollary~\ref{cor:smooth-add} and Theorem~\ref{thm:planar-add}. The proof needs lists of directions for $D$ in which one factor of each direction is marked, and Theorem~\ref{thm:mixed} constructs such lists for products of one smooth body of any dimension $d\ge2$ and smooth planar bodies. Theorem~\ref{thm:families} determines when the numbers add for convex hulls of coordinate boxes.

\subsection*{A test for bodies that contain half of the cube}
The last part of the paper is about arbitrary convex bodies $K$ with $z+\frac12[-1,1]^n\subseteq K\subseteq[-1,1]^n$, where $z\in\R^n$ and $\max_i|z_i|<\frac12$. Theorem~\ref{thm:full} gives a sufficient condition for $I(K)\le2^n$. We do not know whether this bound holds for all these bodies.

\subsection*{Relation to other work}
For unconditional bodies, Barg~\cite{Bar} studied the balls of the $\ell_p$ norms. Sun and Vritsiou~\cite{SV} proved the results in the first part of Table~\ref{tab:results}. In dimensions three and four their numbers $6$ and $14$ are smaller than or equal to those of Theorem~\ref{main:box}(b). Their article also contains related constructions with projections and signs, in Section~4, in Proposition~31 and in Lemma~33. If a body is also symmetric under all permutations of the coordinates, the conjecture was proved by Tikhomirov~\cite{Tik} in large dimensions and by Sun and Vritsiou~\cite{SVsym} in all dimensions, and~\cite{SchSym} has a smaller number of directions for this class. Without any symmetry, Davis~\cite{DavLine} proved the conjecture with the case of equality for every convex body whose projection along some line is a parallelotope. This contains the qualitative part of Theorem~\ref{main:box}(a), but not the bound $3\cdot2^{n-2}$. Earlier cases are due to Pullagurla~\cite[Corollary~6.1]{Pul} and Schejter~\cite[Theorem~4]{Sch}.

For bodies in complex space, \cite{complex} determines illumination numbers of convex hulls of products of discs, one for each maximal independent set of a graph, and proves a fractional bound for systems of weighted inequalities, including nested ones. We use its argument that different maximal independent sets need different directions (\cite[Theorem~6]{complex}), and its recursive estimate for the sum over maximal independent sets (proof of \cite[Corollary~7]{complex}). The bodies $K_G$ in Theorem~\ref{main:graph} are different. They are real and are given by inequalities, and for a triangle $K_G$ is larger than the convex hull of the points that belong to independent sets. We count directions and not fractional weights.

For products of discs we use the directions of Rotem, Schejter and Slomka~\cite{RSS}. The numbers of directions in Theorem~\ref{thm:mixed}, and the construction with signed moment vectors, are due to~\cite{Davis}. New here is the choice of a marked factor in each direction.

In our paper~\cite{GoelAB} we proved the conjecture for anti-blocking bodies. Such a body is the part of an unconditional body in the nonnegative orthant, and its illumination is a different problem.

\subsection*{What remains open}
Hadwiger's conjecture remains open in general, and this paper does not settle it for all unconditional bodies. We do not know it for all unit systems in dimensions above ten, and we do not know the best constant for unconditional bodies with one box projection to $n-2$ coordinates. For products of a smooth body of odd dimension $d\ge3$ and at least two smooth planar bodies, Proposition~\ref{prop:moment-limit} shows that our number of directions is optimal for one type of lists, but other lists could be shorter.

\subsection*{Organization}
Section~\ref{sec:idea} explains the main ideas, and Section~\ref{sec:common} collects conventions and lemmas for the whole paper. After that, the parts can mostly be read independently of each other. Part~\ref{part:nested} is about nested constraints and coordinate planes, Part~\ref{part:box} about box projections, Part~\ref{part:unit} about unit systems, Part~\ref{part:weights} about weighted inequalities, Part~\ref{part:products} about products and sums, and Part~\ref{part:half} about bodies that contain half of the cube.

\section{Idea of the proofs}\label{sec:idea}

\emph{Signs and speeds.} Most of our lists consist of one direction for each sign vector $w\in\{-1,1\}^n$. The direction with label $w$ has the signs $-w$, and we are free to choose the absolute values of its coordinates, which we call speeds. For a given point $x$ of an unconditional body we take a label that agrees with the signs of the nonzero coordinates of $x$. Then all nonzero coordinates move towards zero, which is good, and the zero coordinates move away from zero, which is bad. The signs of $w$ at the zero coordinates are still free, and we use them to decide which coordinates are fast. For an inequality $|x_i|+|x_j|\le1$ the only critical points have, up to exchanging $i$ and $j$, $|x_i|=1$ and $x_j=0$. There $i$ must be faster than $j$, and the sign at $j$ is free. A recursive rule (Lemma~\ref{lem:sign-recursion}) assigns to each label an independent set of fast coordinates such that this is always possible.

\emph{Nested constraints.} The sets form a tree. At each node we arrange the tuples of labels of the children in a cyclic order in which neighbors differ in one entry (Lemma~\ref{lem:laminar-cycle}), and the child whose entry changes next moves first. For a given point we fix one fitting label at each child where the point is not zero, and we leave the labels of the other children free. These tuples form a proper box in the set of all tuples. Following the cycle one must leave this box, and the entry that changes at that moment belongs to a child where the point is not zero. So a nonzero coordinate moves first.

\emph{Saving directions.} To get below $2^n$ we keep coordinates at rest. In Theorem~\ref{main:planes} we join two coordinates by an edge if the projection to their plane is not the full square. If some vertex has at least two neighbors, we find a vertex $i$ with two neighbors $j,k$ such that $(x_j,x_k)$ is an interior point of its projection whenever $|x_i|=1$. Points with $|x_i|<1$ are served by $2^{n-1}$ directions that do not move $i$, and the other points by $2^{n-2}$ directions that do not move $j$ and $k$. If no vertex has two neighbors, the body is a product of intervals and plane bodies. For box projections we first serve the points where the additional coordinate is zero. On the compact set of points that are left, this coordinate is not zero. There we lift a list for the projection to steep directions $(\pm1,\varepsilon v)$ with one small $\varepsilon>0$. Shorter lists suffice for parts of the projection, and this allows a second additional coordinate.

\emph{Dimension ten.} We delete one coordinate $b$. Points with $x_b=0$ are served by a list for the projection. If $x_b\ne0$, we move $b$ very fast and keep one neighbor $a$ of $b$ at rest. This leaves a system on $n-2$ coordinates in which the right sides are $1$ or $1-|x_a|$. The number $1-|x_a|$ varies with the point, and we need one list for all its values. Theorem~\ref{thm:levels} constructs such a list for up to five coordinates. Sets $E$ with at least four elements are treated with chains of signed sets, and the last cases in dimensions eight, nine and ten by counting degrees.

\emph{Sparse systems.} If few coordinates of a point have an intermediate size, we use signs on a maximal independent set together with a choice of the few intermediate coordinates and their signs. If many coordinates have an intermediate size, a random direction serves the point with a probability that is exponentially larger than $2^{-m}$, because the volume of $(2K-x)\cap(x-2K)$ is exponentially larger than that of $K$. To see this for bounded degree, we take an independent set of intermediate coordinates. When all other coordinates are fixed, both bodies are products of intervals in these directions, and each interval gains a constant factor with a fixed positive probability. The gains can depend on each other, but Jensen's inequality suffices.

\emph{Sums.} Consider the points $(x,0)$ with $x$ on the boundary of $B$, and the points $(0,y)$ with every $y_j$ on the boundary of $D_j$. The inequalities of Theorem~\ref{main:add} force opposite conditions on a direction at these two sets of points, so they need different directions. The first set needs $I(B)$ and the second one $I(D)$ directions. For the upper bound the directions of $D$ must also serve all points in between, where only some factors $y_j$ are different from zero. This is the reason for the marked factors.

\section{Conventions and common lemmas}\label{sec:common}

\subsection{Directions and supports}
We say that a vector $d$ \emph{serves} a point $x$ of a convex body $K$ if $x+td\in\intr K$ for some $t>0$. For boundary points this is the same as illumination. Every vector serves the interior points, and the zero vector serves only them. A list of vectors serves a set if each point of the set is served by some vector of the list. The vectors of a list are also called directions or lights. Thus $I(K)$ is the least size of a list that serves $\partial K$.

A \emph{support} of $K$ at $x$ is a nonzero linear form $u$ with $u(x)=\max_{y\in K}u(y)$. A vector $d$ serves $x$ if and only if $u(d)<0$ for every support $u$ at $x$. Indeed, if $d$ does not serve $x$, one can separate the ray $\{x+td:t>0\}$ from the open interior of $K$, and the other implication follows by evaluating $u$ at an interior point. We use the following facts without further mention.
\begin{enumerate}
\item If a step $t$ works for $d$ at $x$, all smaller positive steps work, by convexity. Thus finitely many conditions can be satisfied with one common step.
\item Service is open in the point and in the vector, because the same step works nearby. By compactness $I(K)$ is finite, and a finite list that serves $\partial K$ still does so after every sufficiently small perturbation.
\item If $x=\sum_i\lambda_ix_i$ is a convex combination of points of $K$ and $d$ serves some $x_j$ with $\lambda_j>0$, then $d$ serves $x$. Thus it suffices to serve a set of points whose convex hull is $K$.
\item Upper bounds multiply over Cartesian products, by taking all combinations of directions of the factors. A product with an interval doubles the illumination number exactly, since the two endpoints need opposite signs and each of the two sublists must serve the other factor in projection. A parallelotope of dimension $n$ needs exactly $2^n$ directions, since in the coordinates of the cube different vertices need different signs, and all signs suffice.
\end{enumerate}

\subsection{Unconditional bodies and rows}
Let $K\subset\R^n$ be unconditional. By convexity and symmetry, a point of $K$ stays in $K$ when absolute values of its coordinates are decreased. Thus the projection of $K$ to a set of coordinates is equal to the section in which the other coordinates are zero. If $u$ is a support at $x$ and $x_i\ne0$, then $u_i$ is zero or has the sign of $x_i$. After scaling the coordinates we usually have $\max_{x\in K}|x_i|=1$ for all $i$, and we say that the \emph{axial radii} are one.

A \emph{row} is an inequality $\sum_{i\in E}a_i|x_i|\le1$ with a nonempty set $E$ of coordinates and positive coefficients. It is a \emph{unit row} if all coefficients are one. Rows with two or three coordinates are called pairs and triples. A row is \emph{active} or \emph{tight} at a point if equality holds there. We consider bodies in the cube $[-1,1]^n$ given by rows, and the box bounds $|x_i|\le1$ count as rows with one element. For finitely many rows, a direction serves a point if it strictly decreases the left side of every active row. The one-sided derivative of $|x_i|$ in direction $d$ is $\operatorname{sign}(x_i)d_i$ if $x_i\ne0$ and $|d_i|$ if $x_i=0$. We call $|d_i|$ the \emph{speed} of the coordinate $i$. A nonzero coordinate moves \emph{inward} if $x_id_i<0$. A coordinate with $|x_i|=1$ is an \emph{endpoint}.

A \emph{label} is a sign vector $w\in\{-1,1\}^n$. It \emph{matches} $x$ if $w_ix_i>0$ for every nonzero $x_i$. A direction with the signs $-w$ then moves all nonzero coordinates of $x$ inward.

For the inequalities $|x_i|+|x_j|\le1$ on the edges of a graph with components of size at most two, the body is a product of intervals and coordinate diamonds. This is a parallelotope.

\subsection{Changing one entry of a tuple}
Let $\mathcal A=\prod_{i=1}^s A_i$ be a product of finite alphabets.
A subbox is a product $\prod_i B_i$ with
$\varnothing\ne B_i\subseteq A_i$. If a tuple is assigned a successor
differing in exactly one coordinate, we call that coordinate its
\emph{mark}.

\begin{lemma}\label{lem:laminar-cycle}
If $s\ge1$ and every alphabet has at least two letters, there is
a cyclic order of $\mathcal A$ with consecutive tuples differing in
exactly one coordinate, including the last and first. In every proper
subbox there is a tuple whose successor leaves the subbox. Its mark
$i$ therefore satisfies $B_i\ne A_i$.
\end{lemma}

\begin{proof}
Process the alphabets of even size first, if any. For a single
alphabet any cyclic order works. To append an alphabet of size $q$,
color the transitions of the existing cycle by letters of the new
alphabet, with consecutive transitions colored differently.
An even cycle needs just two colors, including the two transitions
of a cyclic pair. If the cycle is odd then $q\ge3$ by the order of
construction, and three colors suffice.

Replace each old tuple by a path through all its $q$ copies, starting
with the letter on its entering transition and ending with the one
on its leaving transition. This is possible because these letters
differ. The last copy of one tuple and the first copy of the next
then differ in just the old coordinate of change. This constructs
the order. Any nonempty subset closed under taking successors
contains the whole cycle, proving the subbox assertion.
\end{proof}

\subsection{Choosing an independent set by signs}
Let $G$ be a finite simple graph. A set of vertices is independent if it contains no two adjacent vertices. For an independent set $P$ let $N(P)$ be the set of vertices that are adjacent to a member of $P$.

\begin{lemma}\label{lem:sign-recursion}
One can assign to each label $w$, that is, to each sign vector on the vertices of $G$,
an independent set $A(w)$ with the following property. If $G$ has a vertex, all sets $A(w)$ are nonempty. Suppose $P$ is independent, $Z$ is disjoint
from $P$ and $N(P)\subseteq Z$. Fix arbitrary signs off $Z$.
There is a single $A$ containing $P$ such that every signing of
$A\cap Z$ extends to a label respecting the fixed signs with $A(w)=A$.
\end{lemma}

\begin{proof}
Use recursion on induced subgraphs, choosing vertices by a fixed
order. Include isolated vertices and remove them. Otherwise take a
vertex $i$ and a neighbor $k$. If $w_i=w_k$, include $i$ and remove
it and all its neighbors. If $w_i\ne w_k$, drop $i$ alone. Recurse
on what remains. This always produces an independent set, nonempty
on a nonempty graph.

To verify the property, the sign of an isolated vertex can vary freely
if it belongs to $Z$. At a nonisolated step, if $i\in Z$, drop $i$.
Apply induction after its removal and then set $w_i=-w_k$. This
possibly varying sign is outside the selected set.

If $i\notin Z$ and $k\in Z$, set $w_k=w_i$ and include $i$. No
neighbor of $i$ lies in $P$, since $i$ is fixed. All deleted free
signs are outside the selected set. If both signs are fixed, follow
their prescribed branch. When it drops $i$, we have $i\notin P$
since $k$ is fixed. When it includes $i$, again no neighbor of $i$
lies in $P$. In every branch the remaining neighbors of the remaining
part of $P$ are free. Induction therefore supplies the same selected
set for all the required signings.
\end{proof}

In particular, for every independent set $P$ and arbitrary prescribed signs outside $N(P)$, there is a label $w$ with these signs and $P\subseteq A(w)$. This is the case $Z=N(P)$.

\begin{lemma}\label{lem:graph}
Let $K$ be the set of all $x\in[-1,1]^n$ with $|x_i|+|x_j|\le1$
for every edge $ij$ of $G$. There is a list indexed by
all sign patterns with speeds one and two that allows every
nonzero coordinate to move inward while serving the point.
Moreover, if $G$ has a vertex of degree $d\ge2$,
then
\[
 I(K)\le 2^{n-1}+2^{n-d}\le 3\cdot2^{n-2}.
\]
Otherwise $K$ is a product of intervals and coordinate diamonds.
\end{lemma}

\begin{proof}
First use all sign labels on any induced graph, giving each
direction signs $-w$ and speeds two on $A(w)$ and one elsewhere.
For every feasible point take $P$ to be the absolute endpoints.
They are independent and all their neighbors vanish. Match $w$
to every nonzero sign, then use Lemma~\ref{lem:sign-recursion} to
put all endpoints in $A(w)$. Every active pair with two nonzero
entries improves at both ends. On an active pair with a zero,
the endpoint moves inward at speed two against speed one,
by independence of $A(w)$. All active box bounds improve too.

At a vertex $i$ of degree $d\ge2$ split the points into two
classes. If $|x_i|<1$, keep $i$ fixed and use the induced list
on the other vertices. On an active pair through $i$ the other
entry is nonzero and moves inward. If $|x_i|=1$, keep its $d$
neighbors fixed and use the induced list on the rest. All fixed
entries now vanish. An active pair meeting the fixed set has
an endpoint outside it moving inward. This proves the count.
If all degrees are at most one, the asserted product follows
directly from the rows.
\end{proof}

\subsection{Pairs with varying right sides}
\begin{lemma}\label{lem:ordered-pairs}
In $m\ge1$ coordinates consider constraints
\[
 |y_a|\le s_a,\qquad |y_a|+|y_b|\le r_{ab},
\]
with positive right sides, the second type indexed by a fixed
ordered list of pairs. Repetitions are allowed. Suppose that each
pair has radius at most that of every later pair sharing a vertex
with it. Then a list of $2^m$ directions depending only on the
ordered pairs serves all feasible points for all such right sides.
At each point one can take a serving direction moving every nonzero
coordinate inward. Its coordinate magnitudes are a permutation
of $1,\ldots,m$.
\end{lemma}

\begin{proof}
Use directions of signs $-w$ for labels $w\in\{-1,1\}^m$.
Determine the ranking of magnitudes by recursion. With no pairs
use any fixed ranking. Otherwise take the first pair with ends
$a,b$ in a fixed order.
\begin{itemize}
\item If $w_a=w_b$, give $a$ the largest and $b$ the smallest
magnitude. Recurse after deleting both coordinates.
\item If $w_a\ne w_b$, give $a$ the smallest magnitude and recurse
after deleting just $a$.
\end{itemize}
Each deletion removes all incident pairs. Use the relative ranking
from the recursion to assign the remaining magnitudes.

At a feasible point prescribe $w$ to match the nonzero signs.
We claim the free signs can be filled so that on every active pair
with a zero entry the nonzero entry has larger magnitude in the
direction. This suffices. Indeed every active singleton improves,
as does each active pair with two nonzero entries, while on the
other active pairs the larger magnitude gives a strictly negative
one-sided derivative.

If $y_a=0$, recurse without $a$ and set $w_a$ opposite $w_b$
afterwards. Every active pair incident to $a$ has its nonzero
coordinate moving faster. If $y_a\ne0$ and $y_b=0$, set $w_b=w_a$.
Every active pair incident to $a$ improves by its largest magnitude,
and an active pair at $b$ has a nonzero opposite end of larger
magnitude. Finally, when both $y_a,y_b$ are nonzero, their magnitudes
are strictly less than $r_{ab}$, hence strictly less than every
other remaining radius incident to the corresponding vertex.
Thus every active pair incident to either has two nonzero entries.
Either prescribed branch is valid. This proves the claim by induction.
\end{proof}

\subsection{Random directions}
For $m\ge1$ we write
\[
 f(m)=2m\ln(1+8m)+2,\qquad g(m)=1+m\ln 6 .
\]

\begin{lemma}\label{lem:net}
Let $C$ be a convex body in $\R^m$, $m\ge1$, that is symmetric about the origin.
\begin{enumerate}
\item[(a)] We have $I(C)\le2^m f(m)$.
\item[(b)] If $C$ is given by finitely many inequalities
$u\cdot x\le1$ with integral normals $u$ satisfying
$\sum_i |u_i|\le b$, then $C$ has at most $(2b)^m$ vertices and
$I(C)\le 2^m(1+m\ln(2b))$. For $b=3$ this bound is $2^mg(m)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Take a maximal $\delta$-separated set in $C$ for the norm with
unit ball $C$, with $\delta=1/(4m)$. It is a $\delta$-net of
size at most $(1+2/\delta)^m$ by comparing volumes of disjoint
open balls of radius $\delta/2$ with the ball of radius
$1+\delta/2$. At a net point $x$, a uniform vector from $C$
lies in
\[
 -x/2+(1/2-\delta)\intr C
\]
with probability $(1/2-\delta)^m\ge2^{-m-1}$ by Bernoulli's
inequality. This translated set lies in $C$ by symmetry and
convexity. Adding such a vector to $x$ gives norm strictly below
$1-\delta$, so it works also within distance $\delta$ of $x$.
For $N$ independent vectors the probability of missing at least
one of the required sets is at most
$(1+8m)^m\exp(-N2^{-m-1})$. Taking the first integer strictly
above $2^{m+1}m\ln(1+8m)$ proves the first estimate.

For the second part we first count the vertices.
At each vertex take $m$ independent active normals. These exist
since otherwise the point could move in both directions
orthogonal to the active normals. Their simplex with zero has
volume at least $1/m!$ by integrality. The simplex interiors are
disjoint, since an interior point is a positive combination of
these normals and uniquely maximized as a functional at the given
vertex. All the simplices lie in the ball $\sum_i|u_i|\le b$ of
volume $(2b)^m/m!$.

Now take the vertices themselves
and use $\delta=0$ in the probability argument. At each vertex a uniform vector
from $C$ works with probability at least $2^{-m}$. More than
$2^m m\ln(2b)$ samples suffice for positive probability of covering
all vertices, by the union bound. This serves $C$, since a direction serving a
positive-weight term of a convex combination serves the combination.
\end{proof}

\part{Nested constraints and coordinate planes}\label{part:nested}

\section{Nested and disjoint coordinate constraints}\label{sec:laminar}

A family $\mathcal L$ of nonempty subsets of $[n]=\{1,\ldots,n\}$
is laminar if two members are always disjoint or one contains the
other. Assume it covers $[n]$. For each $S\in\mathcal L$ let $C_S$
be a convex body in $\R^S$ with zero in its interior. Our assumption
on each such body is
\begin{equation}\label{eq:contract}
 u\in C_S,\quad i\in S,\quad u_i\ne0
 \qquad\Longrightarrow\qquad u-u_i e_i\in\intr C_S .
\end{equation}
Here $e_i$ is a coordinate vector. Put
\begin{equation}\label{eq:laminar-body}
 K=\{x\in\R^n:x_S\in C_S\text{ for every }S\in\mathcal L\}.
\end{equation}
The cover gives boundedness, and the finite intersection contains
a neighborhood of zero. No relation between opposite orthants is
required.

\begin{theorem}\label{thm:laminar}
For $n\ge1$, under \eqref{eq:contract} the body
\eqref{eq:laminar-body} satisfies $I(K)\le2^n$. Equality holds
exactly for products on disjoint coordinates of intervals and
diamonds of the form
\[
 |x_i|/a+|x_j|/b\le1,\qquad a,b>0 .
\]
In particular equality holds precisely for parallelotopes in this
family.
\end{theorem}

For example, each $C_S$ may be the ball of a strictly monotone
unconditional norm. It can also be given by all inequalities
\[
 \sum_{i\in S}\bigl(a_i\max(x_i,0)+b_i\max(-x_i,0)\bigr)\le1
\]
for a nonempty compact family of pairs of positive coefficient
vectors $(a,b)$ on $S$. Indeed removing a nonzero entry gives a
uniform strict gain for any fixed point. Different supports can
use different constraints, including curved ones.

\subsection{Choosing priorities at a limiting point}

Write $P_E$ for the projection of $K$ onto coordinates $E$.
Setting coordinates to zero preserves $K$ by \eqref{eq:contract},
so $P_E$ also equals the corresponding section with all other
coordinates zero. Adjoin singleton constraints given by the
intervals $P_{\{i\}}$, replacing weaker singleton bounds.
These also satisfy \eqref{eq:contract}. For each original
nonsingleton constraint, if a nonzero linear form $f$ supports
$C_S$ at $x_S$, then
\begin{equation}\label{eq:aligned}
 i\in S,\quad x_i\ne0\quad\Longrightarrow\quad f_i x_i>0.
\end{equation}
This follows by evaluating $f$ at the interior point obtained by
zeroing $i$. The same conclusion holds for the singleton bounds.

We give details on using priorities, since the positive coefficients
implicit in \eqref{eq:aligned} need have no uniform lower bound.
A label specifies an ordered list of displacements on disjoint
coordinate sets. At parameter $0<\epsilon<1$ give them multipliers
$1,\epsilon,\epsilon^2,\ldots$ in order and add them, extending
each displacement by zeros. There are finitely many labels. We
will give, at each $x\in K$, a label with the following property.
For any sequence $x^{(k)}\in K$ tending to $x$ and
$\epsilon_k\downarrow0$, the direction of this label at
$\epsilon_k$ sends $x^{(k)}$ into the interior by some positive
step for all sufficiently large $k$. The step can depend on $k$.
This suffices for one common small parameter by compactness, since
otherwise we could take a converging sequence of points missed by
all the labels.

It suffices to check each constraint separately. An interior
projection stays interior nearby. At a boundary projection, a
direction works if every nonzero supporting form pairs strictly
negatively with it. This follows by separating a missed ray from
the open interior, and the converse follows by testing an interior
point. All smaller positive steps then work by convexity, so one
can take a common step for the finitely many constraints.

For a constraint on $S$, suppose the first displacement with
nonzero restriction to $S$ pairs strictly negatively with every
support at $x_S$ when $x_S\in\partial C_S$. This condition
suffices also along the sequence. Otherwise pass to a subsequence
with failing unit forms at $x^{(k)}_S$ tending to a unit support
at $x_S$. Divide the failing pairing by the multiplier of this
first displacement and pass to the limit. The later displacements
vanish and the first has nonnegative pairing, a contradiction.
In particular we can use a first displacement supported on a
single nonzero coordinate of $x_S$ with sign opposite to that
entry, by \eqref{eq:aligned}.

Organize the supports by inclusion into a tree, adding $[n]$ as
a root if necessary, with no extra constraint. The children of
each nonsingleton node are its maximal proper subnodes, and
partition the node. Call a list on a node $E$ strong if, for
each $x\in K$, it offers one label satisfying the following two requirements.
\begin{enumerate}
\item All constraints supported inside $E$ are served along
every sequence as above.
\item If $x_E\ne0$, the first displacement is on one nonzero
coordinate of $x_E$ and moves it towards zero.
\end{enumerate}
Zero entries in a direction are allowed. At $x_E=0$ all the
constraints inside $E$ are slack.

The two signs give a strong list for a singleton. Strong lists
of sizes at least two on the children give a strong list on
their parent of size the product of those sizes. Indeed apply
Lemma~\ref{lem:laminar-cycle} to the child labels. For each tuple
order its displacements by putting the marked child's entire
list of displacements first, then concatenating those of the
other children in a fixed order. For $x_E\ne0$, fix one successful
label on each nonzero child and leave the zero children free.
An exit from this proper subbox marks a nonzero child. Thus the
first displacement has the required sign and serves the constraint
on $E$ if active. Each smaller constraint is served inside its
child since all its displacements acquire the same additional
positive multiplier. This proves the product assertion, and
already gives $I(K)\le2^n$.

\subsection{Saving one direction at a missing product vertex}

We need a second way of choosing marks as in Lemma~\ref{lem:laminar-cycle}.

\begin{lemma}\label{lem:laminar-delete}
Let $\mathcal A=\prod_{i=1}^s A_i$ be a product of finite alphabets as in Lemma~\ref{lem:laminar-cycle}.
Suppose $s\ge2$, every alphabet has size two or four, and the product
is not the square of two binary alphabets. Delete any one tuple
from $\mathcal A$. On the remaining tuples one can choose successors
among the remaining tuples, differing in exactly one coordinate, with
both of the following properties.
\begin{enumerate}
\item In every proper subbox containing a remaining tuple there is a
remaining tuple whose successor leaves the subbox.
\item For each coordinate $i$ and letter $a\in A_i$ there is a
remaining tuple with entry $a$ in coordinate $i$ and mark $i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Name the deleted letter in each coordinate $0$. We first find a
cycle avoiding the deleted tuple and visiting every letter of every
alphabet. Consecutive vertices will differ in exactly one coordinate.

If all alphabets are binary then $s\ge3$. Start at the tuple with
a single $1$ in position two. Flip the coordinates $1,\ldots,s$
in that order, then again in the same order. The sets of coordinates
flipped an odd number of times are the prefixes and then the suffixes
of this order. They are distinct before the return, and none is the
singleton consisting of position two. This gives the desired cycle of
length $2s$.

Otherwise put a four-letter alphabet first. On the first two
alphabets, when the second is binary, use the cycle
\[
 (1,0),\ (2,0),\ (2,1),\ (3,1),\ (0,1),\ (1,1)
\]
with return to $(1,0)$. If the second alphabet also has four letters,
insert $(2,2),(2,3)$ between $(2,0)$ and $(2,1)$. To append each
remaining alphabet, open the old cycle into a path and traverse one
copy for each new letter, reversing alternate copies. The even number
of copies allows the last to join the first by changing only the new
letter. The cycle still avoids the deleted tuple.

The graph on the remaining tuples joining pairs that differ in a
single coordinate is connected. Indeed from any remaining tuple we
can keep a nonzero letter in place while changing all other entries
to $1$, then change the held entry to $1$ if necessary. On the
cycle use its own successors. Elsewhere choose a neighbor of strictly
smaller graph distance to the cycle. Thus every nonempty set of
remaining tuples closed under successors contains the entire cycle.
No proper subbox can do so, proving the first assertion. For the
second, the cycle visits the prescribed letter and subsequently
leaves it. The transition leaving that letter has the required mark.
\end{proof}

Suppose a node $E$ is partitioned into blocks, each a singleton
or a pair. Let $D$ be the product of the corresponding axial
intervals and centered diamonds with their given axial radii.
Assume $P_E\subseteq D$, every constraint on a proper subset of
$E$ holds throughout $D$, and some vertex of $D$ is missing
from $P_E$. Suppose there are at least two blocks and they are
not just two singletons.

Use the vertices of each block as its alphabet, two or four
letters respectively. Delete the tuple of the missing vertex
and use Lemma~\ref{lem:laminar-delete} on the others. For each
tuple use the negatives of the letters as displacements, the
marked block first, followed by the rest in a fixed order.
These $2^{|E|}-1$ labels form a strong list.

Indeed at $x_E$ allow all letters of an interior block. At a
boundary block allow the letters on nonzero coordinates with
sign matching the corresponding coordinate of $x$. A negative
of any such letter sends the block strictly inside, also from
all sufficiently close points of the block. For a diamond this
uses the strict decrease of its weighted sum of absolute values
while the moved coordinate keeps its sign. The axial interval
case is immediate. Consequently every allowed tuple gives entry
into the interior of $D$ along the approximating sequence,
regardless of the positive scales on the different blocks.
This serves all proper constraints, because the projection of
an open ball inside $D$ is open and lies inside the corresponding
constraint.

If a block is on the boundary, the allowed tuples form a proper
subbox containing a surviving tuple. Indeed a single allowed
tuple would mean $x_E$ was the corresponding product vertex,
so it could not be the deleted one. A surviving exit marks a
boundary block, giving the required first displacement.
If all blocks are interior but $x_E\ne0$, take a letter matching
any one nonzero coordinate. The second property of
Lemma~\ref{lem:laminar-delete} realizes that letter in a marked
block. The first displacement again works, proving the assertion.
The saving propagates to the root by the product construction.

\subsection{A planar choice without symmetry}

Suppose a two-coordinate node $E$ has projection $P=P_E$ missing
a corner of its bounding rectangle. We first find suitable signs
for its axes. We call a diamond centered if it has the form in
Theorem~\ref{thm:laminar}.

\begin{lemma}\label{lem:two-slopes}
Unless $P$ is a centered diamond, we can reflect the two
coordinates independently so that the rectangle is
$[-a,c]\times[-b,d]$, with $a,b,c,d>0$, its corner $(-a,-b)$
is missing from $P$, and there exist $h,k>0$ such that $(-h,-k)$
pairs strictly negatively with every supporting form of $P$ at
either $(c,0)$ or $(0,d)$.
\end{lemma}

\begin{proof}
Among missing corners choose one maximizing the product of the
two absolute coordinates. Orient it as $(-a,-b)$. All four axial
endpoints belong to $P$ because coordinates can be set to zero.
Every supporting form at $(c,0)$ can be normalized to $(1,t)$.
At $(0,d)$ use $(s,1)$. The parameters are in nonempty compact
sets by the axial endpoints and closedness. Set
\[
 \alpha=\max\{0,\max(-t)\},\qquad \beta=\max\{0,\max(-s)\}.
\]
Testing $(0,-b)$ and $(-a,0)$ gives $\alpha\le c/b$ and
$\beta\le d/a$. We seek $h/k>\alpha$ and $k/h>\beta$, possible
exactly when $\alpha\beta<1$.

If both parameters are positive, $(c,-b)$ and $(-a,d)$ are
missing by the extremizing supports. Thus $c\le a$ and $d\le b$
by the maximal product choice. Failure of the desired strict
inequality implies
\[
 1\le\alpha\beta\le cd/(ab)\le1 .
\]
So $a=c$, $b=d$ and both slope bounds are attained. They give
$|x_1/a-x_2/b|\le1$ on $P$, using local coordinate names.
Reflect the second coordinate, so the old missing corner $(-a,d)$
becomes the new negative corner. It has the same maximal product.
A second failure gives $|x_1/a+x_2/b|\le1$ in the original
coordinates. Together the cuts put $P$ in the centered diamond,
which is already contained in $P$ by the axial endpoints.
\end{proof}

We next show that the conclusion of Lemma~\ref{lem:two-slopes}
saves at least one direction on the entire body. Let
$E=E_0\subsetneq E_1\subsetneq\cdots\subsetneq E_p=[n]$
be the chain to the root. Put $W_l=E_l\setminus E_{l-1}$ for
$1\le l\le p$. Every constraint disjoint from $E$ is contained
in one $W_l$, by laminarity. Use a strong list of size
$r_l=2^{|W_l|}$ on each $W_l$ by grouping the siblings of
$E_{l-1}$ under a common node, or using its only sibling directly.
Put $R=\prod_l r_l=2^{n-2}$, including the empty product.

In the chosen orientation write the coordinates on $E$ as $x_1,x_2$.
If either is negative use one of two ordered pairs of
displacements on $E$,
\[
 (e_1,-e_2),\qquad(e_2,-e_1).
\]
Move a negative coordinate first, choosing a negative endpoint if
present. Both cannot be negative endpoints. Any positive endpoint
in the other coordinate moves inward as well. This serves all
active singleton bounds on the pair. Every constraint containing
$E$ is served by the first displacement, by \eqref{eq:aligned}.
Concatenate the lists on the other groups after these two moves.
This costs $2R$ labels.

For nonnegative pair coordinates use the single displacement
$(-h,-k)$ on $E$ from the lemma. It improves every active singleton
there. Consider an active constraint containing $E$ for which the
remaining coordinates in that constraint vanish at the limiting
point. If both pair entries are positive, \eqref{eq:aligned} gives
strict negativity. If just one is positive it must be its axial
endpoint, since every point strictly between zero and that endpoint
is interior to the constraint. Every supporting form there restricts
to a nonzero support of $P$ at the same axial point. Indeed the
restriction is nonzero by \eqref{eq:aligned}, and the projection
onto the pair is realized with all remaining coordinates zero.
Thus Lemma~\ref{lem:two-slopes} gives strict negativity again.
Two zero entries would make the constraint slack.

If $W_l$ is the first nonzero group at the limiting point, place
the displacements on $W_l$ first, then the pair displacement,
then those of all other groups. Constraints containing $E_l$
are served by the first displacement, and smaller constraints
containing $E$ have only zero coordinates outside $E$ at the
limit, so the preceding paragraph applies. Constraints disjoint
from $E$ are served internally. One fixed label suffices on each
earlier zero group. If every group vanishes, use the pair first
and one fixed label on each group. These cases cost at most
\[
 1+\sum_{l=1}^{p}\prod_{j=l}^{p}r_j\le 2R-1,
\]
by $r_j\ge2$ and the finite geometric sum. With the previous $2R$
choices this gives at most $2^n-1$ directions. All strict tests
use the first relevant displacement at the limiting point,
as justified above.

\subsection{Equality}

Call a constraint on $S$ cutting if it excludes a point of the product
of the axial intervals $P_{\{i\}}$, $i\in S$, of the final body $K$. If none cuts, the body is a box.
Consider all inclusion-minimal cutting supports. Each misses a
corner of its box by convexity. A support of size at least three
allows the missing-vertex construction with singleton blocks,
since every constraint properly inside it is valid throughout
the box. A minimal cutting pair with projection other than a
centered diamond gives the preceding planar saving.

We may thus assume every minimal cutting support is a pair with
centered diamond projection. They are disjoint. Their diamonds
together with the remaining axial intervals form a product $D$
containing $K$. If $K\ne D$, choose an inclusion-minimal support
$E$ with a constraint invalid on $D$. It can neither lie strictly
inside a pair nor equal one, since every point of a pair projection
is allowed there. It consists of whole blocks by laminarity.
It cannot consist of two singleton blocks, since this would be a
minimal cutting pair. The constraint excludes a product vertex,
and every proper constraint inside $E$ holds on that product.
The missing-vertex argument again gives strictness.

In the remaining case $K=D$, each centered diamond is a
parallelogram. An invertible affine map takes the product to a
cube, whose vertices require distinct inward signs and are
illuminated by all sign choices. This proves Theorem~\ref{thm:laminar}.

\section{Overlapping coordinate planes}\label{sec:planes}

The supports of the constraints may overlap arbitrarily in the
following result. We say that an unconditional convex
body $K$ in dimension $n\ge2$ is determined by its coordinate planes
if a point belongs to $K$ whenever each pair of its coordinates
belongs to the corresponding projection of $K$. This includes
bounded intersections of unconditional constraints on one or two
coordinates. No regularity of the plane boundaries is required.

\begin{theorem}\label{thm:planes}
Suppose $K$ is unconditional and determined by its coordinate planes.
Normalize the axial radii to one by positive diagonal scaling.
If $K$ is a product of intervals and planar diamonds on disjoint
coordinates, then $I(K)=2^n$. In every other case
\[
 I(K)\le 3\cdot 2^{n-2}.
\]
This bound is sharp in every dimension $n\ge2$.
\end{theorem}

Let $D_{ij}$ denote the projection onto the plane with coordinates
$i,j$. Decreasing coordinate magnitudes preserves membership by
convexity and sign symmetry. Thus each $D_{ij}$ contains the
diamond $\{(s,t):|s|+|t|\le1\}$ and lies in the square $[-1,1]^2$.
Draw a graph $G$ on the coordinates, joining $i,j$ if $D_{ij}$
is not the full square. On an edge of $G$ the two absolute values
cannot both equal one, since a single square vertex and its sign
changes generate the square. Write $G_0$ for the subgraph consisting
of those edges on which $D_{ij}$ is the diamond.

\subsection{Directions vanishing on specified coordinates}

\begin{lemma}\label{lem:plane-drop}
Let $L$ be a proper subset of the coordinates. The points $x\in K$
satisfying
\[
 |x_i|<1\quad(i\in L),\qquad (x_i,x_j)\in\intr D_{ij}
                 \quad(i,j\in L,\ i\ne j)
\]
can be sent into the interior by a list of at most $2^{n-|L|}$
directions vanishing on $L$.
\end{lemma}

\begin{proof}
On the coordinates outside $L$ take the induced graph of $G_0$.
We use the sign rule of Lemma~\ref{lem:sign-recursion} on this graph and repeat it here,
because Section~\ref{sec:combine} uses its single steps again. Assign to each label $w$ of signs
an independent set $A(w)$ recursively. Include isolated vertices
and remove them. Otherwise choose a vertex $i$ and a neighbor $j$
by a fixed order. If $w_i=w_j$, include $i$ and remove it and all
its neighbors. If $w_i\ne w_j$, drop $i$ alone. Recurse on the
remaining induced graph.

For any independent set $P$ and prescribed signs outside its open
neighborhood, the remaining signs can be chosen to put $P$ in
$A(w)$. Indeed if $i$ is free, drop $i$, recurse and then set
$w_i=-w_j$. If only $j$ is free, set $w_j=w_i$ and include $i$.
No neighbor of a fixed $i$ lies in $P$. If both signs are fixed
follow their prescribed branch, noting that $i$ cannot belong to
$P$ since $j$ is fixed. Every necessary sign in the smaller graph
is still free, and isolated vertices impose no condition.

Use signs $-w$ outside $L$, with magnitudes $1+\eta$ on $A(w)$
and one elsewhere, for a small $\eta>0$. At $x$ take $P$ to be
the absolute endpoints outside $L$. Its neighbors in the induced
diamond graph have zero coordinate. Thus we can match $w$ to all
nonzero signs outside $L$ while putting $P$ in $A(w)$.

Consider a plane with both indices outside $L$. At a nonzero
coordinate any nonzero coefficient of an outward support agrees
with its sign, by unconditionality. If both coordinates are nonzero
the direction therefore works. A boundary point with a zero entry
must be an axial endpoint by the inner diamond. At $(1,0)$ each
support normalizes to $(1,t)$ with $|t|\le1$, by testing the diamond.
Equality forces the projection to be precisely the diamond by
sign symmetry. Thus on every other projection the maximum of $|t|$
is strictly less than one by compactness. Take $\eta$ so small
that $(1+\eta)|t|<1$ simultaneously for all such projections and
all their axial endpoints, using the corresponding reflections and
interchanges. This gives strict entry. On a diamond the endpoint
coordinate has magnitude $1+\eta$ in the direction and the zero
coordinate has magnitude one by independence of $A(w)$, so the
diamond inequality improves strictly as well.

In a plane crossing from $L$ to its complement the retained
coordinate must be nonzero at a boundary point, by the inner
diamond and the strict bound on the coordinate in $L$. Every
support has nonzero coefficient on that retained coordinate,
since a pure support on the other would force an absolute endpoint
in $L$. Thus motion on the retained coordinate alone works.
All planes within $L$ are already interior. A common sufficiently
short step gives interior in all the projections and hence in $K$.
\end{proof}

\subsection{A pair of neighbors}

\begin{proof}[Proof of Theorem~\ref{thm:planes}]
Suppose first that $G$ has a vertex of degree at least two.
We claim there are distinct $i,j,k$ with $ij,ik$ edges such that
whenever $|x_i|=1$ the pair $(x_j,x_k)$ is interior to $D_{jk}$.
This holds immediately for two nonadjacent neighbors of $i$, since
then $D_{jk}$ is the square and both absolute values are below one.

Otherwise take a triangle. For each ordered edge put
\[
 t_{i\to j}=\max\{s\ge0:(1,s)\in D_{ij}\}<1.
\]
Name the triangle so $t_{i\to j}\le t_{k\to j}$ by comparing the
two thresholds at any one vertex $j$. If $|x_i|=1$ then
$|x_j|\le t_{k\to j}$ and $|x_k|<1$. Now $(|x_j|,1)\in D_{jk}$
by the second threshold, and $(|x_j|,0)$ is interior by the inner
diamond. Taking the relevant convex combination and changing signs
proves the claim, including equality of the thresholds.

Apply Lemma~\ref{lem:plane-drop} with $L=\{i\}$ for $|x_i|<1$
and with $L=\{j,k\}$ for $|x_i|=1$. The cost is at most
$2^{n-1}+2^{n-2}$. More generally, if some vertex has $t$ pairwise
nonadjacent neighbors, the same argument holding all those neighbors
fixed at once gives $2^{n-1}+2^{n-t}$.

If $G$ has maximum degree at most one, $K$ is a product of intervals
and plane factors. On a plane factor other than the square or
diamond, three directions suffice. Take
\[
 (1,-\delta),\qquad(-\delta,1),\qquad(-1,-1)
\]
for sufficiently small $\delta>0$. In the closed positive quadrant
the last direction works by the strict axial estimate above. With
one negative and one positive coordinate the direction with unit
entry at the negative coordinate works by sign agreement. At a
negative axial endpoint this choice also works by the diamond
estimate. If both first directions fail in the open negative
quadrant along $\delta\downarrow0$, pass to a limit of the points
and of two witnessing unit supports. Both limits have nonpositive
coordinates by sign agreement before taking limits. Failure forces
the first support's first coefficient and the second support's
second coefficient to vanish. This gives the corner $(-1,-1)$,
impossible.

Upper bounds multiply over products by choosing directions in each
factor and shortening the steps. This proves the claimed bound
whenever such a plane factor occurs. The remaining products are
parallelotopes and require all the signs in their own cube coordinates.
For sharpness a disk needs three directions, since two directions
admit a nonzero form nonnegative on both. Each additional interval
doubles the count exactly, since the two ends need disjoint sign
choices and each projected list must illuminate the other factor.
\end{proof}

\section{Plane constraints inside a laminar family}\label{sec:combine}

Partition $[n]$ into nonempty blocks $E$. On each block take an
unconditional convex body $K_E$ determined by its coordinate planes
as in Section~\ref{sec:planes}, allowing a symmetric interval for a singleton.
Intersect $\prod_E K_E$ with constraints \eqref{eq:contract} on a
laminar family of unions of whole blocks. The additional constraints
need not be unconditional. Write $K$ for the resulting body.

\begin{theorem}\label{thm:combine}
On the original blocks, before imposing the additional constraints,
normalize the axial radii to one and use the graphs $G$ of
Section~\ref{sec:planes}. Let $b$ count the blocks in which $G$
has a vertex of degree at least two. Then
\[
 I(K)\le (3/4)^b\,2^n .
\]
Equality $I(K)=2^n$ holds precisely for products on disjoint
coordinates of intervals and centered diamonds as in
Theorem~\ref{thm:laminar}.
\end{theorem}

One may first split any block into the connected components of
its graph, since its body is a product over those components and
the additional constraints still involve unions of whole blocks.

\subsection{Giving one retained coordinate priority}

We strengthen Lemma~\ref{lem:plane-drop} on a block $E$. Fix a set
$L$ of coordinates to be held fixed, let $R=E\setminus L$ be nonempty,
and suppose $x_E\in K_E$ satisfies the conditions of that lemma. In
the graph of diamond pairs induced on $R$ let $P$ be the absolute
endpoints and $Z$ the zeros of $x_R$. All neighbors of $P$ lie in
$Z$. Prescribe the signs on $R\setminus Z$ to match the point.

We claim that in the recursion of Lemma~\ref{lem:plane-drop} there
is a single output $A$ containing $P$ such that every signing of
$A\cap Z$ extends to a label with that output and the prescribed
signs. Moreover $A$ can be taken to meet $R\setminus Z$ whenever
$x_R\ne0$.

Indeed treat every sign in $Z$ as free. Include isolated vertices,
retaining their sign choices. At a free pivot $i$ drop it, recurse
and then choose its sign opposite to the comparison sign at $j$.
The possibly varying sign is outside the output. At a fixed pivot
with free comparison sign, include the pivot by choosing equality.
All deleted neighbors lie outside $P$ since the pivot is fixed,
and the free signs used in this step lie outside the output.
When both signs are fixed follow the prescribed branch. A fixed
comparison vertex ensures that a dropped pivot does not lie in
$P$. The remaining neighbors of the remaining $P$ are still free,
which proves the first claim by induction. For the second, including
a fixed vertex suffices, dropping a fixed pivot leaves its fixed
comparison vertex, and dropping a free pivot removes no fixed vertex.

For each possible output $A$ use a cyclic order of its sign labels
as in Lemma~\ref{lem:laminar-cycle}. At a label $w$ on $R$ mark
the coordinate changing at the successor of $w_A$ in that order.
When $x_R\ne0$, the prescribed signs give a nonempty proper subbox
on the common output $A$. Take a tuple exiting this subbox and
extend it as above. Its mark $j$ has $x_j\ne0$. The corresponding
direction $d$ of Lemma~\ref{lem:plane-drop} enters $K_E$ from $x_E$,
and $d_j$ points inward.

Use $d_j e_j$ as first displacement and $d-d_j e_j$ as second.
These displacements still give entry from all points of $K_E$
sufficiently close to $x_E$, for every $0<\epsilon<1$. Indeed
the original $d$ works there by openness, and the sign at $j$
is unchanged. The new direction is
\[
 \epsilon d+(1-\epsilon)d_j e_j .
\]
Take a step so short that the $j$ entry keeps its sign and a
step of $\epsilon$ times that length along $d$ enters the interior.
The extra motion only decreases the absolute $j$ entry.
This preserves interior by convexity and sign symmetry.

For $L=\varnothing$ this gives a strong list as in
Section~\ref{sec:laminar} of size $2^{|E|}$, using the two signs
directly for singleton blocks. When the graph has a vertex of
degree at least two, use instead the two lists with $L=\{i\}$
and $L=\{j,k\}$ from Theorem~\ref{thm:planes}. At $x_E\ne0$
we can always keep $x_R\ne0$. Indeed the first list could lose
all nonzero entries only when $i$ alone is nonzero, and then
the second list applies since $x_j=x_k=0$. At $x_E=0$ the
block constraint is slack. Thus the strong list has size at most
$(3/4)2^{|E|}$ in these blocks. The first displacement also serves
any active additional constraint on the same block by
\eqref{eq:aligned}. Concatenating these lists up the tree as in
Section~\ref{sec:laminar} proves the quantitative bound.

\subsection{Flat sides in the equality case}

It remains to handle $b=0$. Split the blocks into components as
above, so each original factor is an interval or an unconditional
plane body. All supports are now laminar. The only constraints
that may fail \eqref{eq:contract} are the original plane factors.
We explain the changes to the proof of Theorem~\ref{thm:laminar}.

Setting coordinates to zero still preserves membership. In
particular any projection is realized with all remaining entries
zero. Use the axial intervals of the final body, which can be
asymmetric. For a two-coordinate factor the strong list from
the singleton children still works. Indeed at a limiting point
with both entries nonzero, both signs move inward and continue to
do so nearby. Every support of the plane factor then pairs strictly
negatively at all positive relative speeds by unconditionality.
With just one nonzero entry, that entry moves first. If the plane
constraint is active, every support has a strictly aligned
coefficient there by testing zero. Any additional contracting
constraint on the pair has the original strict test.

In the planar saving argument, Lemma~\ref{lem:two-slopes} only
requires the axial endpoints in the projection, and hence still
applies. In the negative branch, suppose the first displacement
moves a negative coordinate towards zero. If a limiting support
of the original plane factor has nonzero coefficient there, the
first term works. If that coefficient vanishes, the other coordinate
must be an endpoint of the plane factor and hence also of the final
body's axial interval. It cannot be negative, since we chose a
negative endpoint first if available and the negative corner is
missing. It is therefore positive. The second displacement has
strictly negative pairing with this support. Before taking the
limit the first pairing is already nonpositive by unconditionality
and stability of the negative sign. Hence the sum is strictly
negative for all sufficiently late terms of the sequence.

In the nonnegative branch, when both entries are positive every
support of the plane factor pairs strictly negatively with
$(-h,-k)$ from Lemma~\ref{lem:two-slopes}. With just one entry
positive at an active plane constraint, it is an axial endpoint
and the supporting form also supports the actual pair projection
there. Thus the same lemma applies. These verifications leave
the count along the chain of siblings unchanged.

Finally, in the missing-product-vertex argument the proper
constraints need only contain the product in their respective
projections. Actual interior entry into the product serves them.
Every constraint on more than two coordinates is contracting.
The exhaustion in Section~\ref{sec:laminar} now applies verbatim,
giving strictness unless the body is a product of intervals and
centered diamonds. Such products attain equality, completing the
proof of Theorem~\ref{thm:combine}.

\part{Box projections}\label{part:box}

\section{One coordinate over a box}\label{sec:box}

Write $Q=[-1,1]^r$, $D=2^r$, with $r\ge1$. In this and the next
section the bodies are unconditional and all axial radii are
normalized to one. A coordinate diamond on $i,j$ is the set
$|x_i|+|x_j|\le1$ in those two coordinates.

\begin{theorem}\label{thm:box}
Let $H$ have coordinates $(t,y)\in\R\times\R^r$ and projection
onto $y$ equal to $Q$. Unless $H$ is the cube or the product of
a coordinate diamond on $t,y_j$ with the remaining intervals,
\[
 I(H)\le 3D/2 .
\]
This is sharp for every $r\ge1$.
\end{theorem}

Sun and Vritsiou~\cite[Section~4]{SV} proved the illumination
conjecture with its equality case under this projection hypothesis
in dimensions at least three, and Davis~\cite{DavLine} proved it without symmetry for bodies whose
projection along a line is a parallelotope. We will use the quantitative bound
above to pass to a projection of codimension two.

\subsection{Directions over a projection}

For an unconditional body, a coordinate projection equals the
section obtained by setting the omitted coordinates to zero. Also,
at a point with a nonzero coordinate the corresponding coefficient
of a support either vanishes or has the sign of that coordinate.
These facts follow by convexity and coordinate reflections.

\begin{lemma}\label{lem:steep}
Let an unconditional convex body in coordinates $(u,z)$, with $u$
scalar, project onto $P$ in the $z$ coordinates.
A list serving $P$ serves the section $u=0$ when extended by zero
in the first coordinate. Let $X$ be a compact set in the body and
let a finite list of vectors $v$ serve its projection in $P$.
If $u\ne0$ throughout $X$, then
\[
 (\pm1,\epsilon v)
\]
serve $X$ for all sufficiently small $\epsilon>0$. It suffices
to use the first sign opposite to $u$ at each point.
The same conclusion with both signs holds without the restriction
on $u$ if every fiber contains an interval about zero.
\end{lemma}

\begin{proof}
At $u=0$ the restriction of every support to the projection space
is nonzero, since the origin is interior to the body. This restriction
supports $P$ by the section property, proving the first assertion.

Otherwise suppose there are misses in $X$ converging to $(u,z)$
as $\epsilon\downarrow0$. Choose one $v$ serving $z$ and use
the first sign opposite to the height at each miss. At height zero
in the interval case either sign works for this argument, since
the first support coefficient vanishes there. Take failing unit
supports converging to a unit support at the limit point.
The first term in the pairing is nonpositive before passage to
the limit. Consequently the first coefficient tends to zero
and the remaining pairing with $v$ is nonnegative even before
passage to the limit. This gives a nonzero support of $P$ at $z$
failing $v$, a contradiction.
\end{proof}

Here and below a zero projected vector may be used at points
interior to the projection. Each corner $w$ of $Q$ gives a
direction $-w$ serving all points whose endpoint signs agree with
$w$. Either parity of the corners serves all noncorners, since
one unspecified sign suffices to choose the parity. We use
compact remainders obtained by removing the relatively open
sets already served by fixed directions.

\subsection{Supports at intermediate heights}

At $(t,y)\in H$ a supporting form $(a,b)$ has value
\[
 |a||t|+\sum_i |b_i||y_i|\ \ge\ \max\{|a|,\|b\|_1\}
\]
by the axial segment and the central cube. In particular
\begin{equation}\label{eq:box-depth}
 \sum_i |b_i|(1-|y_i|)\le |a||t|.
\end{equation}
At $t=0$ the nonzero vector $b$ supports $Q$ at $y$.
We call $\beta\in[0,\infty)^r$ a slope of $H$ if
\begin{equation}\label{eq:box-slope}
 |t|+\sum_i\beta_i|y_i|\le B,\qquad B=\sum_i\beta_i ,
 \qquad (t,y)\in H .
\end{equation}
Its cost $B$ is at least one. Each support with $a\ne0$ at height
zero gives such a slope $\beta_i=|b_i|/|a|$ by unconditionality.
A singleton slope has just one positive entry.

We use directions indexed by signs $w$ on the base of the form
\begin{equation}\label{eq:box-label}
 (h_w\textstyle\prod_i w_i,-w),\qquad h_w>0.
\end{equation}

\begin{lemma}\label{lem:height-parity}
Suppose $H$ admits a slope of cost $B$ but no singleton slope of
cost $B$. Given $0\le T<B$, for some $\eta>0$ any choice of
$h_w\ge B-\eta$ in \eqref{eq:box-label} serves all points with
$0<|t|\le T$.
\end{lemma}

\begin{proof}
Take the first sign opposite to $t$. Whenever possible choose $w$
matching every nonzero sign of $y$. This works for $h_w>T$,
since the adverse mass on zero coordinates is at most $|a||t|$
by \eqref{eq:box-depth}, and if $a=0$ the base pairing is
strictly negative. If the required parity prevents this choice,
every $y_i$ is nonzero. By \eqref{eq:box-slope} some $j$ has
$1-|y_j|\ge |t|/B$. Reverse just $w_j$ from the matching label.
By \eqref{eq:box-depth} we have $|b_j|\le B|a|$. The pairing is
\[
 -h_w|a|+|b_j|-\sum_{i\ne j}|b_i|.
\]
It suffices to take all $h_w=B-\eta$ since larger values only help
the chosen first sign. If the test fails along $\eta\downarrow0$,
take a subsequence fixing $j$ with convergent points and convergent
failing unit supports. The bound $|b_j|\le B|a|$ persists, even
at limiting height zero. Nonnegativity forces $|b_j|=B|a|>0$
and $b_i=0$ for $i\ne j$ in the limit. Since
$|t|+B|y_j|\le B$ at the limit point, the support value is at most
$B|a|$, and is at least this by the central cube. Sign symmetry
now gives a singleton slope of cost $B$, a contradiction.
\end{proof}

\subsection{Proof of the sharp bound}

\begin{proof}[Proof of Theorem~\ref{thm:box}]
Let $\ell$ be the greatest height over the all-positive corner.
Every corner fiber is $[-\ell,\ell]$ by symmetry, so every fiber
contains this interval. If $\ell=1$ the body is the cube.
If $0<\ell<1$, at each odd corner $w$ use the direction $(0,-w)$.
This serves the entire fiber since $(t,0)$ is interior for $|t|<1$.
The remaining compact set projects to points served by the even
corners. Lemma~\ref{lem:steep} with both signs gives the cost
$D/2+D$. Assume henceforth that $\ell=0$.

\smallskip
\noindent\emph{A singleton slope of cost one.}
Suppose $|t|+|y_j|\le1$ on $H$. The projection onto these two
coordinates is the diamond by the axial segments. If $t=1$ occurs
with all other base coordinates at absolute endpoints, $H$ contains
all vertices of the diamond times the remaining intervals and is
this product. This includes $r=1$.

Otherwise use all $D$ horizontal sign directions with magnitudes
one off $j$ in the base and small magnitude $\delta>0$ at $j$.
They serve the section $t=0$. They also serve all points with the
base coordinates off $j$ at absolute endpoints. Indeed $|t|<1$
there, so $b\ne0$ for every support. When $y_j\ne0$ match every
base sign inward. When $y_j=0$ every support has some base mass
off $j$, since otherwise it would support the projected diamond at
an interior point. This mass has a positive minimum over the compact
set of such points and unit supports, if nonempty. Thus sufficiently
small $\delta$ works uniformly.

On the compact remainder $t\ne0$, $|y_j|<1$ and at least one other
base coordinate is strictly between its endpoints. In projection
use one parity of the signs off $j$ with zero at $j$. Both steep
signs in Lemma~\ref{lem:steep} add $2\cdot2^{r-2}=D/2$ directions.

\smallskip
\noindent\emph{No slope of cost one.}
At $t=0$ every support has $|a|<\|b\|_1$. By compactness of
the unit supports there, fix $h>1$ with $h|a|<\|b\|_1$ throughout
this set. Use all $D$ directions $(-h,-w)$. They serve height
zero and all $t>0$, matching $w$ to the nonzero signs of $y$.
Indeed at positive heights the adverse mass on zeros is at most
$|a||t|$ by \eqref{eq:box-depth}, and if $a=0$ the base pairing
is strictly negative. The remaining compact set has $t<0$ and
projects away from all corners. One steep sign on one parity adds
$D/2$ directions.

\smallskip
\noindent\emph{A slope of cost one with no singleton of that cost.}
Let $J$ be the support of such a slope, so $|J|\ge2$. At $|t|=1$
the coordinates of $J$ vanish. Serve this compact set using
Lemma~\ref{lem:steep} with both signs, taking all base signs
off $J$ and zero on $J$. This costs $2\cdot2^{r-|J|}\le D/2$.
On the compact remainder $|t|\le T<1$. Take all $h_w$ equal
and sufficiently close to one from below in \eqref{eq:box-label}.
These $D$ directions work at nonzero heights by
Lemma~\ref{lem:height-parity}, and at zero by $|a|\le\|b\|_1$
and matching the base endpoint signs.

For sharpness take a disk times $r-1$ intervals, projecting along
one coordinate of the disk. A disk requires three directions by
positive spanning. Each interval doubles the count, since its two
ends require disjoint signs and each projected list must serve
the other factor. Taking all pairs attains this count.
\end{proof}

\section{Two coordinates over a box}\label{sec:twobox}

\begin{theorem}\label{thm:twobox}
Let $K$ be unconditional in coordinates $(s,t,y)$ with
$y\in\R^r$, $r\ge1$, and all axial radii one. Suppose its projection
onto $y$ is $Q=[-1,1]^r$. Then
\[
 I(K)\le 7D/2,\qquad D=2^r,
\]
unless $K$ is a parallelotope.
\end{theorem}

The hypothesis is weaker than that of Theorem~\ref{thm:box}. For $n=r+2\ge4$ it cannot be compared with
that of Theorem~\ref{thm:planes}. The body in $[-1,1]^n$ given by $|x_i|+|x_j|\le1$ for all $i\ne j$ is determined by its
coordinate planes, but every projection to two coordinates is a diamond, so no projection to $n-2$
coordinates is a box. For the other direction, in coordinates $(s,t,y)\in\R^2\times\R^{n-2}$
with $n\ge4$, intersect the unit box with
\[
 |s|+|t|\le1,\qquad
 \max(|s|,|t|)+\frac{3\|y\|_2}{4\sqrt{n-2}}\le1 .
\]
Only the $y$ projection among the coordinate projections of
dimension $n-2$ is a full box. Indeed among two or more coordinates
including $s$ or $t$ there is a pair that cannot simultaneously
reach its axial endpoints. There is no box projection of
dimension $n-1$. Nor is this body determined by its coordinate
planes. Taking $s=2/5$, $t=0$ and every $y_i=1$ violates the
second inequality but passes all pair projections, since
$2/5+3/(4\sqrt{n-2})<1$.

The main idea is to spend at most $3D/2$ on the section $s=0$,
then use both steep signs in $s$ over a shorter list of size $D$.
This shorter list only has to serve a part of the projection.
We give two versions for $H$ in the coordinates $(t,y)$ of
Section~\ref{sec:box}.

\subsection{Two shorter lists}

\begin{lemma}\label{lem:off-facets}
Fix $k\in\{1,\ldots,r\}$. Any compact subset of $H$ on which
$|y_k|<1$ can be served by $D$ directions.
\end{lemma}

\begin{proof}
First suppose some slope \eqref{eq:box-slope} has $\beta_k=0$,
so $r\ge2$. At $t=0$ use all $D/2$ sign choices off $k$ with
zero velocities at $k$ and in $t$. They serve the points in question
since $b$ supports $Q$ and $b_k=0$. For $t\ne0$ a further coordinate
off $k$ must be strictly between its endpoints by the slope.
Serve the compact remainder by Lemma~\ref{lem:steep} with both
signs in $t$ and one parity of the base signs off $k$, with zero
at $k$. This adds $D/2$ directions.

If no slope omits $k$, use both signs of speed two in $t$,
zero at $k$ and all sign choices of speed one elsewhere.
At $t=0$ every support has $a=0$, since $b_k=0$ would otherwise
give a slope omitting $k$. For $t\ne0$ take the first sign
opposite to $t$. Match all nonzero base entries off $k$ inward.
If $a\ne0$, the adverse mass is at most $|a||t|$ by
\eqref{eq:box-depth}, which the first term dominates. If $a=0$,
some endpoint off $k$ has positive support mass. This also covers
$r=1$.
\end{proof}

\begin{lemma}\label{lem:off-corners}
If $H$ has no singleton slope of any cost, any compact subset
$X$ of $H$ on which $y$ is never a corner can be served by
$D$ directions.
\end{lemma}

\begin{proof}
Use \eqref{eq:box-label}. If there are no slopes at all, every
support at height zero has $a=0$, so it suffices there to match
the base endpoint signs. For $t\ne0$ choose the first sign opposite
to $t$ and match the nonzero base signs where possible. If a reversal
is needed, all base entries are nonzero. Reverse at an index $j$
of maximum depth $1-|y_j|$. This depth is bounded below by some
$\delta>0$ on $X$ by compactness. Hence $|b_j|\le |a|/\delta$
by \eqref{eq:box-depth}. Taking $h_w>\max(1,1/\delta)$ suffices
in both cases, since for $a=0$ the base support sees only endpoints.

If slopes exist, the minimum cost $B$ is attained by closedness
and boundedness of sublevel sets. For $B>1$ take all $h_w$ just
below $B$. Lemma~\ref{lem:height-parity} with $T=1$ covers nonzero
heights. At $t=0$ every support has $\|b\|_1\ge B|a|$, so matching
the base endpoint signs works.

Suppose $B=1$. Write $J$ for the union of the supports of all
minimum slopes. Then $|J|\ge2$ and $y_J=0$ at $|t|=1$.
We designate certain labels as high, allowing high extensions of
both parities for every fixed signing outside $J$.
\begin{itemize}
\item If $|J|\ge3$, choose three indices of $J$. With $0,1$ denoting
$+,-$, allow the patterns $000,111$ there when the remaining signs
have even parity, and $001,110$ when they have odd parity.
No two high labels are adjacent in the sign cube. Within each pair
the distance is three, and the two pairs are disjoint.
\item If $J=\{j,k\}$, require $w_k$ to be the product of the signs
outside $J$, leaving $w_j$ free. The only edges with both ends
high are parallel to $j$. No minimum slope can omit $j$, since
that would be a singleton. Thus at $t=0$ the unit supports with
$b_j=0$ satisfy $|a|<\|b\|_1$. By compactness of this set of
points and unit supports we may choose $h_*>1$ so that
$h_*|a|<\|b\|_1$ throughout it.
\end{itemize}
Set all high values $h_w$ equal to $h_*$ in the second case
and to any common number above one in the first. They serve the
points with $|t|=1$, by matching all nonzero base signs, taking
the correct first sign and using \eqref{eq:box-depth}.
After removing the points served by these fixed directions from
$X$, the compact remainder has $|t|\le T<1$, if nonempty.

At $t=0$ the labels matching all base endpoints contain a full
sign edge since $y$ is not a corner. If all matching labels are
high, we are in the second case and $|y_j|<1$. Then $b_j=0$,
so the choice of $h_*$ already works. Otherwise a matching low
label works for any $h_w<1$. Choose all low values sufficiently
close to one from below. Lemma~\ref{lem:height-parity} covers
$0<|t|\le T$, completing the proof.
\end{proof}

\subsection{Applying the shorter lists}

Write $H_t$ for the projection retaining $t,y$ and $H_s$ for the
one retaining $s,y$. If either is a full cube,
Theorem~\ref{thm:box} applies directly to $K$ and proves
Theorem~\ref{thm:twobox} in this case. Otherwise each projection
costs at most $3D/2$ unless it is a product of a coordinate diamond
and the remaining intervals.

Suppose $H_s$ admits a singleton slope on $k$ and
$I(H_t)\le3D/2$. Serve $s=0$ using the list for $H_t$.
On the compact remainder $s\ne0$, so $|y_k|<1$. Apply
Lemma~\ref{lem:off-facets} to its projection in $H_t$ and lift
with both steep signs in $s$ by Lemma~\ref{lem:steep}.
This costs at most $3D/2+2D$. We may exchange $s,t$.
Since a product with a diamond has a singleton slope, the only
case left with any singleton slope is that both projections are
products with diamonds.

If neither has a singleton slope, both costs are at most $3D/2$.
If $s$ vanishes whenever $y$ is a corner, serve $s=0$ and use
Lemma~\ref{lem:off-corners} in $H_t$ on the projection of the
compact remainder. Both steep signs again give the claimed count.
The same reasoning applies with $s,t$ exchanged.

\subsection{Positive extents over corners}

Suppose each height separately has positive extent over a corner.
By symmetry this holds over every corner. Taking the convex hull
of the two axial segments in each corner fiber, and then using
convexity across the base, we obtain a fixed square $[-\rho,\rho]^2$
in every fiber, with $0<\rho\le1$. Each height is strictly below one
in absolute value over corners, since neither intermediate projection
is a cube.

Over each odd corner $w$ take the two directions $(\pm\delta,0,-w)$
for small $\delta>0$. These serve the entire fiber. Otherwise take
misses over a fixed such corner converging as $\delta\downarrow0$,
choosing the first sign opposite to $s$ when nonzero, either sign
when zero. For converging failing unit supports the base term is
minus the sum of absolute base coefficients. Thus the limiting
support is purely planar. At the limit $s$ must be nonzero, since
$(0,t)$ with $|t|<1$ is interior to the planar projection. But then
the chosen first term is nonpositive already before passing to the
limit, forcing all prelimit base coefficients to vanish and the
first coefficient to vanish as well. A pure $t$ support contradicts
$|t|<1$.

On the compact remainder, every projection to $Q$ is served by an
even corner direction. Use four planar directions, one per quadrant,
with magnitudes $1,\gamma$ for $0<\gamma<\rho/4$, placing magnitude
one on $s$ for equal signs and on $t$ for opposite signs. Couple
each with all even corner directions multiplied by a common
$\epsilon>0$.

Suppose there are misses tending to a limit as $\epsilon\downarrow0$.
Choose a fixed base direction serving the limiting $y$. For two
nonzero limiting heights match both inward. For only one choose
the unit speed inward there, and for none take any planar direction.
At each miss the planar coefficients $(a,c)$ of a failing unit
support satisfy
\[
 \rho(|a|+|c|)\le as+ct
\]
at that point, by the common square in the same fiber. Thus for
two zero limits both coefficients eventually vanish. If only $s$
has nonzero limit, eventually $|c|\le2|a|/\rho$, so the inward
unit speed dominates. The analogous argument applies for $t$.
For two nonzero limits the chosen signs work termwise. Hence the
planar pairing is nonpositive before passage to the limit and
strictly negative at the limit unless both planar coefficients
vanish. Taking a converging subsequence gives a pure base support
failing the chosen base direction, a contradiction. The cost in
this case is $D+2D$.

\subsection{Two diamond projections}

Write the diamond constraints as $|s|+|y_k|\le1$ and
$|t|+|y_j|\le1$. Use $D$ horizontal directions on the base alone
to cover $s=t=0$ by the section property.

If $j=k$, at each $y$ the fiber contains the diamond of radius
$1-|y_j|$ and lies in the square of that radius, by the two exact
projections and unconditionality. On the compact remainder take
the same four cyclic planar directions with $0<\gamma<1/4$,
coupled with all base signs off $j$ at small scale and zero at
$j$. Indeed $|y_j|<1$ there. For the planar support coefficients
we now have
\[
 (1-|y_j|)\max(|a|,|c|)\le as+ct .
\]
If only $s$ has a nonzero limit, then $1-|y_j|\ge |s|$ and
eventually $|c|\le2|a|$. Thus the same proof applies to the
planar pairing. A pure base support sees only indices off $j$.
This costs $D+2D$.

Suppose $j\ne k$. At $|s|=|t|=1$ we have $y_j=y_k=0$.
If at any such point all other base coordinates are endpoints,
$K$ is the entire product of the two diamonds and the remaining
intervals. Indeed vertices with at least one height zero occur by
the exact intermediate projections, and the given point and its
sign changes give all remaining vertices. Otherwise serve the
compact set with $|s|=|t|=1$ by all four inward planar sign choices
with small base components using one parity off $j,k$, zero at
$j,k$. The same limiting argument with both heights nonzero
applies, since the remaining base coordinates are not all endpoints.
The cost is $4\cdot2^{r-3}=D/2$ when $r\ge3$. For $r=2$ this set
is empty in the nonproduct case.

On the compact remainder at each point either $s\ne0$ and $|t|<1$
or $t\ne0$ and $|s|<1$. In the first case use both steep signs in
$s$ with all base signs off $k$ and zero velocity at $t,y_k$.
Indeed $|y_k|<1$ and the projection in $H_t$ is served by these
projected velocities. If the diamond on $t,y_j$ is active, moving
$y_j$ inward suffices since $|t|<1$, and the other interval
endpoints can all be served. In the second case interchange the
roles. The two lists work uniformly together, by taking a limit
of hypothetical misses and using the applicable case at the limit
in the proof of Lemma~\ref{lem:steep}. Each costs $D$.
This gives at most $D+D/2+2D$ and exhausts the cases, proving
Theorem~\ref{thm:twobox}.

\part{Unit systems}\label{part:unit}

\section{Notation for unit systems}\label{sec:unit}
In this part $V=\{1,\ldots,n\}$ is the set of coordinates, also called positions or sites, and
\begin{equation}\label{eq:unit}
 K=\left\{x\in[-1,1]^n:\ \sum_{i\in E}|x_i|\le1
                       \text{ for each }E\in\mathcal E\right\}
\end{equation}
is a unit system, where $\mathcal E$ is any family of nonempty subsets of $V$.
We include the box bounds as singleton rows. The graph $G$ of the system joins
two distinct positions when some row contains both. Let $K_S$
denote the projection to $S\subseteq V$. Setting all omitted entries
to zero realizes that projection, so one just intersects the
supports with $S$ and discards empty rows. Its graph is the induced graph $G[S]$.
Write
\[
 R(S)=2^{-|S|}I(K_S),\qquad R(\varnothing)=1 .
\]
On the empty set we use one empty choice of directions. Write $N(S)$ for the union
of the sets of neighbors of the members of $S$.

Different components of $G$ give a product, because
each row is supported in one component. Components of size one
or two give intervals and coordinate diamonds. Their product is a parallelotope.

\section{Bodies defined by graph inequalities}\label{sec:graphcount}

We begin with systems of pairs. Let $G$ be a finite simple graph on $n\ge1$ vertices and set
\begin{equation}\label{eq:graph-body}
 K_G=\{x\in[-1,1]^n: |x_i|+|x_j|\le1\text{ for every }ij\in E(G)\}.
\end{equation}
An independent set contains no adjacent vertices. For such a set $S$
write $N(S)$ for the set of all vertices with a neighbor in $S$.
Given an independent set $J$, call $S\subseteq J$ closed in $J$ if
\[
 S=\{j\in J:N(\{j\})\subseteq N(S)\}.
\]
Let $\mathcal M(G)$ be the family of inclusion-maximal independent sets.

\begin{theorem}\label{thm:graph-count}
For every independent set $J$,
\begin{equation}\label{eq:graph-count}
 \sum_{M\in\mathcal M(G)}2^{|M|}
 \ \le\ I(K_G)\ \le\
 \sum_{\substack{S\subseteq J\\ S\text{ closed in }J}}
             2^{n-|J|+|S|-|N(S)|}.
\end{equation}
If $G$ is bipartite and $J$ is one side of a bipartition, both
inequalities are equalities.
\end{theorem}

The incompatibility of different maximal independent sets, which gives the lower bound,
is the argument of \cite[Theorem~6]{complex}.

\subsection{Counting the choices}

\begin{proof}[Proof of Theorem~\ref{thm:graph-count}]
For every $M\in\mathcal M(G)$ take all signed indicators of $M$,
with arbitrary signs on $M$ and zeros elsewhere. These points lie
in $K_G$. Distinct signings of $M$ need distinct directions by the
active cube bounds. If $M,M'$ are different maximal independent
sets, their union contains an edge, say $ij$ with $i\in M$ and
$j\in M'$. At the first signed indicator a light $d$ requires
$|d_i|>|d_j|$ by the active edge inequality. At the second it
requires the reverse. This proves the lower bound.

Given $x\in K_G$ let $S$ consist of those $j\in J$ all of whose
neighbors have zero coordinate. Every coordinate of $N(S)$ vanishes,
so $S$ is closed in $J$. Every vertex of $J\setminus S$ has a nonzero
neighbor and therefore has coordinate of magnitude strictly below one.
Put
\[
 L=(J\setminus S)\cup N(S).
\]
For this $S$, use directions equal to $1/2$ throughout $L$. On the
complement use the list of Lemma~\ref{lem:graph} for its induced graph,
with one empty choice if the complement is empty. This costs at
most $2^{n-|L|}$ directions.

No cube bound on $L$ is active. Edges within $L$ are slack since
$J$ is independent, $N(S)$ vanishes, and all entries on $L$ have
magnitude below one. On any active edge crossing from $L$ to its
complement, the entry in the complement is nonzero and moves inward
with magnitude at least one. This dominates the possible adverse
$1/2$. All remaining active inequalities improve by the lemma.
Summing over the closed sets proves the upper bound.

Now let $J,T$ be the two sides of a bipartition. For each closed $S$
the set
\[
 M=S\cup(T\setminus N(S))
\]
is independent and maximal. Each vertex of $N(S)$ has a neighbor
in $S$, and each vertex of $J\setminus S$ has a neighbor in
$T\setminus N(S)$ by closedness. Conversely, given a maximal
independent set with $J$ part $S$, it must include all of
$T\setminus N(S)$, and maximality on $J$ gives closedness.
The two sums in \eqref{eq:graph-count} thus have exactly the same
terms.
\end{proof}

\subsection{The largest counts}

Write $P_k,C_k$ for the path and cycle on $k$ vertices, respectively.

\begin{theorem}\label{thm:graph-gap}
Discard isolated vertices and components consisting of a single edge
from $G$, and call the remaining graph $G'$. Then
\[
 \frac{I(K_G)}{2^n}
 \begin{cases}
 =1 &\text{if }G'\text{ is empty},\\
 =3/4 &\text{if }G'\text{ is }P_3,\ C_3\text{ or }P_4,\\
 \le5/8 &\text{otherwise}.
 \end{cases}
\]
The last bound is attained by the star with three leaves and by $C_5$.
In particular $I(K_G)=2^n$ precisely for the parallelotopes in
this family.
\end{theorem}

\begin{proof}
For a vertex $j$ of degree $d\ge1$ take $J=\{j\}$. Both subsets
are closed, giving
\[
 I(K_G)/2^n\le 1/2+2^{-d}.
\]
This gives at most $3/4$ for $d\ge2$ and at most $5/8$ for $d\ge3$.

It remains to consider graphs of maximum degree at most two.
In a path or cycle of at least five vertices take two degree-two
vertices at distance two with one common neighbor. Their set $J$
is independent, both neighborhoods have size two, and their union
has size three. All four subsets are closed. Their contributions
to the upper bound divided by $2^n$ are $1/4,1/8,1/8,1/8$.

For $C_4$ the two maximal independent sets both have size two, giving
ratio $1/2$ by bipartite equality. For $P_3$ and $P_4$ the sums
are $2+4$ and $4+4+4$. For $C_3$ the three singletons give six
required directions. Thus $P_3,P_4,C_3$ each attain $3/4$.
The star with three leaves gives $2+8$ by bipartite equality,
and $C_5$ has five maximal independent pairs, requiring at least
twenty directions. Both attain $5/8$.

The body is the Cartesian product over components. Upper bounds
multiply by taking all pairs of directions and shortening the steps,
so two components of size at least three give ratio at most $9/16$.
Isolated vertices and single edges give intervals and planar diamonds.
Their product is a parallelotope. Multiplication by such a factor
multiplies the illumination number exactly by its vertex count.
Indeed in its cube coordinates distinct vertices require disjoint
inward sign patterns. Over each vertex the other body still needs
its full illumination number in projection. A parallelotope alone
requires and admits all cube signs. This proves the classification.
\end{proof}

\section{Exact counts for complete multipartite graphs}\label{sec:multi}

Let $G$ be complete multipartite with $h\ge 3$ nonempty parts.
Write $m_i$ for the size of part $i$ and $q_i=2^{m_i}$ for the number
of sign vectors on it. Number the parts so that $q_1\ge\cdots\ge q_h$.
Set
\[
 A=q_1,\qquad B=q_2,\qquad C=\prod_{i=3}^h q_i,\qquad
 L=A+B(C-1).
\]

\begin{theorem}\label{thm:multi}
For the graph body in \eqref{eq:graph-body},
\[
 I(K_G)=
 \begin{cases}
 L+2 & h=3,\ C=2,\\
 L+1 & h=3,\ C\ge4,\ A>B,\\
 L   & \text{otherwise}.
 \end{cases}
\]
In particular the complete graph on $n\ge4$ vertices gives
$I(K_G)=2^{n-1}$. For the triangle the answer is six.
\end{theorem}

\begin{proof}
Regard a sign vector on a part as a letter in an alphabet of size
$q_i$. We need two sorts of points. An axial point has one letter
on one part and zeros elsewhere. A half point has one letter on
each part, all entries multiplied by $1/2$.

These points generate $K_G$ by convex combinations. Indeed for a
point $x\in K_G$ let $r_i$ be its maximum absolute entry on part $i$.
We have $r_i+r_j\le1$ for $i\ne j$. If all $r_i\le1/2$, use the
box spanned by the half points. Otherwise $r_i>1/2$ for just one
part $i$. The other radii are at most $1-r_i$. The box with these
bounds and radius $r_i$ on part $i$ is the weighted Minkowski sum
of the axial box on $i$ with weight $2r_i-1$ and the half box
with weight $2-2r_i$.

At an axial point on part $i$ a light must have all signs inward
there, and its smallest magnitude on that part must exceed every
magnitude on the other parts. This follows from the active edge
constraints, and suffices as well. Thus the axial points alone
cost at least $\sum_i q_i$ lights.

At a half point, for each pair of coordinates in different parts
the sum of their signed directional entries must be strictly
negative, with signs given by the point. If any signed entry is
nonnegative, its magnitude must therefore be strictly smaller than
every magnitude outside its own part. For a fixed light this can
happen in at most one part, even over different half points.
Consequently the half points served by one light lie on one
coordinate line in the product of alphabets. All but one letter
are fixed. The light covers at most $A$ half points, or at most
$B$ if it also serves an axial point on part 1. Since $A$ separate
lights are required for these last axial points, any list of $N$
lights satisfies
\[
 ABC\le AB+(N-A)A,\qquad N\ge L .
\]
When $h=3$ and $C=2$ the axial lower bound is $L+2$.

Suppose $h=3$ and $A>B$. Equality at $L$ requires a partition of
the half points. The chosen $A$ lights on the first axis must each
cover a complete line of size $B$, and all other lights must cover
complete lines of size $A$, varying the first letter. The complement
of these latter lines is the product of the entire first alphabet
with a set of $B$ pairs in the other two alphabets. For each first
letter just one of the $A$ chosen lights serves the corresponding
slice, since its axial sign fixes this letter. Hence that set of
pairs is itself a line, with one of the two letters fixed.
An axial point on the part of this fixed letter, with that very
letter, is unserved. Indeed the chosen $A$ lights already serve
the first axis. Each remaining light has the other two letters
prescribed by its line, so one serving this axial point would have
a pair on the removed line. This proves the extra unit in the
second case.

For the constructions, a line varying part $i$ is realized by
putting magnitude one on that part with arbitrary signs, and
magnitude two on all remaining parts with signs opposite the
fixed letters. Choose any one fixed part as a top part and raise
its magnitudes to three. All half points on the line are served,
and so is the axial point of the top part at its fixed letter.

For a tuple $c$ of letters on parts $3,\ldots,h$, call the set
of half points over $c$ a layer. Name two letters in each alphabet
$0$ and $1$. Over the all-zero tuple use $A$ lines varying part 2,
with part 1 on top. Over every other tuple use $B$ lines varying
part 1. This gives $L$ lines. For $h\ge4$ or $C=2$, put part 2 on
top throughout the all-one layer.

When $h\ge4$, for each $i\ge3$ and each nonzero letter $s$ on that
part, let $c(i,s)$ be zero except for $s$ on part $i$. Put part
$i$ on top on the line over $c(i,s)$ with second letter $0$.
For its zero letter use the line with second letter $1$ over
$c(i',1)$, where $i'$ is the cyclic successor of $i$ among
$3,\ldots,h$. These lines are distinct and use neither reserved
layer. This serves every axial point. Unassigned tops can be
chosen arbitrarily.

For $h=3$ and $C=2$ add the two axial lights on part 3. For
$h=3$ and $C\ge4$, distribute the $B$ required tops of part 2
over the $C-1$ nonzero layers, with at least one spare line per
layer. For instance put all but one in the first such layer
and the missing one in the second. Use a spare line in each
nonzero layer for the corresponding top of part 3. One additional
axial light serves its zero letter. This achieves $L+1$.

Finally, when $h=3$, $C\ge4$ and $A=B$, we can save that last light.
Use lines varying part 2 over two layers, and lines varying part 1
over the remaining layers, still $L$ in total. In each group of
layers distribute the required tops of the fixed part among its
first two layers as above, leaving a spare line in every layer.
These serve all letters of part 3.
\end{proof}

\section{A common list for two radii}\label{sec:levels}

Consider a finite list of rows on $m$ coordinates of the form
\[
 \sum_{i\in E}|x_i|\le \rho_E,\qquad \rho_E>0.
\]
We include the singleton bounds among the rows and allow
repetitions. A common list of directions serves every feasible
point for every allowed choice of the radii. The direction used
may depend on the point and the radii.

\begin{theorem}\label{thm:levels}
Suppose $1\le m\le5$. For each row specify whether its radius is
one or $r$, where $0<r\le1$. There is a common list of at most
$2^m$ directions independent of $r$.
\end{theorem}

For $m\le4$, and for $m=5$ if all nonsingleton radii are one, the proof gives a list indexed by all sign labels
in which every nonzero coordinate can be moved inward, and which allows arbitrary positive singleton bounds.
We call this the sign-preserving list. In the remaining case with $m=5$ some directions leave coordinates at rest.

\begin{proof}
We first construct lists indexed by all sign labels
$w\in\{-1,1\}^m$. The direction has signs $-w$ and speeds that
are distinct powers of two, assigned in a priority order depending
on the label. We will be able to match $w$ to every nonzero
entry's sign while making the fastest position of each active
row nonzero. This suffices since the fastest speed exceeds the
sum of all slower speeds. It also allows arbitrary positive
singleton bounds. Only the final split will use stationary
coordinates.

\smallskip
\noindent\emph{Three coordinates and one comparison.}
In one coordinate use both signs. In two, make the first position
faster for equal signs and the second faster for opposite signs.
If just one entry is nonzero we can make it faster.

On three coordinates let $\rho_{ab}$ denote the smallest radius
among rows with support exactly $\{a,b\}$, or infinity if none
occur. Suppose we can name the three positions $a,b,c$ so that
$\rho_{ab}\le\rho_{bc}$ for every allowed choice of radii.
Use the following speeds in order $a,b,c$.
\[
\begin{array}{c|c}
 \text{label condition}&\text{speeds}\\ \hline
 \text{even number of negative signs}&(4,1,2)\\
 \text{odd number and }w_b=w_c &(1,4,2)\\
 \text{odd number and }w_b\ne w_c &(1,2,4)
\end{array}
\]
Match the nonzero signs. If $x_a=0$, choose the signs on $b,c$
to make a nonzero one faster whenever possible, and use the sign
at $a$ to obtain odd parity. Then $a$ is slowest and all active
pair tests hold. If $x_a\ne0$ and at least one of $b,c$ vanishes,
choose even parity. The only possible failure on a pair would be
a nonzero $b$ against a zero $c$. But if the pair $bc$ occurs then
$ab$ occurs and
\[
 |x_b|\le \rho_{ab}-|x_a|<\rho_{ab}\le\rho_{bc}.
\]
With all entries nonzero any order works. At every nonzero
point a fastest position is nonzero, giving the triple test.

In particular this works when the row radii have fixed types
from the list
\[
 r-t,\quad r,\quad 1-t,\quad 1,\qquad 0\le t<r\le1.
\]
Only $r$ and $1-t$ may be incomparable. Taking minima for
repeated pairs adds at most the type $\min(r,1-t)$, comparable
with every type. Thus among the three pair bounds, allowing
infinity, two have a fixed comparison. Their common index
can be named $b$.

\smallskip
\noindent\emph{Deletion preserving the signs.}
Take two positions $a,b$ of a fixed nonsingleton row of smallest
radius among nonsingleton rows throughout the family. With only
singletons any order works. Use the following recursion whenever
the smaller problems have common priority lists as above.
\begin{itemize}
\item If $w_a=w_b$, put $a$ fastest and $b$ slowest. Omit rows
meeting $a$, and delete $b$ from the other rows containing it,
subtracting $|x_b|$ from their radii. Use the smaller list on
the remaining coordinates.
\item If $w_a\ne w_b$, put $a$ slowest. Delete $a$ from rows
containing it, subtracting $|x_a|$ from their radii. Use the
smaller list on all positions except $a$.
\end{itemize}
Discard rows becoming empty. The orders on the remaining
positions are indexed just by the remaining signs, so they do
not depend on the subtracted magnitude.

If $x_a=0$, recurse in the second branch and set $w_a$ opposite
to $w_b$ afterwards. If $x_a\ne0$ and $x_b=0$, use the first
branch. When both are nonzero their signs dictate the branch.
The slowest entry is either zero or strictly below the smallest
nonsingleton radius by the chosen row. Thus every shortened
nonsingleton has positive residual radius. Active singleton
bounds at a deleted coordinate improve by sign matching.
In the first branch $a$ moves inward and dominates any row
meeting it. In every other active nonsingleton row the fastest
remaining position is nonzero by recursion and precedes the
slowest position. This proves the priority property.

For four coordinates with nonsingleton radii of types $r$ and
one, this recursion leaves two coordinates in the first branch.
In the second branch it leaves three with the four types above,
taking $t=|x_a|$ and using $r=1$ for this argument if every
nonsingleton is of type one. Thus we obtain the required lists
on four coordinates. The three-coordinate argument itself
applies to the original two types by taking $t=0$.
For five coordinates with all nonsingleton radii one, the same
recursion leaves at most four coordinates with two nonsingleton
types, one and one minus a single magnitude. This covers that
case even if some singleton bounds are smaller.

\smallskip
\noindent\emph{The remaining case on five coordinates.}
Choose $a,b$ in a nonsingleton row of type $r$. When $x_a=0$
keep $a$ fixed and use the four-coordinate list with $a$ deleted
and the same two radius types. This costs sixteen directions.

When $x_a\ne0$, move $a$ inward at dominant speed and keep $b$
fixed. Here $|x_b|<r$, so every singleton bound at $b$ is slack.
Omit rows meeting $a$. Delete $b$ from the remaining rows
through it and subtract $t=|x_b|$ from their radii, discarding
empty rows. Use the three-coordinate list for the four types
above. Speed eight at $a$ suffices to dominate all the other
speeds on its rows. Both signs at $a$ together cost another
sixteen directions. This gives $32$ in total.
\end{proof}

\section{Deleting one vertex}\label{sec:seven}
\begin{theorem}\label{thm:seven}
For a unit system with $1\le n\le7$, if some component of $G$
has at least three vertices, then $I(K)\le2^n-2$.
Otherwise $I(K)=2^n$.
\end{theorem}

\begin{proof}
The second assertion follows from the product description.
For the first use induction on $n$. If disconnected, apply
induction on the components and multiply. A connected system
on three vertices with a triple is an octahedron, served by
the six signed axial directions by moving any nonzero entry
inward. Without a triple use Lemma~\ref{lem:graph}.

In a connected graph on at least four vertices choose a path
on three vertices and a vertex $b$ outside that path. Choose
a neighbor $a$ of $b$. When $x_b=0$ keep $b$ fixed and use the
list on $K_{V\setminus\{b\}}$. The path survives in projection,
so the cost is at most $2^{n-1}-2$.

When $x_b\ne0$, move $b$ inward at dominant speed, keeping
$a$ fixed. We have $|x_a|<1$ by adjacency. For rows avoiding $b$,
dropping $a$ leaves radii one or $1-|x_a|$ on the remaining
$n-2\le5$ sites. The singleton at $a$ is slack.
Theorem~\ref{thm:levels} gives a fixed list there with at most
$2^{n-2}$ directions. Scale its speeds to at most one, so speed
$n+1$ at $b$ suffices on every row through $b$. Counting both
signs at $b$ gives at most $2^{n-1}$ directions for this case.
Adding proves the assertion.
\end{proof}

\section{Components after deletion}
Consider the assertion that $R(V)\le1$ with equality precisely
for a graph made of isolated vertices and isolated edges.
This implies the illumination conjecture for the class because
the equality examples are parallelotopes.

\begin{theorem}\label{thm:components}
In a counterexample of least dimension to this assertion among
unit systems, for each nonempty $B\subseteq V$ the number of
components $W$ of $G-B$ satisfying at least one of the following
conditions is strictly smaller than $|B|$.
\begin{enumerate}
\item $|W|\le6$.
\item Every row meets $W$ in at most two sites.
\end{enumerate}
This also holds within the class with row sizes bounded by
any fixed positive integer.
\end{theorem}

\begin{proof}
Such a graph is connected by minimality and products, and has
at least eight vertices. Let $A$ be a nonempty union of qualifying
components, let $B$ now consist of exactly the external neighbors
of $A$, and put $C=V\setminus(A\cup B)$. Shrinking $B$ this way
preserves the selected components and both tests. For each
$D\subseteq B$ let $t(D)$ count the components of $G[A]$ adjacent
to at least one vertex of $D$. Call those components touched.
We have
\[
 R(V)\le R(C)2^{-|B|}\sum_{D\subseteq B}2^{|D|-t(D)}
             \prod_{W\ \mathrm{untouched}} R(W).
\]

Indeed at a point $x$ take $D$ to be the nonzero sites in $B$.
Give all sign choices on $D$ speed $n+1$, moving inward there.
Keep $B\setminus D$ still and scale all other speeds to at most
one. Use minimum lists on $K_C$ and on each untouched $K_W$.
On each touched component fix a site $a$ adjacent to $D$, chosen
as a function of $D$. We have $|x_a|<1$. Keep $a$ stationary.
For $|W|\le6$ use Theorem~\ref{thm:levels} after dropping $a$,
as in Theorem~\ref{thm:seven}, including one empty choice when
$W=\{a\}$. Under the second condition use Lemma~\ref{lem:graph}
on the remaining sites instead. An active projected pair at $a$
has a nonzero other site moving inward. Each touched component
thus costs at most $2^{|W|-1}$. Every row meeting $D$ improves by
dominance, and every active row avoiding $D$ reduces to a test on
one component or on $C$. Multiplying and summing gives the bound.

If the conclusion fails, choose such an $A$ with the number of
its components minus $|B|$ maximal. This difference is nonnegative,
and $B$ is nonempty by connectedness. Then $t(D)\ge |D|$ for
every $D$. Otherwise discarding the touched components leaves a
nonempty union whose external neighbors lie in $B\setminus D$,
increasing the difference. All surviving components still qualify.

By minimality each ratio on the right is at most one. A
counterexample therefore requires $t(D)=|D|$ throughout.
At $D=\varnothing$ equality forces each component of $G[A]$
to have at most two vertices. Taking $D=B$ and then singletons,
every $b\in B$ touches just one component and each component
has just one external neighbor.

Take one such component $W$ with its external neighbor $b$.
The same bound applied just to $W$ and $\{b\}$ gives
$R(V)\le R(V\setminus(W\cup\{b\}))$. Hence the remaining graph
has only isolated vertices and edges by minimality. The same is
true of $G-b$ on restoring $W$. By connectedness $b$ touches
every component of $G-b$, of which there are at least two.
Taking $A=V\setminus\{b\}$ now gives
$R(V)\le(1+2^{1-2})/2=3/4$, a contradiction.
\end{proof}

\section{Independent representatives in a projection}\label{sec:representatives}

Partition $V$ into $A,B$ so that each row has at most two entries
in $A$. The number in $B$ is unrestricted. For $D\subseteq B$
write $s(D)$ for the largest size of an independent set of vertices
in $A$ each having a neighbor in $D$. In particular $s(\varnothing)=0$.

\begin{theorem}\label{thm:representatives}
We have
\[
 R(V)\le 2^{-|B|}\sum_{D\subseteq B}2^{|D|-s(D)} .
\]
If $s(D)\ge |D|$ for every $D\subseteq B$, then $I(K)\le2^n$
with equality precisely when $G$ consists of isolated vertices
and isolated edges.
\end{theorem}

For instance, the hypothesis holds if each vertex of $B$ can be
matched to a different neighbor in $A$ with all chosen neighbors
independent. The theorem permits different choices for different
$D$, including several representatives in a single connected
component of $G[A]$. For systems of pairs and triples the restriction
on the partition just says that $B$ meets every triple.

\begin{proof}
At $x\in K$ put $D=\{i\in B:x_i\ne0\}$. For each possible $D$
choose one independent set $J$ attaining $s(D)$. Each of its
coordinates is strictly below one in absolute value because it
has a nonzero neighbor. Use all signs at speed three on $D$
and keep $B\setminus D$ and $J$ fixed. On $A\setminus J$ use
the list from Lemma~\ref{lem:graph} for the induced graph,
dividing its speeds by two. This is the right graph since
projection leaves only singleton and pair constraints there.
Use one empty choice when $A\setminus J$ is empty.

Choose the signs inward on $D$ and at every moving nonzero
coordinate in $A$ by the lemma. Each active row meeting $D$
improves since the other moving entries outside $D$ number at
most two and have speed at most one. In rows avoiding $D$ all
$B$ entries are stationary zeros. Such a row meeting $J$ has
only one entry there by independence. If active it must have a
second entry in $A$, nonzero and moving inward. The remaining
rows are served by the induced list. This includes the active box
bounds. The cost is $2^{|D|+|A|-s(D)}$ for each $D$, proving the
sum bound.

Assume now that $s(D)\ge|D|$ throughout. Every term in the
average is at most one, so we need only consider equality
$s(D)=|D|$ for every $D$. Also, for $D=\varnothing$ we could
use a minimum list on $K_A$ extended by zeros. By
Lemma~\ref{lem:graph} this already saves a direction unless
every component of $G[A]$ has size one or two.

In this remaining case $s(D)$ counts exactly the components of
$G[A]$ having a neighbor in $D$. Taking singletons and pairs for
$D$ shows that each $b\in B$ touches exactly one component $C_b$
and these components are distinct. Hence no row with two or more
entries in $B$ also has an entry in $A$.

Suppose some $C_b$ has two vertices. Replace the lists for
$D=\varnothing$ and $D=\{b\}$ jointly by a list on
$K_{A\cup\{b\}}$ extended by zeros. This works throughout the
corresponding section. In this projection the three vertices
of $C_b\cup\{b\}$ form a connected factor. With a triple it is
an octahedron, served by the six signed axial directions at
its vertices. Without a triple the factor needs at most six
directions by Lemma~\ref{lem:graph}. The cost is therefore at
most $6\cdot2^{|A|-2}$, strictly below the previous
$2\cdot2^{|A|}$.

Otherwise each $C_b$ is a singleton. If $b,b'\in B$ are adjacent,
replace the four lists for $D\subseteq\{b,b'\}$ jointly by
a list on $K_{A\cup\{b,b'\}}$ extended by zeros. The two
singletons and $b,b'$ form a four-vertex path with only pair
constraints. Lemma~\ref{lem:graph} gives at most twelve directions
on this factor. The cost is at most $12\cdot2^{|A|-2}$, strictly
below $4\cdot2^{|A|}$. If there is no edge within $B$, the whole
graph consists of isolated edges and isolated vertices, giving
a product of coordinate diamonds and intervals. This is a
parallelotope and requires all $2^n$ directions.
\end{proof}

\section{A bound from one large row}\label{sec:chains}

For $m\ge0$ put
\[
 W(m)=\max_{0\le k\le m}2^k\binom{m}{k}.
\]

\begin{theorem}\label{thm:chains}
If $T$ is a row of a unit system and $b\in T$, then
\[
 I(K)\le I(K_{V\setminus\{b\}})+2W(n-|T|).
\]
\end{theorem}

\begin{proof}
Order the signed subsets of an $m$-element set by extension,
preserving signs on the smaller subset. The rank of a signed
subset is its size. There are $2^k\binom{m}{k}$ elements at
rank $k$. We can partition this ordered set into $W(m)$ chains.
Indeed between ranks $k$ and $k+1$ the incidence graph has
degrees $2(m-k)$ below and $k+1$ above. Counting edges out of
any subset of the smaller rank class shows that its neighborhood
has at least its cardinality. Use Hall's theorem~\cite{Hall} between each
two successive ranks to match the smaller class into the larger.
The rank sizes first increase and then decrease since their
successive ratios $2(m-k)/(k+1)$ decrease. Hence the matchings
join the elements into chains, each passing once through a fixed
rank of maximum size. A tie gives a perfect matching.

Complete each chain to a maximal chain by inserting signed
positions one at a time. Give one direction signs opposite to
the final signs and speeds $2^{m-1},\ldots,1$ in the order of
insertion. Whenever the signed support of a point lies on this
chain, every nonzero entry moves inward and precedes every zero
entry. In particular on any row with a nonzero entry the fastest
such entry dominates all adverse speeds. Use one empty choice
for $m=0$.

For $x_b=0$ extend a minimum list on the projection by zero.
Otherwise move $b$ inward at speed $2^m$ with $m=n-|T|$,
keeping all of $T\setminus\{b\}$ stationary. Use the chain
list on the exterior positions $V\setminus T$. Every active
row meeting $b$ improves by dominance. The absolute sum on
$T\setminus\{b\}$ is strictly less than one. Hence every active
row avoiding $b$ has a nonzero exterior entry, and the chain
argument applies. Both signs at $b$ give the claimed cost.
\end{proof}

In particular, if $|T|\ge4$ and the projection deleting $b$
satisfies the illumination bound, we obtain
\[
\begin{array}{c|c|c}
 n & W(n-4) & \text{upper bound on } I(K)\\ \hline
 8 & 32  &128+64=192\\
 9 & 80  &256+160=416\\
 10& 240 &512+480=992
\end{array}
\]
Here $W$ is nondecreasing, as one may add an unused position.
The projection hypothesis in each line only requires the
bound in the preceding dimension.

\section{The eighth dimension}\label{sec:eight}
\begin{theorem}\label{thm:eight}
For unit systems in dimension eight, $I(K)\le 2^8-2$ if some
component of $G$ has at least three vertices. Otherwise $I(K)=2^8$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:chains} and Theorem~\ref{thm:seven},
a row of size at least four gives the bound $192$. For the
remaining systems the product rule and Theorem~\ref{thm:seven}
leave only the connected case. Recall that the priority list
in Theorem~\ref{thm:levels} on at most four sites with
nonsingleton radii of types $1,r$ works even with arbitrary
positive singleton bounds.

Take adjacent vertices $a,b$ to be chosen below.
If $G-b$ consists of isolated vertices and edges, the case
$x_b=0$ costs at most $2^7$. For $x_b\ne0$ move $b$ inward at
dominant speed. In each component of $G-b$ keep one neighbor
of $b$ fixed, possible by connectedness. Its magnitude is below
one. Use both unit signs on every remaining site. Any active
row avoiding $b$ has a nonzero moving entry and all its moving
nonzero entries go inward. Indeed such a row is a singleton
or a pair with one site held fixed. There are at least two
components so the cost is at most $2^6$ including both signs
at $b$. Hence we may suppose that deleting any vertex leaves
a component of size at least three.

For $x_b=0$ we can now use at most $2^7-2$ directions on the
projection by Theorem~\ref{thm:seven}. For $x_b\ne0$ move $b$
inward at dominant speed and hold $a$ fixed. As $|x_a|<1$,
the rows avoiding $b$ reduce to a system on six positions with
radii one or $r=1-|x_a|$. We seek a common list of size at most
$64$, giving at most $128$ after the two signs at $b$. At each
nested use of dominance we scale the inner lists to speeds at
most one before taking the outer speed larger than eight.

\smallskip
\noindent\emph{Row size at most three and some degree at most four.}
Choose $a$ of degree at most four and any neighbor $b$.
All rows of type $r$ on the six sites are singletons or pairs
supported on a fixed set $L$ of at most three sites, the other
neighbors of $a$. If there is such a pair choose one, say $c,d$.
For $x_d=0$ use Theorem~\ref{thm:levels}. For $x_d\ne0$ again
move $d$ inward at dominant speed and hold $c$ fixed, with
$|x_c|<r$. No pair of type $r$ remains a pair since
$|L\setminus\{c,d\}|\le1$. All remaining nonsingleton radii are
therefore one or $1-|x_c|$, with arbitrary positive singleton
radii. The four-site list gives cost $2\cdot16$ for this case.

If there is no pair of type $r$, take $c$ outside $L$ in any
remaining nonsingleton row and $d$ another site of that row,
if possible. The same split works since $|x_c|<1$ when
$x_d\ne0$ and $c$ has no singleton of type $r$. If there is
no such choice, all nonsingleton rows are on at most three
sites, so the claim follows by taking products with the
remaining singleton lists.

\smallskip
\noindent\emph{Row size at most three and minimum degree at least five.}
Here we count directly. For each $i$ with $|x_i|=1$ all its
neighbors vanish. Projecting away those neighbors costs at most
$2^3$ by Theorem~\ref{thm:seven}, covering both signs at once.
Over eight choices of $i$ this costs at most $64$.

At all other points hold one fixed position $j$ still. For the
pairs obtained from triples through $j$, with common positive
radius $1-|x_j|$, use the sign list of Lemma~\ref{lem:graph}
on the other seven sites, replacing speed two by $3/2$.
Indeed the same sign choice works after dividing the coordinates
by that radius on the vertices of these pairs, since their
magnitudes are bounded by it. Isolated sites just match signs.
Pair tests use only the order of the two speeds. A pair through
$j$ gives a singleton test. Every active original pair avoiding
$j$ has both entries nonzero, and every active triple avoiding
$j$ gains at least two against at most $3/2$. Thus another
$128$ directions suffice, completing the proof.
\end{proof}

\section{Pairs and triples in dimension nine}\label{sec:nine-triples}

\begin{theorem}\label{thm:nine-triples}
For a unit system in dimension nine with every row of size at
most three, $I(K)\le 2^9-2$ whenever some component has at least
three vertices.
\end{theorem}

\begin{proof}
We record two consequences of the proof of
Theorem~\ref{thm:levels}. The types in a family of rows are fixed
in advance, and a short row means a row of the designated variable
type, including at equality of radii. All row sizes below are at
most three.

\smallskip
\noindent\emph{Five sites with two exceptional singletons.}
Suppose the nonsingleton radii are of types $1,u$ with
$0<u\le1$, and all singleton bounds are at least $u$ except
possibly at two specified sites, where arbitrary positive bounds
are allowed. A common list of size $32$ suffices.

If all nonsingletons have type one, use the sign-preserving
recursion of Theorem~\ref{thm:levels}. If some short nonsingleton
has a nonexceptional site, apply the final split of that proof,
holding this site fixed in the nonzero branch. Its magnitude is
strictly below $u$ there, so its singleton tests are slack.
All smaller lists used in this split permit arbitrary positive
singleton bounds. Otherwise the only short nonsingleton support
is the pair of exceptional sites. Apply the sign-preserving
recursion to this pair. In either branch at least one end is
deleted, so all remaining nonsingleton radii are one or one
minus the magnitude of the slowed entry. On at most four sites
the sign-preserving construction works for these two types and
arbitrary positive singleton bounds.

\smallskip
\noindent\emph{Six sites with local short rows.}
Suppose the radii have types $1,r$, $0<r\le1$, and every short
row is supported on a fixed set of at most two sites. A common
list of size $64$ suffices. If there is a short pair choose its
ends $c,d$. Otherwise choose $c$ outside the specified set in a
nonsingleton row and $d$ another member of that row. If this is
impossible the system splits into singletons and a system on
at most two sites, giving the claim. When $x_d=0$ keep $d$ fixed
and use Theorem~\ref{thm:levels} on five sites. Otherwise move
$d$ inward at dominant speed and hold $c$ fixed. Its magnitude
is strictly below $r$ for a short pair, and otherwise strictly
below one with no short singleton at $c$. After discarding rows
through $d$ and subtracting $|x_c|$ in rows through $c$,
the four remaining sites have nonsingleton radii one or
$1-|x_c|$ and positive singleton bounds. The four-site list
applies. The costs are $32$ and $2\cdot16$.

\smallskip
\noindent\emph{The nine-site reduction.}
By the product rule and Theorems~\ref{thm:seven} and~\ref{thm:eight}
we can assume connectedness. If the minimum degree is at least
five, serve all points with an absolute endpoint by projecting
away its neighbors and extending the projected directions by
zeros. Each projection costs at most $2^4$ by
Theorem~\ref{thm:seven}. At points without endpoints hold one
coordinate fixed. As in the last case of Theorem~\ref{thm:eight},
use the sign-preserving pair list with speeds one and $3/2$
for the common shortened pairs. The other active pairs have
two nonzero entries and the other active triples have at least
two, so the same argument works. The total is at most
$9\cdot 16+2^8<2^9-2$.

Otherwise choose $a$ of degree at most four and a neighbor $b$.
If $G-b$ consists of isolated vertices and edges, at $x_b=0$
use all $2^8$ projected choices. At $x_b\ne0$ move $b$ inward at
dominant speed and hold one neighbor per remaining component
fixed, as in Theorem~\ref{thm:eight}. This uses at most $2^7$
further directions since there are at least two components.

Thus at $x_b=0$ we may now use at most $2^8-2$ directions by
Theorem~\ref{thm:eight}. For $x_b\ne0$ move $b$ inward at
dominant speed and hold $a$ fixed. Put $r=1-|x_a|>0$. The
seven remaining sites have radii of types one and $r$, with
every short row a singleton or pair on a fixed set $L$ of at
most three sites, the neighbors of $a$ other than $b$.

If a short pair occurs choose one with ends $f,g$. Otherwise
choose $f\in L$ and $g\notin L$ sharing a nonsingleton row.
If the latter choice is impossible and no short pair occurs,
the system splits across $L$ and its complement. Use
Theorem~\ref{thm:levels} on $L$ and the unit bound of
Theorem~\ref{thm:seven} on the complement, using the empty
choice if needed.

For $x_f=0$ keep $f$ fixed. All short rows now lie on at most
two sites, so the six-site observation gives cost $64$.
For $x_f\ne0$ move $f$ inward at dominant speed and hold $g$
fixed. In the short-pair case $|x_g|<r$. At most one site of
$L$ survives, so any remaining short test, after subtracting
$|x_g|$ if necessary, is at most a singleton with positive
radius. In the other case $|x_g|<1$ and $g$ has no short
singleton. At most two exceptional singleton sites remain.
In both cases the ordinary rows give radii one or
$u=1-|x_g|$. Thus the five-site observation applies. The seven
sites cost at most $64+2\cdot32=128$, with every dominant speed
chosen larger than the sum of all subsequent speeds. Counting
both signs at $b$ adds at most $2^8$ to the zero-height cost.
\end{proof}

\section{Consequences in dimensions nine and ten}
\begin{corollary}\label{cor:nine}
For every unit system in dimension $1\le n\le9$,
$I(K)=2^n$ for a product of intervals and coordinate diamonds,
and $I(K)\le2^n-2$ in all other cases.
In dimension ten the same upper bound $2^{10}-2$ holds
whenever there is a row of size at least four.
\end{corollary}
\begin{proof}
Theorems~\ref{thm:seven} and~\ref{thm:eight} cover $n\le8$.
In dimension nine, Theorem~\ref{thm:chains} gives at most
$416$ for a row of size at least four. Otherwise use
Theorem~\ref{thm:nine-triples} and the product description.
The dimension ten assertion now follows from
Theorem~\ref{thm:chains}, giving at most $992$.
\end{proof}

\section{Pairs and triples in dimension ten}\label{sec:ten-triples}
\begin{theorem}\label{thm:ten-triples}
For a unit system in dimension ten with rows of size at most
three, if some component of $G$ has at least three vertices,
then $I(K)\le 2^{10}-2$.
\end{theorem}

\begin{proof}
We use the preceding results through dimension nine. Products
reduce us to a connected graph. If deleting some vertex $b$
leaves only isolated vertices and edges, use the argument of
Theorem~\ref{thm:eight} holding one neighbor per component
when $x_b\ne0$, giving at most $2^9+2^8$. Thus for any $b$
the points with $x_b=0$ cost at most $2^9-2$ by projection.
We may discard repetitions and pair rows contained in triples.
This does not change the graph. We may assume there is a triple
by Lemma~\ref{lem:graph}.

\smallskip
\noindent\emph{Four independent vertices.}
Suppose $A$ is independent with four vertices of degrees at least
three. For any $D$ write $N(D)$ for the union of the open neighborhoods
of its vertices. Write $B=N(A)$, $s=|B|\le6$ and $C=V\setminus(A\cup B)$.
The count in the proof of Theorem~\ref{thm:components}, using
singleton components in $A$ and $R(C)\le1$, gives
\[
 R(V)\le 2^{-s}\sum_{D\subseteq B}2^{|D|-|A\cap N(D)|}
   =\frac{(3/2)^s}{16}\sum_{S\subseteq A}3^{-|N(S)|}.
\]
Indeed $2^{4-|A\cap N(D)|}$ counts subsets $S$ of $A$ with
$D\cap N(S)=\varnothing$. If $s=3$, the last sum is $1+15/27$.
Otherwise at most eight nonempty subsets have neighborhood
of size three. Each such subset lies in a class of vertices
with the same three neighbors, and the largest possible count
comes from a class of size three and one of size one.
Thus in this case
\[
 R(V)\le\frac{(3/2)^6}{16}\left(1+\frac8{27}+\frac7{81}\right)
 =\frac{1008}{1024}.
\]
In either case we are done. Henceforth no independent four
vertices of degrees at least three exist.

\smallskip
\noindent\emph{An endpoint estimate.}
Choose any $j$ belonging to a triple. Let $P_j$ consist of $j$
and all sites in triples avoiding $j$. Write $N_i=N(\{i\})$
and $d_i=|N_i|$. Then
\[
 R(V)\le \frac12+
 \sum_{i\in P_j}2^{-d_i} R(V\setminus N_i).
 \tag{*}
\]
Identical neighborhoods in the sum need be counted only once.
Indeed an endpoint at $i$ forces $N_i$ to vanish, giving the
projection terms. At the remaining points hold $j$ fixed.
The other pair constraints have radii $1-|x_j|>0$ from triples
meeting $j$, and one from the original pairs. Their order is
fixed. By Lemma~\ref{lem:ordered-pairs} a common sign-preserving priority list exists for pairs
in any fixed radius order. One can also apply the sign recursion of
Theorem~\ref{thm:levels} to the first pair, since shortening
a pair leaves only a singleton and every surviving pair retains
its order. This proves the assertion by induction. Replace the
priority speeds by distinct speeds in $[1,3/2]$ in the same
order. Pair and singleton tests still work, and every other
active triple has at least two nonzero entries by the choice
of $P_j$. Thus two inward units beat at most $3/2$, proving
$(*)$.

\smallskip
\noindent\emph{Two successive splits.}
Call a vertex small if it belongs to a triple and has degree
at most four. If all triples at a small vertex $a$ contain
one neighbor $b$ and $a$ has no other incident rows except
the singleton, then at $x_b\ne0$ move $b$ inward at dominant
speed, hold $a$ fixed and use the unit bound on eight sites.
This costs at most $2^9$ including both signs at $b$, as
$|x_a|<1$. Together with the zero case this suffices. In
particular we can exclude degree two among small vertices.

We give another sufficient test. Choose a small vertex $a$
and a neighbor $b$. At $x_b\ne0$ again move $b$ inward and
hold $a$ fixed. On the eight remaining sites the rows of
short type $r=1-|x_a|$ are pairs or singletons on at most
three sites, the other neighbors of $a$. Suppose there are
two further distinct vertices $c,d$ satisfying either of
the following conditions.
\begin{enumerate}
\item $c,d$ form a short pair.
\item The only short rows are singletons on at most one site,
$c$ is not that site, and $c,d$ share an ordinary row of
the eight-site system.
\end{enumerate}
Suppose also that $c$ has at most three neighbors outside
$\{a,b,c,d\}$. Then we are done.

To prove this test, if $x_d=0$ hold $d$ fixed and use the
seven-site construction in Theorem~\ref{thm:nine-triples}.
Its hypothesis here is precisely that the short rows are
singletons or pairs on at most three sites. If $x_d\ne0$
move $d$ inward at dominant speed and hold $c$ fixed.
In the first case $|x_c|<r$ and at most one of the original
three sites remains. In the second $|x_c|<1$ and no short
singleton restricts $c$. Thus on the remaining six sites the
ordinary rows produce types one and $u=1-|x_c|$, with the
$u$-type rows supported on at most three sites. The original
short rows leave at most one additional positive singleton
bound, called exceptional.

These six sites cost at most $64$. If a $u$-type pair exists,
choose one with a nonexceptional end $g$ and other end $f$.
Otherwise choose $g$ outside the three sites and the exceptional
site in any nonsingleton row and $f$ another site of that row.
If no such choice is possible, all nonsingletons are supported
on at most four positions and the sign-preserving four-site list
and singleton signs suffice. For $x_f=0$ use the five-site
construction with exceptional singletons from
Theorem~\ref{thm:nine-triples}. For $x_f\ne0$ dominate at $f$
and hold $g$ fixed. All singleton bounds at $g$ are slack,
and no $u$-type pair remains a pair. The four-site list
therefore applies with nonsingleton radii one and $1-|x_g|$
and arbitrary positive singleton bounds. This costs
$32+2\cdot16=64$. Thus the eight sites cost at most
$128+2\cdot64=256$. Counting both signs at $b$ proves the test.

\smallskip
\noindent\emph{Counting the remaining degrees.}
Let $u,v$ now denote the numbers of small vertices of degrees
three and four respectively. In any triple through a small
vertex $a$, each of the two other vertices $c,d$ has degree
at least six. Indeed take $b$ any neighbor of $a$ outside the
triple. If $d_c\le5$, the first case of the test applies since
$c$ is adjacent to $a,d$. The same holds if $d_c=6$ and $c$
is adjacent to $b$.

Measure the sum in $(*)$ in units of $1/32$. In dimension ten one unit corresponds to
$2^{10}/32=32$ directions, and $16$ units together with the term $\frac12$ give $2^{10}$. Counting every
small vertex and allowing one unit for each other vertex
gives at most
\[
 10+3u+v.
\]
Subtract $1/2$ for each vertex of degree at least six,
increased to $3/4$ for degree at least seven. These are
upper estimates since only triple sites are counted and all
projection ratios are at most one. A total at most $15.75$
suffices. When $u+v\le2$ this already follows, since any
small vertex supplies two neighbors of degree at least six.

Assume $u+v\ge3$. A degree-three small vertex $a$ cannot
belong to just one triple. Choose $b$ in that triple other
than $a$. At most one short singleton and no short pair
remain. Choose another small vertex $c$ outside this possible
singleton, possible since $b$ is not small. The vertex $c$ has
a nonsingleton row avoiding $b$, since otherwise the first
simple deletion above applies to $c,b$. Such a row cannot
contain $a$ by choice of $c$. Choose $d$ in this row distinct
from $c$. Outside the four sites, $c$ has at most three
neighbors, so the second case of the test applies.

If a degree-three small vertex belongs to just two distinct
triples, they share a second vertex and cover all three of
its neighbors. This gives the simple deletion again. Hence
each degree-three small vertex lies in all three possible
triples with its neighbors. Its three neighbors all have
degree at least seven, since each can play the role of $c$
with $b$ adjacent to it in the first case of the test.
In particular these $u$ small vertices have no edges among
themselves or to the other small vertices.

On the $v$ degree-four small vertices the induced graph has
maximum degree at most two, since two neighbors in a triple
are not small. Greedy selection gives an independent set of
size at least $\lceil v/3\rceil$. By the independent four
case,
\[
 u+\lceil v/3\rceil\le3 .
\]
If a degree-four small vertex has two small neighbors, it
has just one triple, on its other two neighbors and itself.
Taking $j$ to be either of those other neighbors omits this
small vertex from $P_j$, saving two units.

For $u=0$ we have $v\le8$ since at least two vertices are
not small. The estimate is at most $10+v-1$. For $v\ge7$
there must be two small neighbors at some small vertex, as
otherwise a matching with isolates gives an independent four.
The extra two units saved suffice. For $u=1,2$ the bound is
$10+3u+v-9/4$ by the three neighbors of degree at least seven.
It suffices except possibly at $(u,v)=(1,6),(2,3)$. In each
case some degree-four small vertex again has two small neighbors,
since otherwise an independent set of size $\lceil v/2\rceil$
could be combined with the $u$ others. Save two units as above.

Finally suppose $u=3$, so $v=0$. If two of the three neighborhoods
coincide, counting them only once saves four units and suffices.
Otherwise the union of their neighborhoods has size at least
four. Each vertex of that union has degree at least seven, giving
at most $19-4\cdot3/4=16$ units. If the union is larger, or
any remaining vertex costs at most half a unit, we are done.
In the only remaining case the three vertices outside the
small sites and this union all have degree five and lie in
triples. Each survives deletion of any one small vertex's
neighborhood and retains degree at least two. Thus the
corresponding seven-dimensional projection costs at most
$2^7-2$ by Theorem~\ref{thm:seven}. Counting each small site at this reduced cost, even if omitted
from the sum, is valid. Such a site has three neighbors, so its term in $(*)$ corresponds to at most $2^7-2$ directions
instead of $2^7$. Substituting just one such saving in $(*)$ saves the required two directions.
\end{proof}

\begin{corollary}\label{cor:ten}
For every unit system in dimension $1\le n\le10$,
$I(K)=2^n$ precisely for products of intervals and coordinate
diamonds. Otherwise $I(K)\le 2^n-2$.
\end{corollary}
\begin{proof}
Combine Corollary~\ref{cor:nine} with
Theorem~\ref{thm:ten-triples} and the product description.
\end{proof}

\section{Removing an independent set in a unit system}\label{sec:reduction}

Here $K$ is a unit system with no restriction on the size of the rows, and we use the notation of Section~\ref{sec:unit}.

\begin{theorem}\label{thm:reduction}
For any independent set $A$ put $B=N(A)$ and
$C=V\setminus(A\cup B)$. Then
\[
 R(V)\le R(C)\,2^{-|B|}
 \sum_{D\subseteq B}2^{|D|-|A\cap N(D)|}.
\]
\end{theorem}

\begin{proof}
Use a minimum list on $K_C$ scaled to have all speeds at most one.
For each $D\subseteq B$ put $A_D=A\cap N(D)$. Extend each vector
on $C$ by all choices of signs at speed $|V|+1$ on $D$ and
all choices of signs at speed one on $A\setminus A_D$.
Keep $B\setminus D$ and $A_D$ stationary.

At $x$ take $D$ to be precisely the nonzero coordinates in $B$.
Use a vector serving the projection of $x$ and choose the added
signs inward at nonzero entries. Every active row meeting $D$
improves by dominance. A row meeting $A$ contains exactly one
member $a$ of $A$ and otherwise only members of $B$.
If it avoids $D$ it can be active only when $|x_a|=1$.
Then $a\notin A_D$ since every neighbor of a nonzero entry
has magnitude strictly less than one. Thus $a$ moves inward
and the other entries stay fixed. Finally a row avoiding both
$A$ and $D$ reduces to the projected test on $C$.
This includes the singleton tests. The cost for $D$ is
$2^{|D|+|A|-|A_D|}I(K_C)$, with the stated empty convention.
Summing gives the result.
\end{proof}

\begin{corollary}\label{cor:expansion}
Consider all unit systems, or those with row size bounded by
any fixed integer at least two. A counterexample of least dimension
in that class to the illumination bound with its equality assertion
must satisfy
\[
 |N(A)|>|A| \quad\text{for every nonempty independent set } A.
\]
In particular its graph has a spanning collection of disjoint
edges and odd cycles.
\end{corollary}

\begin{proof}
First recall that $K$ is a parallelotope exactly when its graph
consists of isolated vertices and isolated edges. Such components
give intervals and two-dimensional diamonds. Conversely, for a
parallelotope centered at zero the polar is a crosspolytope whose
opposite vertex pairs lie on independent lines. Sign changes
preserve the polar. The sign orbit of a vertex supported on $k$
coordinates gives $2^{k-1}$ lines spanning that coordinate
subspace, so $k\le 2$. Different orbits have disjoint supports
by independence of the lines. On returning to the primal body
we get a product on blocks of size at most two. Every adjacent
pair projects to a diamond, so no edge can cross blocks.

A least-dimensional counterexample has no isolated vertex since
an interval factor costs two directions and preserves a
parallelotope. Suppose some nonempty independent set has at least
as many members as neighbors. Choose such an $A$ maximizing
$|A|-|N(A)|$, and keep the notation of Theorem~\ref{thm:reduction}.
For every $D\subseteq B$ one has $|A_D|\ge |D|$. Otherwise
$A\setminus A_D$ is nonempty and has neighborhood contained in
$B\setminus D$, increasing the maximum. Thus $R(V)\le R(C)\le1$
by the theorem and minimality. Equality requires $|A_D|=|D|$
for every $D$. Taking $D=B$ and then singletons shows that
$|A|=|B|$ and each vertex of $B$ has just one neighbor in $A$.
As there are no isolated vertices, each member of $A$ is a leaf.

Choose a leaf $a$ with neighbor $b$ and put $T=V\setminus\{a,b\}$.
The theorem for $\{a\}$ gives $R(V)\le R(T)$, so by minimality
$K_T$ must be a parallelotope. If $b$ has no further neighbor,
$K$ is itself a product of $K_T$ with a diamond. Otherwise choose
another neighbor $j$ of $b$. Write $n=|V|$.
For $x_b=0$ use a list on $K_T$, both signs at $a$, and zero
motion at $b$. This costs $2^{n-1}$ since the section is the
product of $K_T$ and the interval for $a$.

For $x_b\ne0$ move $b$ inward at speed five, and keep $a,j$
stationary. Both have magnitude strictly less than one.
On $T\setminus\{j\}$ use both unit signs on each isolated vertex
and the four axis directions on each isolated edge.
They serve a diamond by moving any one nonzero coordinate
inward while fixing the other. Choose inward signs at nonzero
isolated vertices.
Every row meeting $b$ has at most two other entries, since
$a$ is a leaf and the graph on $T$ is a matching with isolates.
Such rows improve by dominance. An active pair through $j$
avoiding $b$ has a nonzero other coordinate which must move
inward. The remaining rows are covered on the projected factors.
This costs $2^{n-2}$, giving a strict saving in total.

Finally, match two copies of $V$ along the graph edges.
For $S\subseteq V$ put $A=S\setminus N(S)$. Then $A$ is independent
and $N(A)\subseteq N(S)\setminus S$, so $|N(S)|\ge |S|$ by
the proved expansion if $A\ne\varnothing$, and directly otherwise.
Hall's theorem~\cite{Hall} says that a bipartite graph has a matching that covers one side
if every subset of this side has at least as many neighbors as elements. It gives a permutation matching. Its cycles have
length at least two, and even cycles can be split into edges.
\end{proof}

\section{Choosing speeds along odd cycles}\label{sec:cycles}

In this section all nonsingleton rows are unit pairs and triples.

\begin{theorem}\label{thm:cycles}
Suppose each vertex $i$ designates a neighbor $f(i)$ in $G$,
subject to two conditions.
\begin{enumerate}
\item Any two distinct vertices designating the same neighbor
are adjacent in $G$.
\item Every directed cycle of the arrows $i\to f(i)$ has odd length.
\end{enumerate}
Then $I(K)\le2^n$. If also $|N(P)|>|P|$ for every nonempty
independent set $P$, then $I(K)<2^n$.
In particular strictness holds whenever disjoint odd cycles in $G$
cover all the vertices.
\end{theorem}

For the last assertion direct each cycle cyclically. On each cycle
meeting $P$, all successors of members of $P$ are neighbors outside
$P$. Some predecessor of a member of $P$ is not one of these
successors, since otherwise taking two steps backwards would keep
one in $P$ and hence include the whole odd cycle. Thus the strict
inequality holds. For instance, a spanning family of disjoint
triple rows suffices, allowing arbitrary additional pairs and triples.

\subsection{The assignment on sign labels}

For every sign vector $w$ choose a set of high vertices. Call $i$
eligible if $w_i=w_{f(i)}$. We use the recursion
\[
 i\text{ is high}\quad\Longleftrightarrow\quad
 i\text{ is eligible and no high vertex designates }i .
\]
The only exception will be a cycle where the recursion has no
starting position.

Each component of the arrow graph consists of a directed cycle
with trees directed towards it. First apply the recursion off the
cycles, starting at the leaves. Along a cycle a vertex that is
ineligible or is designated by a high vertex from a tree must be
low. Starting there determines the rest by following the arrows.
If there is no such start, declare the whole cycle low. In the
absence of trees, on a nonconstant cyclic word the rule simply
takes the first, third and subsequent odd positions in each run
of eligible vertices.

\begin{lemma}\label{lem:cycle-signs}
Let $P$ be independent, and let $Z$ be disjoint from $P$ with
$N(P)\subseteq Z$. Prescribe arbitrary signs outside $Z$.
Some completion makes every vertex of $P$ high and every vertex
of $Z$ low. If $Z\setminus f(P)$ is nonempty, one can also
avoid the all-positive label.
\end{lemma}

\begin{proof}
The first hypothesis of Theorem~\ref{thm:cycles} makes $f$ injective
on $P$. Set $w_{f(p)}=w_p$ for every $p\in P$, so each $p$ is
eligible. On $U=Z\setminus f(P)$ require
$w_i=-w_{f(i)}$ wherever possible, making $i$ ineligible.
These instructions determine the signs along the arrows backwards
from known signs, except on cycles entirely in $U$ and the trees
of unassigned signs leading to them. We treat these exceptions below.

On components with no such exception, the recursion off the cycle
makes every $p\in P$ there high and every $z\in Z$ there low.
Indeed, in order from the leaves, all predecessors of $p$ belong
to $Z$, and each $z$ is either ineligible or designated by a
member of $P$. For a vertex off the cycle all its predecessors
are off the cycle as well.

If the cycle has a starting position for the recursion, any such
starting vertex is outside $P$ by the preceding tree argument and
eligibility of $P$. It is low as required. Continue around the
cycle by the same induction. If there is no start, the cycle
contains no vertex of $P$. Otherwise the cycle predecessor of a
member of $P$ belongs to $Z$, is eligible and hence is designated
by another member of $P$. That member must itself be on the cycle,
as a high tree predecessor would give a start. Repeating this
two-step move contradicts odd length and independence. Declaring
the whole cycle low therefore works.

Finally suppose a cycle lies entirely in $U$. Temporarily give
it all negative signs and finish the signs backwards in the trees.
The tree argument still applies. If no high tree vertex designates
a cycle vertex, the exceptional rule makes the whole cycle low.
Otherwise fix one cycle vertex $i$ so designated. Keep its negative
sign and let the signs alternate on every cycle edge except
$i\to f(i)$, where they agree. This is consistent by odd length.
Recompute the free signs in the trees by the same backwards rule.
The tree entering $i$ that supplied its high predecessor is
unchanged, since its only dependence on cycle signs is through
$w_i$. Thus $i$ is low, and every other cycle vertex is ineligible.
This resolves the exception.

Whenever $U$ is nonempty, either an opposite pair has been forced
or one of the exceptional cycles retains a negative sign. This
proves the additional assertion.
\end{proof}

\subsection{Illumination and a saving}

\begin{proof}[Proof of Theorem~\ref{thm:cycles}]
Use signs $-w$ with magnitudes three on high vertices and one
elsewhere. At a point $x$ take $P=\{i:|x_i|=1\}$ and
$Z=\{i:x_i=0\}$. The unit rows give independence and
$N(P)\subseteq Z$. Prescribe the signs of the nonzero entries and
apply Lemma~\ref{lem:cycle-signs}. On an active row with just one
nonzero entry, that entry is an endpoint, moving inward with speed
three against at most two units of adverse motion. On any other
active row at least two entries move inward with speed at least one
and at most one zero entry is present. Its speed is one. The active
box bounds also improve, proving strict entry.

Under the strict neighborhood hypothesis, omit the all-positive
label. At its neighbor obtained by flipping one fixed index $i$,
change the speed at $i$ to $1/2$. This vertex is ineligible at
that label and was already low. If $Z$ is nonempty, then
$Z\setminus f(P)$ is nonempty by the strict hypothesis when
$P\ne\varnothing$, and trivially otherwise. Thus the omitted label
is avoidable. The speed reduction cannot affect a high endpoint,
and two inward speeds still sum to at least $3/2$ against at most
one adverse unit. The same reasoning works if $Z$ is empty and
the matching label is retained.

If $Z$ is empty and all signs are positive, use the modified
neighbor. No coordinate is an endpoint, since each has a neighbor
and all entries are nonzero. On every active row involving $i$
some other entry moves inward with speed at least one, against
the adverse $1/2$. All other active rows improve as well.
This proves strictness.
\end{proof}

\section{Even cycles with a chord}\label{sec:chord}

We keep the graph $G$ of the unit system and now restrict row
sizes to at most three. A chord of a cycle is an edge of $G$
joining two nonconsecutive vertices on that cycle.

\begin{theorem}\label{thm:chord}
Suppose disjoint cycles cover every vertex of $G$ and each even
cycle among them has a chord. Then $I(K)\le 2^n$.
\end{theorem}

\begin{proof}
For every sign label $w\in\{-1,1\}^n$ we use direction signs
$-w$, with speed three at positions called high and one at all
other positions, called low. It suffices to achieve the following
at every $x\in K$.
\begin{itemize}
\item $w$ agrees with the signs of all nonzero entries,
\item every endpoint ($|x_i|=1$) is high and every zero is low.
\end{itemize}
Indeed an active row with one nonzero entry has an endpoint moving
inward at speed three against at most two units of adverse motion.
With at least two nonzero entries the gain is at least two against
at most one. This also handles the box bounds.

Work separately on each cycle, with indices taken cyclically.
Fix signs $s_i$ on the directed edges $i\to i+1$, all positive
in odd length and with product $-1$ in even length. Given the
label on this cycle, call $i$ eligible when
\[
 w_{i+1}=s_iw_i.
\]
Initially take every ineligible position low. In each run of
eligible positions take the first, third and subsequent odd
positions high and the rest low. If the entire cycle is eligible
take it all low. This last case is possible only in odd length.

First assume the cycle has a nonzero entry of $x$.
Prescribe signs on all nonzero entries. Call the sets of
endpoints and zeros on this cycle $P$ and $Z$, respectively.
Both neighbors of each endpoint belong to $Z$. Prescribe the
sign on its successor to make that endpoint eligible. At every
other zero require ineligibility. This determines the remaining
signs backwards from the next prescribed sign.

Starting at any ineligible position and proceeding around the
cycle gives every endpoint high and every zero low. In fact an
endpoint is eligible with a low zero predecessor, and a zero
is ineligible or follows a high endpoint. If all positions are
eligible, the predecessor of every endpoint is a zero and must
itself follow an endpoint. Taking repeated steps of size two
backwards would then put the entire odd cycle in $P$, which is
impossible. Hence in this case $P$ is empty, as required.
For a cycle of zeros in odd length a constant label suffices.

It remains to supply an all-low choice for a cycle of zeros in
even length. Fix a chord with ends $a,b$. An eligibility pattern
is realizable precisely when the number of ineligible positions
is odd. Indeed the product of the required successive sign ratios
must be one, and this suffices by propagation from one position.
Choose one label on this cycle with exactly
\[
 a,\quad a+1,\quad b
\]
eligible. Its high positions are exactly $a,b$, including when
$b=a+2$ so the three positions form a single run.
Change this particular label on the cycle to give only low
positions, independently of the labels on the other cycles.
Whenever the preceding construction for a cycle with a nonzero
entry used this label, both $a,b$ were nonzero since they were
high. The chord makes them neighbors, so neither could be an
endpoint. There was therefore no endpoint on this cycle.
The change preserves every required property and now serves
also the cycle of zeros.
\end{proof}

\section{Cycles and matched pairs}\label{sec:mixedcycles}

We continue with unit pairs and triples. Partition the vertices of
$G$ into blocks, each either a cycle of length at least three or
a matched pair, meaning two vertices joined by an edge of $G$.
For each matched pair and each chordless even cycle mark one
vertex $p$ of the block. Leave odd cycles and even cycles with
chords unmarked.

\begin{theorem}\label{thm:mixedcycles}
Suppose the partition and marks can be chosen so that every
triple row containing a marked vertex contains another vertex
of its block. Then $I(K)\le 2^n$, with strict inequality unless
$G$ consists of isolated edges.
\end{theorem}

There is no restriction on pair rows between marked vertices.
A triple cannot contain two marked vertices since it would have
to contain two vertices from each of two different blocks.
In particular we get strictness in Theorem~\ref{thm:chord}.

\begin{proof}
If there are no triples, Lemma~\ref{lem:graph} applies. Assume
there is a triple. As before, the direction associated with a
label $w$ has signs $-w$. We will first construct a list using
all labels, together with a rule assigning a label to each point.
We will then remove one label by modifying some of its neighbors.
An \emph{old use} of a label means a point assigned to it by the
initial rule.

\smallskip
\noindent\emph{High and low positions.}
On each cycle use the eligibility rule in Section~\ref{sec:chord}
and its prescription for the labels when some entry is nonzero.
Use the all-low modification there only on even cycles with a
chord. If the whole cycle vanishes, use the negative constant
label in odd length and the modified all-low label in even
length with a chord. On an entirely zero chordless even cycle
use a label with $p$ the sole eligible position. There are two
such labels, opposite in every sign, since the number of
ineligible positions is odd. We will choose between them below.

On a matched pair $(p,q)$, with $p$ marked, make $q$ high and $p$
low for equal signs, and $p$ high and $q$ low for opposite signs.
Match signs at nonzero entries. With just one nonzero entry,
choose the other sign to make the nonzero position high.
With two zeros use opposite signs, leaving the sign at $p$ free.

Every endpoint is now high. A high zero can occur only at a
marked vertex of an entirely zero block. Its sign is still free
without changing any high or low status, since we can reverse
all signs on that block.

\smallskip
\noindent\emph{Speeds.}
Give low positions speed one and unmarked high positions speed
eight. Apply Lemma~\ref{lem:sign-recursion} to the graph induced by
the marked high positions, using the signs at these positions.
Give the independent set selected by the lemma speed four and
the remaining marked high positions speed three. For a given
point we can finish choosing its label so that this selected set
contains every marked endpoint. In fact the marked endpoints are
independent and all their neighbors in the induced graph are
high zeros, with signs free independently on distinct blocks.

We now check the active rows. On an active pair with one zero the endpoint wins the comparison.
In particular if both positions are marked and high, the endpoint
has speed four and its neighbor speed three by independence.
On an active triple with a high zero, another entry of its block
occurs and is zero. The third entry is an unmarked endpoint,
so its speed eight beats at most four plus one. All other active
triples have only low zeros. One endpoint beats two adverse
units, and two inward speeds beat one adverse unit. Active box
bounds improve as well.

In what follows we reduce one low speed to $1/2$ at one label.
This always preserves its old uses. A low position is never
an endpoint there. On a row with just one nonzero entry only
adverse motion can decrease. On an active triple with two nonzero
entries the zero is low, so the inward sum is still at least
$3/2$ against at most one.

\smallskip
\noindent\emph{When there are only matched pairs.}
The same case applies if every cycle is even and no triple meets
any cycle, since we may then split each cycle into matched pairs
and mark either end of each pair. Take $w$ with all $q$ positions
high. In any old use of $w$ all $q$ entries are nonzero. Choose
$l$ among them adjacent to another $q$, possible since a triple
contains at most one mark. Thus $l$ cannot be an endpoint at
an old use of $w$.

Omit $w$ and use instead its neighbor with sign $l$ flipped,
slowing the now low position $l$ to $1/2$. Every endpoint at an
old use of $w$ still moves inward at speed eight. A zero has
speed one except possibly the mate of $l$, whose speed is at
most four. In an active pair with a zero the endpoint suffices.
In an active triple with a zero the other two entries are
unmarked, so at least one still moves inward at speed eight
against at most $4+1/2$. Rows without zeros improve since any
other inward unit beats the adverse half-unit and the box
constraint at $l$ is slack. This proves strictness in this case.

\smallskip
\noindent\emph{The label to omit when using cycles.}
We now have an odd cycle or a triple meeting a cycle.
Take $w$ with all $q$ positions high and the constant positive
label on every odd cycle. At every old use of $w$ all $q$
entries are nonzero. Also every odd cycle has all entries
nonzero and no endpoint. Indeed the positive label excludes
the entirely zero cycle by our choice above. Full eligibility
then excludes endpoints by Section~\ref{sec:chord}, and every
eligible zero would have to follow an endpoint.

On each even cycle specify a first vertex $v$ as detailed below.
Write $i$ for its predecessor and $h$ for the predecessor of $i$.
Use in $w$ a label with $i$ the sole ineligible position.
The high positions alternate starting at $v$ and ending at $h$.
Flipping $i$ shifts the unique ineligible position back to $h$
and makes $i$ first, reversing the high and low classes.
Flipping $h$ instead leaves three ineligible positions, namely
$h$, its predecessor and $i$, and removes only $h$ from the
high positions. For a cycle with a chord, choose the reserved
all-low label in Section~\ref{sec:chord} to avoid these three
labels. This is possible because the three eligibility patterns
are distinct and the reserved pattern has two opposite realizations.
Indeed the reserved pattern has three eligible positions. It can coincide with one of the three patterns only in
length four, where it has one ineligible position, or in length six, where it has three.
In these cases we take the realization that is not one of the three labels.

For either label with a single ineligible position the block
cannot be entirely zero at an old use. In particular on a
chordless even cycle our choice for the entirely zero block has
only one high position, whereas these labels have at least two.
Thus the first position is nonzero. If it is not an endpoint,
there is no endpoint on this block and only the ineligible
position can be zero. Indeed the predecessor of any endpoint
other than the first position is an eligible zero, so it must
follow an endpoint. Repeating the two-step move brings us to
the first position.

\smallskip
\noindent\emph{Choosing the cycle and the position $l$ to flip.}
If there is an odd cycle, distinguish one and take any $l$ on it.
Otherwise a triple meets an even cycle. In this case call a
neighbor outside a cycle available if it is on another cycle or
is the unmarked $q$ of a matched pair. Use the first applicable
case below to distinguish an even cycle and choose its first
vertex $v$. Keep $i,h$ as above and take $l=h$.
\begin{enumerate}
\item If consecutive vertices $i,v$ of some cycle have a common
available neighbor $t$, use this cycle with this $v$. Make $t$
first on its own cycle if it lies on one.
\item If a cycle has a chord joining two positions of the same
parity, start that cycle at one end $v$ of the chord.
\item Otherwise choose a cycle with a vertex $v$ having an
available neighbor $t$, and make $t$ first on its own cycle if
it lies on one.
\end{enumerate}
These cases suffice. A triple within one even cycle gives a
same-parity chord. A triple crossing from a cycle to other
blocks offers an available neighbor since it cannot contain
two marked vertices, and an external marked member of a matched
pair requires its mate.

In each case $v$ has a high nonzero neighbor at every old use
of $w$, either $t$ or the other chord end. Thus the distinguished
cycle has no endpoint and its only possible zero is $i$.
In cases 2 and 3 every triple through $l,i$ lies entirely on
that cycle. An external third vertex would be available, since
a marked $p$ on a matched pair would lack its mate, and the
consecutive vertices $l,i$ would give case 1.

Whether the distinguished cycle is odd or even, start each
as yet unspecified even cycle having a neighbor of $l$ at
such a neighbor. Start any remaining even cycles arbitrarily.
Thus on any other even cycle meeting the neighborhood of $l$,
the first vertex has a nonzero neighbor at old uses of $w$,
namely $l$ or, for a previously specified start $t$, the
vertex $v$. Hence this cycle has no endpoint there either.

\smallskip
\noindent\emph{Changing neighbors of $w$.}
For each other even cycle whose ineligible position $z$ is
adjacent to $l$, consider the label obtained by flipping $z$
in $w$. At this label lower the entire corresponding cycle to
speed one. This preserves all old uses of the changed label.
Indeed $l$ is still nonzero there by the distinguished cycle
label, so the new first vertex $z$ cannot be an endpoint and
there is no endpoint on that cycle. Moreover an old use of $w$
with $x_z=0$ can switch to this label. Only a zero sign changes
and there was no endpoint on the cycle at $w$ either.

If the distinguished cycle is even, do the same for $z=i$ on
that cycle whenever case 1 applies or $i$ has a neighbor of
its own parity there. Now at the flipped label the new first
vertex $i$ has a high nonzero neighbor, either $t$ in case 1
or the same-parity neighbor after the high positions interchange.
Again the cycle has no endpoint at either label. All these
changes concern distinct neighbors of $w$. At $w$ and in the
old uses of these neighbors there are no high zeros, since
every matched pair has $q$ high, and every even cycle has only
one ineligible position. Thus variations among marked high
speeds cause no problem. Any retained endpoint has speed at
least three against at most two units. If several switches
are possible use just one.

\smallskip
\noindent\emph{Removing $w$.}
At the neighbor obtained by flipping $l$ reduce its speed to
$1/2$. It is ineligible there, so the earlier argument for
slowing a low position applies to all old uses of this neighbor.
Use this label for every old use of $w$ still needing a replacement.
On the distinguished odd cycle, if chosen, all entries are
nonzero. On the distinguished even cycle, if chosen, the only
possible zero $i$ stays low, and all high positions except $l$
remain high. Every endpoint therefore retains high status and
no zero is high. All rows avoiding $l$ improve.

The box constraint at $l$ is slack. On an active row containing
$l$ with no zero, another inward unit beats the adverse half-unit.
An active pair at $l$ with a zero would make $l$ an endpoint.
In an active triple through $l$ with a zero, if the zero is
a matched $p$, its mate $q$ contributes eight. Otherwise the
only remaining possibility is $i$ on the distinguished even
cycle. The preceding switches exclude case 1 and any neighbor
of $i$ of its own parity on the cycle. Thus the third entry is
on the same cycle in the original high class, distinct from $l$
and still high. Its gain of at least three beats $1+1/2$.
This proves strictness.
\end{proof}

\section{A bound using large degrees}\label{sec:dense}

In this section all nonsingleton rows are unit pairs and triples.
After stripping isolated vertices and isolated edges, suppose
$m\ge3$ vertices remain. Write $K'$ for the body on these
coordinates, $G$ for the reduced graph, $N_i$ for the neighbors
of $i$, and $d_i=|N_i|$. Thus $I(K)/2^n=I(K')/2^m$.
For a proper subset $Y$ write $K'_{-Y}$ for the projection deleting
the coordinates in $Y$.

\begin{theorem}\label{thm:dense}
Take a set $J$ of vertices at pairwise graph distances at least
three. Let $U$ be the union of $J$ with all triple rows disjoint from
$J$. Write $\mathcal N$ for the collection of distinct sets $N_i$
with $i\in U$. Then
\begin{align*}
 \frac{I(K)}{2^n}
 &\le 2^{-|J|}+2^{-m}\sum_{Y\in\mathcal N}I(K'_{-Y})\\
 &\le 2^{-|J|}+\sum_{Y\in\mathcal N}
       2^{-|Y|}\bigl(1+(m-|Y|)\ln 6\bigr).
\end{align*}
\end{theorem}

\begin{proof}
Call a coordinate an endpoint if its absolute value is one.
First cover all points of $K'$ with an endpoint in $U$.
An endpoint at $i$ forces every coordinate of $N_i$ to vanish.
The section with those coordinates zero agrees with the projection
deleting them, by sign symmetry and convexity. A direction serving
a point of the projection therefore serves the corresponding
point of this section when extended by zeros. Indeed every
relative interior point of the section is interior to $K'$,
since it is a strict contraction towards zero of some point of
the section and zero is interior. One projected list per distinct
$N_i$ suffices.

For all remaining points, hold $J$ fixed. No row contains two
members of $J$. Each pair meeting $J$ leaves an outside singleton
constraint with positive right side. A triple meeting $J$ at $j$
leaves an outside pair constraint of radius $1-|x_j|>0$.
Order these pairs first, grouped by $j$, and then take all
original pairs disjoint from $J$ at radius one. Pairs from two
different groups in the first part cannot share an outside
coordinate, since it would give a path of length two between
their indices in $J$. Thus radii are nondecreasing on incident
pairs in this one fixed order, for all points under consideration.

Apply Lemma~\ref{lem:ordered-pairs} on the outside coordinates.
Use the same ranking with distinct magnitudes between one and
$3/2$. This works because on each active pair with a zero entry
only the strict comparison matters, and every nonzero entry moves
inward. The remaining triples are disjoint from $J$. If active,
such a triple has at least two nonzero entries since none of
its coordinates is an endpoint. They gain at least two in the
inward derivative against an adverse cost of at most $3/2$.
This proves strict entry with a total of $2^{m-|J|}$ directions
for the remaining points, proving the first inequality.

For the second inequality, in dimension $p=m-|Y|\ge1$ the
projection still has unit rows of size at most three, by setting
the deleted coordinates to zero. Lemma~\ref{lem:net}(b) with $b=3$ gives the bound
$2^p(1+p\ln6)$ for its illumination number.
\end{proof}

\begin{corollary}\label{cor:dense}
Let $d$ and $\Delta$ be the minimum and maximum degrees of the reduced graph $G$ on the $m$ remaining coordinates. Then
\[
 \frac{I(K)}{2^n}\le
       2^{-m/(1+\Delta^2)} + m(1+m\ln 6)\,2^{-d}.
\]
The ratio tends to zero if $m\to\infty$,
$d\ge(2+\eta)\log_2 m$ for a fixed $\eta>0$, and
$\Delta=o(\sqrt m)$. Without any upper degree condition,
$d\ge2\log_2 m+2$ suffices for $I(K)<2^n$ when $m\ge5$.
\end{corollary}

\begin{proof}
Greedily select vertices, discarding after each choice its ball
of radius two in the original reduced graph. Each such ball has
at most $1+\Delta^2$ vertices. Apply Theorem~\ref{thm:dense}
and bound the number of distinct neighborhoods by $m$.
The asserted limit follows term by term. For the last claim
use just one vertex in $J$. The bound is then at most
$1/2+(1/m+\ln 6)/4<1$.
\end{proof}

\subsection{Deleting a universal vertex}

A vertex is universal if it is adjacent to every other vertex.
As in the rest of this section we use unit pairs and triples.
Here we return to the full graph, allowing components of every size.

\begin{theorem}\label{thm:universal}
Suppose $G$ can be built from single vertices by taking disjoint
unions and adjoining universal vertices. Then $I(K)\le2^n$,
with equality exactly when the graph consists of isolated vertices
and isolated edges, equivalently when $K$ is a parallelotope.
\end{theorem}

\begin{proof}
We argue by induction on $n$. A matching and isolated vertices
give a product of planar diamonds and intervals, with the claimed
count. Disjoint unions are handled by taking products. It remains
to handle a universal vertex $i$ in a connected graph of order at
least three. Let $L$ be the projection deleting $i$. At height
$x_i=0$ we use $I(L)$ directions, extended by zero as before.
The defining rows of $L$ come from deleting $i$ from the rows,
discarding empty rows. Its graph is $G-i$, which belongs to
the same class. Indeed deleting any vertices from the construction
preserves the two operations on the remaining vertices.

For $x_i\ne0$ all other coordinates are strictly below one in
absolute value. Give $i$ inward speed four. Hold a set $J$ of
other coordinates fixed, where either $J$ is a singleton or
we take at most one vertex per component of $G-i$.
Use Lemma~\ref{lem:ordered-pairs} on the remaining coordinates
for rows avoiding $i$, with the same ordering as in
Theorem~\ref{thm:dense}. Indeed no row avoiding $i$ contains
two held coordinates, and shortened pairs from different held
indices are disjoint. Use distinct magnitudes between one and
$3/2$ as before. Any active triple avoiding both $J$ and $i$
has at least two nonzero entries. The rows meeting $i$ improve
when active by the dominant speed four. Including the two signs
at $i$ this gives
\[
 I(K)\le I(L)+2^{n-|J|}.
\]
An empty set of remaining coordinates uses one empty choice.

If $G-i$ has a component of order at least three, induction and
$|J|=1$ give strictness. Otherwise, when $G-i$ has at least
two components choose $|J|\ge2$, giving strictness again.
The remaining case is a triangle on three vertices. With the
triple row the body is the crosspolytope, served by the six axial
directions at its vertices. Without that row Theorem~\ref{thm:cycles}
for a triangle gives strictness. The proof of that theorem
does not use this induction.
\end{proof}

\section{Triple constraints with a transversal triple}\label{sec:triples}

In this section $K$ is the intersection of $[-1,1]^n$ with
inequalities
\begin{equation}\label{eq:unit-rows}
 \sum_{l\in E}|x_l|\le1
\end{equation}
on a family of pairs and triples of coordinates.

\begin{theorem}\label{thm:triples}
Suppose a triple $T$ in the family meets every triple in the family.
Then
\[
 I(K)\le 7\cdot 2^{n-3}.
\]
In particular this holds for any nonempty pairwise intersecting
family of triples, with arbitrary additional pairs.
\end{theorem}

We will hold two coordinates of $T$ fixed, obtaining constraints
on the remaining coordinates with varying right sides. Lemma~\ref{lem:ordered-pairs}
explains why just one ordering of the resulting pairs suffices
for a range of right sides.

\begin{proof}[Proof of Theorem~\ref{thm:triples}]
Write $m=n-3$ and call the coordinates off $T$ the outside
coordinates. Fix a cyclic order on $T$. For each of its three
cyclic readings $i,j,k$, take two lists. Use velocity
$\pm(2m+1)$ at $i$ and zero velocity at $j,k$.
Ignore rows containing $i$ when choosing the outside directions.
The other rows have at most two outside entries. For the rows
with exactly two, use Lemma~\ref{lem:ordered-pairs} on their outside
pairs. Order the classes as follows.
\begin{enumerate}
\item triples meeting $T$ only at $j$,
\item triples meeting $T$ only at $k$,
\item pairs outside $T$.
\end{enumerate}
Use a fixed order within each class. When $m=0$ there is just one
empty choice outside.

Given $x$ nonzero on at least one coordinate of $T$, choose a
cyclic reading satisfying
\[
 x_i\ne0,\qquad |x_j|\ge |x_k|.
\]
If exactly one coordinate is nonzero put it first. With two nonzero
entries put first the one followed by another nonzero entry. With
all three nonzero at least one of the cyclic comparisons holds.
Use the inward sign at $i$. All active rows containing $i$ improve,
since the other two entries cost at most $2m$ in total.

As $T$ itself occurs in \eqref{eq:unit-rows},
$|x_j|+|x_k|\le1-|x_i|<1$. Rows on the held coordinates alone are
therefore slack, and every other row avoiding $i$ has a strictly
positive right side after subtracting its held contributions.
The three classes of outside pairs have radii
\[
 1-|x_j|\ \le\ 1-|x_k|\ \le\ 1,
\]
respectively. All remaining outside singleton constraints can
be combined by taking minima. The lemma now applies, including
at ties. This costs $6\cdot 2^m$ directions.

When $x$ vanishes on $T$, take one more list with zero velocity on
$T$ and the outside list for all surviving pairs, now at radius one.
All active rows have at least one outside entry. When $m=0$ this
case is just the origin and needs no additional light. This proves
the stated count.
\end{proof}

\paragraph{Unequal weights.}
The proof also allows a fixed coefficient $c_j\in(0,1]$ on
coordinate $j$ in every triple meeting $T$ only at $j$, leaving
the outside coefficients equal to one. Use the cyclic comparison
$c_j|x_j|\ge c_k|x_k|$ and first speed $(2m+1)/\min_{l\in T}c_l$.
The same order works, now with radii $1-c_j|x_j|$, $1-c_k|x_k|$
and one. In triples meeting $T$ in two coordinates we can also
allow arbitrary positive coefficients at most one, enlarging the
first speed to take account of their minimum. A residual outside
singleton still has positive right side after division by its
coefficient. The row on $T$ itself is unchanged.

\begin{corollary}\label{cor:triple-blocks}
Partition the coordinates into $q$ blocks, each with a system as in
Theorem~\ref{thm:triples}, allowing also unused coordinates. In
addition allow arbitrary unit pair inequalities between coordinates
outside all the distinguished triples, even across different blocks.
Then
\[
 I(K)\le (7/8)^q\,2^n.
\]
\end{corollary}
\begin{proof}
Independently select one of the seven cases on each distinguished
triple, including the sign of the fast entry when present. Use
$m=n-3q$ for the total number of outside coordinates, and use
$2m+1$ for every fast speed. In each block the pair constraints
obtained from triples have the order used above. List these pairs
block by block, followed by all original outside pairs of radius one.
Pairs from different blocks in the first part of the list are
disjoint. Thus the local ordering hypothesis of
Lemma~\ref{lem:ordered-pairs} holds even though the radii in
different blocks need not be comparable in the prescribed order.
One outside list suffices per combination, giving at most
$7^q2^m$ choices. If $m=0$ omit the all-zero direction.
\end{proof}

\part{Weighted inequalities}\label{part:weights}

\section{Overlapping weighted stars}\label{sec:weights}

Write $Q=[-1,1]^n$.

Partition the coordinates into a set $U$ of centers and a set $V$ of
leaves. For each $i\in U$ let $L_i\subseteq V$ be nonempty, and let
$a_{ij}>0$ for $j\in L_i$, with $\sum_{j\in L_i}a_{ij}=1$.
The sets $L_i$ may overlap arbitrarily, including repetitions.

\begin{theorem}[Weighted stars]\label{thm:weighted-stars}
For every such family, the convex body
\begin{equation}\label{eq:weighted-body}
 K=\left\{x\in Q:\ |x_i|+\sum_{j\in L_i}a_{ij}|x_j|\le1
                 \quad(i\in U)\right\}
\end{equation}
satisfies $I(K)\le2^n$.
\end{theorem}

The next section gives a better bound. We first give a
construction with one direction for each sign vector, which is used again in Sections~\ref{sec:transversal} and~\ref{sec:matrices}.
We note that $\tfrac12 Q\subseteq K$.

\begin{lemma}\label{lem:weighted-targets}
The body in \eqref{eq:weighted-body} is the convex hull of the
following finite set of points. Take $x_j\in\{-1,0,1\}$ on $V$,
put $P_V=\{j\in V:x_j\ne0\}$ and take both choices of sign in
\[
 |x_i|=1-\sum_{j\in P_V\cap L_i}a_{ij}\qquad(i\in U)
\]
independently at each center.
\end{lemma}

\begin{proof}
In a fixed closed orthant on $V$, the leaf projection is a box and
each center ranges over a symmetric interval whose radius is affine
in the leaf coordinates. Express a leaf projection as a convex
combination of vertices of this box. The corresponding weighted sum
of the center intervals gives exactly the allowed interval at each
center, since their radii add with the same weights. These choices
can be made independently. Over each box vertex take the convex hull
of the endpoint choices at the centers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weighted-stars}]
The empty family gives the cube. Otherwise choose $0<\delta<1$ and
$H>1/\min_{i\in U,\,j\in L_i}a_{ij}$, taking the minimum over all incidences
$i\in U$, $j\in L_i$. For each sign $w$ use a direction with signs
$-w$, magnitude one on the centers and magnitude either $H$ or $\delta$
on each leaf. Call leaf $j$ high, with magnitude $H$, exactly when
\begin{equation}\label{eq:leaf-parity}
 w_j\prod_{i:\,j\in L_i}w_i=1 .
\end{equation}
Otherwise it is low, with magnitude $\delta$. The high magnitudes may
also vary by leaf if they satisfy the same strict lower bound.

At a point of Lemma~\ref{lem:weighted-targets} prescribe $w$ to agree
with $x$ at each nonzero coordinate. Choose the free center signs
to maximize the number of high leaves in $P_V$. Next choose the free
leaf signs to make every leaf outside $P_V$ low. If $x_i=0$ on $U$,
then $L_i\subseteq P_V$ and some leaf of $L_i$ is high. Otherwise
reversing $w_i$ would make all of $L_i$ high without changing any
other leaf, a contradiction to maximality.

Every active cube bound moves strictly inward. In a row $i$ of
\eqref{eq:weighted-body} with $x_i\ne0$, the one-sided directional
derivative of the left side is at most $-1+\delta<0$. In a row with
$x_i=0$ it is at most $1-a_{ij}H<0$ using a high leaf $j\in L_i$.
Thus a small positive step enters the interior. Lighting these points
suffices since a direction entering at one positive-weight term of a
convex combination enters at the combination after scaling the step.
\end{proof}

\section{A sharp gap for weighted stars}\label{sec:blocks}

For the polytopes \eqref{eq:weighted-body} we can group each center
with just one of its leaves. The resulting blocks concern the
choices of directions. A defining inequality may still involve
leaves from several blocks.

\begin{theorem}\label{thm:blocks}
For each $i\in U$ choose $f(i)\in L_i$ and write
$d_j=|\{i:f(i)=j\}|$ for $j\in V$. Then
\begin{equation}\label{eq:block-product}
 I(K)\le 2^{|\{j\in V:d_j=0\}|}
              \prod_{j\in V:\,d_j>0}(2^{d_j}+2).
\end{equation}
If the $L_i$ are distinct singletons, including the empty family of
rows, $K$ is a parallelotope and $I(K)=2^n$. In every other case
\[
 I(K)\le \tfrac34\,2^n .
\]
This bound is attained in every dimension $n\ge3$.
\end{theorem}

\begin{proof}
We use the points of Lemma~\ref{lem:weighted-targets}.
If $U$ is empty the body is a cube. Otherwise write $a$ for the
smallest positive row weight and choose $0<\delta<1$ and
$H>(1+\delta)/a$. Use magnitude one at all centers. Leaves have
magnitude $H$ when high and $\delta$ when low.

Here is a sufficient test at a listed point. Require every nonzero
leaf to move inward and every zero leaf to be low. For a row
containing a high leaf, its center has absolute value strictly less
than one, and the derivative of the left side of
\eqref{eq:weighted-body} is at most
\[
 1-aH+\delta<0,
\]
regardless of the direction at the center. Indeed all the adverse
zero leaves together cost at most $\delta$. For a row containing no
high leaf require its center to be nonzero and move inward. The
derivative is then at most $-1+\delta<0$. These choices also improve
every active bound of the outer cube, so a short step enters the
interior.

For each $j$ with $d_j>0$ make one block from $j$ and the centers
assigned to it. Use two directions with $j$ high, one of each sign
there, and arbitrary fixed signs at the centers. Also use $2^{d_j}$
directions with $j$ low, one fixed sign there and all choices of signs
at the centers. If $x_j\ne0$ take the high choice moving inward.
If $x_j=0$, every assigned center is nonzero because its row has
positive weight on $j$. Take the low choice moving inward at all
these centers. Give each unassigned leaf the two low choices.
Combining one choice per block and per unassigned leaf meets the
sufficient test above. This proves \eqref{eq:block-product}.

A block with $d_j\ge2$ contributes the factor
$(2^{d_j}+2)/2^{d_j+1}\le3/4$ relative to the full sign count.
If two rows intersect, assign both centers to a common leaf to
obtain the claim.

Suppose the rows are disjoint and some row $i$ contains two distinct
leaves $j,k$. Use a block on $i,j,k$ in place of the block for $i$.
For the four pairs of leaf signs, make $j$ high and $k$ low when
the signs agree, and $k$ high and $j$ low when they differ. Fix the
center sign arbitrarily in these four choices. When at least one of
$x_j,x_k$ is nonzero, choose inward signs at all nonzero leaves of
the pair. If exactly one is zero, choose its sign to make that leaf
low. Thus there is always an inward high leaf. When both are zero
the center is nonzero. Use two further choices with both leaves low
and fixed leaf signs, allowing either sign at the center. This block
costs six directions for three coordinates. Use the previous blocks
for the remaining rows and the two low choices for each unused leaf.
The same sufficient test proves the bound. If all the disjoint rows
are singletons the factors are planar diamonds and intervals, so the
body is a parallelotope. In its own cube coordinates it requires
every inward sign at the vertices.

For sharpness take two centers and a single common leaf $t$. The
body is
\[
 \max(|x_1|,|x_2|)+|t|\le1 .
\]
The four vertices $(\pm1,\pm1,0)$ require four distinct center sign
pairs, with each center magnitude strictly larger than the leaf
magnitude. At $(0,0,\pm1)$ the leaf must move inward with magnitude
strictly larger than both center magnitudes. These six vertices
therefore need six directions. Adding $n-3$ unused leaves takes the
product with a cube. Over each vertex of this cube the same six
directions are needed in projection, and different cube vertices
require disjoint sign patterns in the extra coordinates. This gives
the claimed sharpness.
\end{proof}

\section{Transversals and blocks with several leaves}\label{sec:transversal}

We give two further bounds for \eqref{eq:weighted-body}. Write
$m=|U|$, $v=|V|$ and assume $m>0$. Use $a$ for the least positive
row weight, $0<\delta<1$ and $H>(1+\delta)/a$.

\subsection{Keeping minimal high sets}

Call $S\subseteq V$ a transversal if it meets every $L_i$, and let
$T$ count the transversals. For a fixed leaf signing $s$, vary the
center signs and consider the distinct high sets
$S(w)$ from \eqref{eq:leaf-parity} with $w_V=s$. Let $t(s)$ count
the inclusion-minimal members among those sets that are transversals.

\begin{proposition}\label{prop:minimal-transversals}
We have
\[
 I(K)\le 2^m(2^v-T)+\sum_{s\in\{-1,1\}^V}t(s).
\]
\end{proposition}

\begin{proof}
Keep all labels whose high set is not a transversal. For every given
high set the center signs determine the leaf signs uniquely, giving
the first term. For each $s$ also keep one label per minimal
transversal counted by $t(s)$.

At a listed point assigned a discarded label by the proof of
Theorem~\ref{thm:weighted-stars}, the original high set is contained
in $P_V$. Choose a retained label with the same leaf signs and a
transversal high set contained in the original one. Every zero leaf
stays low and every nonzero leaf moves inward. Each row has an
inward high leaf, so the center signs may change arbitrarily by the
derivative estimate of Theorem~\ref{thm:blocks}. This proves coverage.
\end{proof}

For example, take $m=v=4$ and $L_i=V$ at every center. The minimum
in \eqref{eq:block-product} is $144$, by the five partitions of four.
Here only the empty set fails to be a transversal, and the high
sets for each $s$ form a complementary pair. Two signings give one
nonempty set each, and the other fourteen give two each. The bound
above is $16+2+28=46$. The next construction gives the exact value
$32$ in this example.

\subsection{Several common leaves}

\begin{theorem}\label{thm:common-blocks}
Partition the centers into nonempty groups $U_1,\ldots,U_h$ and
choose mutually disjoint nonempty leaf sets $V_1,\ldots,V_h$ with
$V_l\subseteq L_i$ for every $i\in U_l$. Then
\[
 I(K)\le 2^{v-\sum_l |V_l|}
          \prod_{l=1}^h \left(2^{|U_l|}+2^{|V_l|}\right).
\]
In particular, if $L_i=V$ for every center then
$I(K)=2^m+2^v$, allowing different positive weights at different
centers.
\end{theorem}

\begin{proof}
In a block $U_l,V_l$, first allow all $2^{|U_l|}$ choices of center
signs with every leaf low and fixed leaf signs. Use these directions
at the points of Lemma~\ref{lem:weighted-targets} at which all block leaves vanish. At these points every center in the block is
nonzero, so take all center signs inward.

For the other choices put the sign vectors on $V_l$ in a cyclic
order in which consecutive vectors differ at just one coordinate.
Such an order starts with the two signs in dimension one. To add a
coordinate take one copy of the list in forward order with new sign
positive and a second in reverse order with new sign negative.
Mark on each vector the coordinate changed in passing to its cyclic
successor. Use one direction per vector, pointing with the opposite
signs on the leaves, making only the marked leaf high, and fixing
the center signs arbitrarily.

If some block leaf is nonzero, the sign vectors agreeing with the
point on all nonzero block leaves form a nonempty proper face of the
sign cube. Some member has successor outside that face, since a
nonempty set closed under the successor contains the entire cycle.
Its marked coordinate is therefore nonzero. This choice makes an
inward leaf high in every row of the block and leaves all zero
coordinates on the leaf side low. Combining the choices across blocks
and giving every unused leaf its two low choices satisfies the
derivative test of Theorem~\ref{thm:blocks}, even for rows containing
leaves from other blocks.

If every row uses all of $V$, take one block for the upper bound.
For the lower bound consider first the $2^m$ points with all centers
at signed endpoints and all leaves zero. Each needs its own center
signs. In every row a light $d$ serving this point must satisfy
\[
 |d_i|>\sum_{j\in V}a_{ij}|d_j|.
\]
The $2^v$ points with the roles reversed each need their own leaf
signs and the strict reverse inequalities in every row. Indeed in
either case these inequalities follow from the directional derivative
of the active row, with endpoint coordinates moving inward. No light
serves points of both types. This proves equality.
\end{proof}

\section{Weighted rows with one center}\label{sec:centers}

Partition the $n$ coordinates into centers $i\in U$ and leaves
$j\in V$, writing their values as $x_i$ and $y_j$ respectively.
In the unit box impose a nonempty finite list of rows
\begin{equation}\label{eq:center-row}
 |x_i|+\sum_{j\in L}a_j|y_j|\le1,\qquad
 i\in U,\quad L\subseteq V,\quad 1\le|L|\le2,\quad 0<a_j<1 .
\end{equation}
The center, leaf set and coefficients may vary from row to row.
In particular the same center may occur in arbitrarily many rows,
with arbitrary overlaps among their leaf sets. We also allow finitely
many inequalities on leaves alone of the form
$\sum_{j\in L}a_j|y_j|\le1$, where $1\le|L|\le3$ and $0<a_j<1$.

\begin{theorem}\label{thm:centers}
The resulting body $K$ satisfies
\[
 I(K)\le 3\cdot 2^{n-2}.
\]
The bound is attained in every dimension $n\ge2$.
\end{theorem}

In this section $N(i)$ is not a set of neighbors in a graph on all coordinates. For a center $i$ let $N(i)$ be the union of all its leaf sets.
For $S\subseteq U$ put $N(S)=\bigcup_{i\in S}N(i)$.
An endpoint center, meaning $|x_i|=1$, forces every leaf in
$N(i)$ to vanish. Conversely, one nonzero leaf in $N(i)$ implies
$|x_i|<1$, even for rows at $i$ that do not use this leaf.

\begin{proof}
Fix $0<c<1/2$ smaller than every leaf coefficient and $h<1$
greater than every leaf coefficient. In every construction
a nonzero leaf will move inward with speed at least one and
a zero leaf with speed at most one. This suffices for the rows
on leaves alone. Indeed an active one has at least two nonzero
entries of total weight at least one, against at most one adverse
entry of weight less than one.

\smallskip
\noindent\emph{Centers with at most one neighbor.}
A center with no neighbor gives an interval factor. For a center
with just one neighbor we can always add the two choices of unit
velocity in that coordinate. In any active row there the center
is nonzero since the leaf coefficient is strictly below one.
Moving the center inward at speed one suffices by the leaf property.
Thus when some center has at least two neighbors we can first
remove the centers with fewer neighbors, keeping all leaves, and
add the removed centers back at a factor of two apiece.

If every center has at most one neighbor, take an incident pair
$i,j$. In these two coordinates use the three choices
\[
 (0,1),\qquad (1,-1),\qquad (-1,-1).
\]
For $y_j<0$ the first choice works since $x_i$ cannot be an
endpoint and $y_j$ moves inward. For $y_j\ge0$ choose one of
the others moving $x_i$ inward if nonzero. On all remaining
coordinates take both unit signs. This gives the required count.

\smallskip
\noindent\emph{An injective assignment.}
Assume henceforth that each center has at least two neighbors.
Call leaves with speed one ordinary. Whenever a set of centers
admits an injective assignment $f(i)\in N(i)$ to ordinary leaves,
use the following directions on these centers and the ordinary
leaves. For a sign label $w$ take direction signs $-w$ and
center speeds
\[
 3\quad\text{if }w_i=w_{f(i)},\qquad h\quad\text{otherwise}.
\]
Prescribe $w$ to match the signs at nonzero entries. Give each
endpoint center speed three by choosing the sign of its assigned
leaf, which vanishes. Fill in the remaining ordinary leaf signs
arbitrarily, then choose each zero center sign to give speed $h$.

Consider an active row of such a center in which all nonzero
leaves have speed one and all zero leaves have speed at most one.
An endpoint beats two adverse terms. A nonzero center below its
endpoint has at most one zero leaf in an active row and gains
at least $h$, greater than the weight of that leaf. At a zero
center both leaves must be nonzero, since a single leaf cannot
give a tight row. They gain at least one against $h$.

\smallskip
\noindent\emph{Strict expansion.}
Suppose $|N(S)|>|S|$ for every nonempty $S\subseteq U$.
Hall's theorem~\cite{Hall} gives an injective assignment for all centers.
Make all leaves ordinary. On leaf labels with an odd number of
negative signs use the preceding rule with all center signs.
On each even leaf label use just one direction, with every center
velocity zero. The total is
\[
 2^{n-1}+2^{|V|-1}\le 3\cdot2^{n-2}.
\]
If some leaf vanishes we can use odd parity. Indeed for a nonempty
set $P$ of all endpoint centers the signs on $N(P)$ are free
initially, and only $|P|$ of them are prescribed by the assignment.
When $P$ is empty every zero leaf sign is free. Hence in either
case a spare sign sets the parity. If all leaves are nonzero and
the matching parity is even, no center is an endpoint and every
active centered row improves by its leaves alone.

\smallskip
\noindent\emph{A set with nonnegative deficiency.}
Otherwise choose a nonempty $C\subseteq U$ maximizing
$|C|-|N(C)|$ and put $B=N(C)$. For any $S\subseteq U\setminus C$,
maximality applied to $C\cup S$ gives $|N(S)\setminus B|\ge|S|$.
Thus the centers outside $C$ admit an injective assignment to
leaves outside $B$. Also $B$ can be matched into $C$. Indeed if
some $T\subseteq B$ had fewer than $|T|$ neighbors in $C$, deleting
these neighbors from $C$ would increase the deficiency. We used
Hall's theorem in both directions.

Assign each center in $C$ to one of its neighbors so that every
leaf of $B$ receives a center. If $|C|=|B|$, move one center
from its assigned leaf to a second neighbor. Call the set of
leaves still receiving centers $B'$. Thus $|B\setminus B'|\le1$
and some leaf of $B'$ has at least two centers, whether or not
the move was needed.

For $j\in B'$ with $d_j$ assigned centers use a block of
$2+2^{d_j}$ choices.
\begin{itemize}
\item For $y_j\ne0$ take the inward one of two signs at a large
speed $H$ on $j$, keeping its assigned centers fixed.
\item For $y_j=0$ use one fixed sign at speed $c$ on $j$ and all
sign choices at speed three on its assigned centers, moving each
nonzero center inward.
\end{itemize}
Make all leaves outside $B'$ ordinary and use the injective
assignment for centers outside $C$, with all label choices.
Choose $H$ so large that any inward contribution at speed $H$
dominates all possible adverse terms in a row. This is possible
since there are finitely many rows and only inward entries use
that speed.

In an active row with no such contribution, a center outside $C$
was already handled by the injective rule. At a center in $C$,
at most one leaf of the row is ordinary. All other leaves there
vanish and have speed $c$. The center must be nonzero, as one
ordinary leaf cannot make the row tight on its own. If the center
moves at speed three it dominates. If it is fixed, its assigned
leaf elsewhere is nonzero, so the center is below its endpoint.
The row must therefore have a nonzero ordinary leaf. Its weight
exceeds $c$, enough to dominate the only possible other leaf.
All active box bounds improve as well.

Each block costs a fraction $(2+2^{d_j})/2^{d_j+1}$ of its
sign count. This is at most one for every block and at most $3/4$
for the block with $d_j\ge2$. Taking products proves the bound.

Finally the square cut by $|x|+a|y|\le1$, $0<a<1$, needs at
least three directions since two planar vectors admit a common
nonzero form nonnegative on both. Appending intervals doubles
the required number each time by the two opposite endpoint
signs, proving sharpness.
\end{proof}

\section{A partial assignment for weighted pairs and triples}\label{sec:partial}

We now drop the partition into centers and leaves. In the unit
box impose finitely many rows
\begin{equation}\label{eq:partial}
 \sum_{i\in E}a_{Ei}|x_i|\le1,\qquad
 2\le |E|\le3,\qquad 0<a_{Ei}\le1 .
\end{equation}
Repetitions with different weights are allowed. At an endpoint
$|x_i|=1$ let $F(i)$ denote the set of other coordinates forced
to vanish, meaning that they vanish at every such point of $K$.
In particular, each row having coefficient one at $i$ forces
its remaining entries to vanish there. Put
$F(P)=\bigcup_{i\in P}F(i)$. Say a set $P$ is feasible if its
members can simultaneously be endpoints.

Choose a set $U$ by the following prescriptions.
\begin{enumerate}
\item Include every $i$ having coefficient one in a row with
total coefficient sum at least two.
\item For each triple having one coefficient equal to one and
the other two summing to one, include at least one of the latter
two indices.
\end{enumerate}
Other indices may also be included. The aim is to give high speed
to the endpoints in $U$ and low speed to every zero entry.

\begin{theorem}\label{thm:partial}
Suppose each $i\in U$ designates an index $f(i)\in F(i)$.
Assume the following.
\begin{enumerate}
\item If $f(i)\in U$ then $i\in F(f(i))$.
\item Two distinct members of $U$ designating the same index
cannot be simultaneous endpoints.
\item Every directed cycle of the arrows $i\to f(i)$ has odd
length.
\end{enumerate}
Then $I(K)\le2^n$. Moreover $I(K)<2^n$ if both of the following
conditions hold.
\begin{itemize}
\item $|F(P)|>|P|$ for every nonempty feasible $P\subseteq U$.
\item There is an index $l$ with $F(l)\ne\varnothing$ whose
coefficient in each row of \eqref{eq:partial} involving it is
at most the sum of the other coefficients in that row.
\end{itemize}
\end{theorem}

For example, in a system of unit pairs and triples, disjoint odd
cycles covering the vertices suffice, in the graph that joins two coordinates when they occur in a common row,
for strictness. Direct the cycles cyclically. The successors of
any nonempty feasible $P$ are distinct forced zeros. On a cycle
meeting $P$ at least one predecessor of a member of $P$ is an
additional forced zero. Otherwise repeated two-step moves backwards
would put the whole odd cycle in $P$, which is impossible.

\begin{proof}
Use labels $w\in\{-1,1\}^n$ and direction signs $-w$. Give speed
three to high indices and one to low ones. Outside $U$ every
index is low. An index $i\in U$ is eligible if $w_i=w_{f(i)}$.
Use the recursion
\[
 i\text{ is high}\quad\Longleftrightarrow\quad
 i\text{ is eligible and no high index designates }i .
\]
Evaluate first off the directed cycles, working from the leaves of
the incoming trees towards the cycles or the terminals outside $U$.
On a cycle, any ineligible index or one designated by a high tree
index must be low. Starting there determines the remaining values
by following the arrows. If there is no starting position, declare
the entire cycle low as the one exception to the recursion.

Fix $x$ and write $Z$ for its zero entries and $P$ for its
endpoints in $U$. We construct a label matching the signs of all
nonzero entries, making $P$ high and $Z$ low. Every index
designating a member of $P$ lies in $Z$ by the first assumption.
The indices in $f(P)$ are distinct zeros by the second assumption
and the definition of $F$. Prescribe $w_{f(p)}=w_p$ for each
$p\in P$. Give the remaining zeros outside $U$ negative signs.
At each remaining zero in $U$ set $w_i=-w_{f(i)}$, working
backwards from known signs. The only undecided components are
those with a cycle entirely of such remaining zeros and possibly
some signs in the trees leading to that cycle.

Whenever the tree signs have been determined this way, induction
from the leaves gives the desired high and low values off the
cycles. Indeed an endpoint in $P$ is eligible and all its
predecessors are zeros. A zero is low either by ineligibility,
by being outside $U$, or because it is designated by a high
endpoint. On a cycle with all signs determined and a starting
position, that position cannot belong to $P$. It is low, and the
same induction continues around the cycle. If there is no start,
the cycle contains no member of $P$. Otherwise the cycle predecessor
of a member of $P$ is an eligible zero, hence designated by another
member of $P$. That member must be on the cycle, since a high tree
index would give a starting position. Repeating this two-step move
contradicts odd length and the impossibility of consecutive
endpoints. Thus declaring this cycle low works.

On a cycle consisting entirely of undecided zeros, first set all
signs negative and complete the tree signs backwards. If no high
tree index designates a cycle index, the exceptional rule makes
the cycle low. Otherwise take a cycle index $i$ designated by a
high tree index. Keep $w_i$ negative and alternate the signs around
the cycle except for equality across $i\to f(i)$. This is possible
by odd length. Recompute the free tree signs. The tree that supplied
the high index entering $i$ depends on the cycle only through
$w_i$, so that index is still high. Thus $i$ is low, and every
other cycle index is ineligible. This completes the construction.
It also shows that when $Z\setminus f(P)$ is nonempty we can
avoid the all-positive label, by a negative terminal sign, a pair
of opposite signs or a retained negative sign on a cycle.

Consider an active row with only one nonzero entry. It is an
endpoint with coefficient one. If the remaining weight is at
least one, the endpoint is high by the choice of $U$ and beats
at most two adverse units. Otherwise speed one already suffices.
If two or more entries are nonzero, their weight sum is at least
one by activity. The weight on zeros is at most one. Equality of
these sums requires a triple with a zero of weight one and two
endpoints whose weights sum to one. At least one of the latter
is high by the second prescription for $U$. This gives strict
improvement in all cases, including the active box bounds.

Under the extra hypotheses omit the all-positive label and change
the speed at $l$ in its single-flip neighbor to $1-\delta$ for
small $\delta>0$. There $l$ is low, since it is either outside
$U$ or ineligible. There are only finitely many combinations of
row, sign, zero and speed patterns in the strict comparisons above.
Thus sufficiently small $\delta$ preserves them. If $Z\ne\varnothing$
then $Z\setminus f(P)\ne\varnothing$ by strict expansion for
$P\ne\varnothing$, and trivially for empty $P$. Hence the omitted
label can be avoided. If all entries are nonzero and positive,
use the modified neighbor. The box bound at $l$ is slack since
$F(l)\ne\varnothing$. On every active row through $l$ the other
entries move inward at speed at least one, beating the adverse
motion by the coefficient condition and the reduced speed.
This proves strictness.
\end{proof}

\section{A saving from a missing corner in a projection}\label{sec:balance}

Throughout this section let $K\subseteq[-1,1]^n$ be unconditional
with all axial radii normalized to one. For a point $x$ write
$Z(x)=\{i:x_i=0\}$. Fix positive numbers $h_i$. Consider the
condition
\begin{equation}\label{eq:mass}
 \sum_{i\in Z(x)}h_i |u_i|<
 \sum_{i\notin Z(x)}h_i |u_i|
 \quad\text{for every nonzero support }u\text{ at }x .
\end{equation}
This means every direction with these magnitudes moving all
nonzero entries inward illuminates $x$. Indeed the coefficients
on nonzero entries have weakly matching signs. Given a support,
we may take the remaining signs to be adverse.

\begin{theorem}\label{thm:mass}
Suppose \eqref{eq:mass} holds at every boundary point.
Let $S$ be a set of $k$ coordinates for which the projection of
$K$ onto $S$ is a proper subset of $[-1,1]^S$. Put
\[
 b=\begin{cases}
 \lceil\log_2 k\rceil & k=n,\\
 \lceil\log_2(k+1)\rceil & k<n .
 \end{cases}
\]
Then
\[
 I(K)\le(1-2^{-b-1})2^n.
\]
\end{theorem}

\begin{proof}
We have $k\ge2$. No vertex of the projected box is present,
since all signs of such a vertex would generate the entire box.
Choose distinct columns $a_i\in\F_2^b$ for $i\in S$.
If $S$ is proper, choose them nonzero and use zero columns
outside $S$.

A sign label $w$ is even if it has an even number of minus signs.
Omit the even labels with
\[
 \sum_{i:w_i=-1}a_i=0.
\]
There are at least $2^{n-b-1}$ omissions by the rank bound on
these $b+1$ binary equations. Give every retained label the
direction with entries $-w_i h_i$, with the following modification.
For every omitted label, at its neighbor obtained by flipping
$i\in S$ reduce the speed in coordinate $i$ to $\delta h_i$,
where $0<\delta<1$. That neighbor has odd parity and its column
sum determines the changed coordinate uniquely. No retained even
label is modified. A neighbor reached by flipping a sign outside
$S$ also keeps its original speeds.

Suppose that for a sequence $\delta\downarrow0$ there are missed
points tending to $x\in\partial K$. If $x$ has a zero coordinate,
match its nonzero signs and complete to even parity. If this label
was omitted, flip any zero coordinate. We now have a retained
label with unchanged speeds or a reduction confined to a zero
coordinate. Its limiting direction illuminates $x$ by
\eqref{eq:mass}, which contradicts failure by openness.

If all entries of $x$ are nonzero and the matching label was
retained, its direction works for every positive $\delta$ at every
sufficiently late point. Indeed the signs stay fixed and every
nonzero support has at least one nonzero coefficient. Finally,
if that label was omitted, some $i\in S$ has $|x_i|<1$. Use
the neighbor flipping $i$. In the limit only the velocity at
$i$ vanishes. All other entries move inward. No support at $x$
can be concentrated on $i$ since the axial radius there is one.
Thus the limiting direction again enters strictly, a contradiction.
\end{proof}

\begin{corollary}\label{cor:budget}
The upper bound of Theorem~\ref{thm:mass} still holds with an
additive term $m$ if a fixed list of $m$ directions serves all
points violating \eqref{eq:mass}.
\end{corollary}

\begin{proof}
The boundary points unserved by the fixed directions form a
compact set. Run the same argument on this set.
\end{proof}

\subsection{Weighted rows of size at most three}

Consider a nonempty finite system on $[-1,1]^n$, with $n\ge2$,
\begin{equation}\label{eq:smallrows}
 \sum_{i\in E}a_{Ei}|x_i|\le1,\qquad
 2\le |E|\le3,\quad 0<a_{Ei}\le1,
\end{equation}
allowing several rows on the same support. Use the unit speeds
$h_i=1$. In an active row the coefficients of the nonzero
coordinates sum to at least one. To check \eqref{eq:mass} it
suffices that in every active row this sum strictly exceed the
sum of the coefficients on zero coordinates. Indeed this gives
strict entry for every choice of the signs on zeros, including
the active box constraints.

\begin{corollary}\label{cor:weak-triples}
If each row of \eqref{eq:smallrows} has all coefficients strictly
below one or total coefficient sum strictly below two, and the
body is not the cube, then
\[
 I(K)\le 7\cdot 2^{n-3}.
\]
\end{corollary}
\begin{proof}
Total sum below two suffices immediately. If all coefficients
are below one, at least two coordinates of a tight row are
nonzero. At most one is zero, with weight below one. Thus
\eqref{eq:mass} holds. Some row cuts a corner in its projection
as otherwise every row would hold throughout the cube. Apply
Theorem~\ref{thm:mass} with $k\le3$.
\end{proof}

For example, one can impose the inequalities
$.9(|x_i|+|x_j|+|x_l|)\le1$ on any nonempty family of triples.
The body need not contain the half cube.

We give a further criterion allowing coefficients equal to one.
For each coordinate $i$ let $N_i$ be the union of the other
indices over rows in which the coefficient at $i$ is one.
Let $U$ consist of those $i$ having such a row of sum at least two.
For $P\subseteq U$ put $N(P)=\bigcup_{i\in P}N_i$, and let
$\mathcal N$ contain the distinct sets $N(P)$ arising from
nonempty $P\subseteq U$ with $P\cap N(P)=\varnothing$.

\begin{proposition}\label{prop:degree}
For a noncube in \eqref{eq:smallrows}, suppose no triple has one
coefficient equal to one and the other two summing to one. Then
\[
 I(K)\le\left(\frac78+\sum_{V\in\mathcal N}2^{-|V|}\right)2^n .
\]
In particular $I(K)<2^n$ if $|N_i|\ge |U|+3$ for every $i\in U$.
\end{proposition}

\begin{proof}
At a point where the strict test fails in an active row, just one
entry of that row is nonzero. Indeed with two nonzero entries the
third coefficient would have to equal one and the two remaining
coefficients would sum to one. Thus the single nonzero entry is
an endpoint in some $i\in U$.

Let $P$ be \emph{all} coordinates in $U$ at endpoints at this
point. Then $V=N(P)$ is a set of zeros. For each possible $V$
use $2^{n-|V|}$ directions with zero velocity on $V$ and all
sign choices at unit speed elsewhere. Choose the signs inward on
every nonzero entry. Each active row satisfying the strict test
still improves since only velocities at zeros were removed. In
each failing active row every entry other than the one endpoint
is in $V$, giving strict improvement there too. Apply
Corollary~\ref{cor:budget}, observing that any failure of
\eqref{eq:mass} entails failure of the row test. There are at most
$2^{|U|}-1$ sets in $\mathcal N$, proving the last assertion.
\end{proof}

\subsection{Paying for coordinate sections}

We give a second estimate, useful even when there are many distinct
unions in Proposition~\ref{prop:degree}. The functions $f$ and $g$ are those of
Lemma~\ref{lem:net}.

\begin{theorem}\label{thm:degree}
Under the hypotheses of Proposition~\ref{prop:degree},
\[
 \frac{I(K)}{2^n}\le\frac78+
        \sum_{i\in U}2^{-|N_i|} f(n-|N_i|).
\]
For unit rows one may replace $f$ by $g$.
In particular the count is strictly below $2^n$ if all
$i\in U$ have $|N_i|\ge d$ and $2^d>8|U|f(n)$, with the
same replacement for unit rows. For unit pairs and triples
it thus suffices that every coordinate occurring in a row share
rows with at least $2\log_2 n+5$ other coordinates.
\end{theorem}

\begin{proof}
Every failure under consideration has $N_i\subseteq Z(x)$ for at
least one $i\in U$. Serve that whole section by a list for the
projection deleting $N_i$, extended by zeros. Indeed, this
projection agrees with the corresponding section by sign symmetry.
Its relative interior is interior to $K$, since a relative interior
point is a strict contraction towards zero of a point of the section.
The section is defined by deleting those coordinates in the rows,
which preserves the integrality condition for unit rows.
Apply Corollary~\ref{cor:budget} and Lemma~\ref{lem:net}.
Finally $8n(1+n\ln6)<32n^2$ for $n\ge2$.
\end{proof}

For unit pairs and triples, Corollary~\ref{cor:dense} has a slightly weaker condition on the degrees.

The same reasoning can include the triples excluded in
Proposition~\ref{prop:degree}. For each such triple let $P$ be
the pair carrying coefficients summing to one. If both these
indices are endpoints the third entry vanishes. Ignore pairs for
which this situation never occurs and put $V_P$ equal to the
indices vanishing at every point where both are endpoints in
absolute value. Add to the bound of Theorem~\ref{thm:degree}
the term $2^{-|V_P|}f(n-|V_P|)$ per distinct such pair.
Indeed a failing active triple with two nonzero entries requires
both to be endpoints by the row inequality, so the corresponding
section suffices. Pairs meeting $U$ require no extra term since
one of the sections already used then applies.

\section{A sparse system of absolute value inequalities}\label{sec:sparse}

In the unit cube $[-1,1]^n$ impose a finite family of inequalities
\begin{equation}\label{eq:rows}
 \sum_{i\in E}a_{Ei}|x_i|\le1,\qquad a\le a_{Ei}\le1,\qquad
 \tfrac12<a\le1 .
\end{equation}
The sets $E$ are nonempty and repetitions with different coefficients
are allowed. We call these inequalities rows and include all axial
bounds as singleton rows. Write $K$ for this body and $G$ for the
graph joining any two different coordinates occurring together in
a row. Let $d_i$ denote degree, $\Delta$ maximum degree, and put
$q=\Delta+1$ and $\lambda=1-1/(2a)$. Each row contains at most $q$
entries. A unit row has every coefficient one.

\begin{theorem}\label{thm:sparse}
Let $m$ count the coordinates in connected components of $G$ with
at least three vertices. If $m\ge3$ then
\begin{equation}\label{eq:sparse}
 \frac{I(K)}{2^n}
 \le \exp\left(-\frac{m}{40q}\right)
 + 2m\ln(1+8m)\exp\left(-\frac{\lambda m}{204800q^4\ln q}\right)
 + 2^{-m}.
\end{equation}
Consequently for fixed $a$ and bounded $\Delta$ the ratio decays
exponentially in $m$. For fixed $a$ it tends to zero whenever
$q^4\ln q\ln m=o(m)$ as $m\to\infty$.
\end{theorem}

If $m=0$, then all components have at most two vertices, and the first step of the proof gives $I(K)\le2^n$.

We first remove the components of size at most two. These give
independent Cartesian factors, since each row belongs to one
component. A singleton costs two directions. A plane factor
costs at most four. To see this, it lies between the diamond
$|x_1|+|x_2|\le1$ and the square. If equal to the diamond it is a
parallelogram. Otherwise the four unit sign choices suffice.
At two nonzero entries move both inward. On an axis at a boundary
point, any support at $(1,0)$ normalizes to $(1,t)$ with $|t|\le1$
by the diamond. Equality forces the diamond by reflection symmetry.
Reflections and interchanges cover all four endpoints.
In a unit system every isolated edge gives the diamond, so removing
these components preserves the normalized count exactly, by the
distinct signs needed over each vertex of a cube factor.
In general the upper bound suffices. Henceforth take just the
remaining $m$ coordinates, retaining the notation $K,G$.

\subsection{Points with few intermediate entries}

Let $W(G)=\sum_A 2^{|A|}$ over inclusion-maximal independent
sets $A$ of $G$, with $W=1$ for the graph without vertices. This sum and the recursion below are
used in \cite[Theorem~6 and proof of Corollary~7]{complex}. For a graph on $p$ vertices let $t(G)$ be
the minimum number of vertices to delete so that all components
have at most two vertices. Then
\[
 W(G)/2^p\le (6/7)^{t(G)}.
\]
Indeed for $t(G)=0$ the left side equals one by multiplication
over components. Otherwise take a vertex $i$ of degree $d\ge2$
and write $N[i]$ for its closed neighborhood. Distinguishing
whether $i$ is present gives
\[
 W(G)\le W(G-i)+2W(G-N[i]).
\]
In each case the remaining set is maximal in the indicated
graph. The deletion number falls by at most the number of
deleted vertices. Thus induction works since
\[
 \tfrac12(7/6)+2^{-d}(7/6)^{d+1}\le
 \tfrac12(7/6)+\tfrac14(7/6)^3<1 .
\]
On the reduced graph $m\le(1+2\Delta)t(G)$. Every component
left after an optimal deletion has size at most two and an edge
to a deleted vertex, since it was not originally a component.

Set $\xi=\lambda/q$ and for each $x\in K$ put
\[
 M=\{i:\xi\le |x_i|\le1-\xi\},\qquad
 P=\{i:|x_i|>1-\xi\}.
\]
The set $P$ is independent since $2a(1-\xi)>1$.
Enlarge $P$ to a maximal independent set $A$. Every active row
meets $M\cup P$ since $q\xi<1$. Take magnitudes $2q$ on $M$,
one on $A\setminus M$ and zero elsewhere. Match inward signs
on $M\cup P$ and allow arbitrary signs on the remainder of $A$.
An active row meeting $M$ improves strictly, as a gain of at
least $2qa$ exceeds all adverse terms. Any other active row
meets $P$ and contains no other member of $A$. Thus it also
improves. Finitely many rows allow a common positive step.

With $\eta=1/(200q\ln q)$ this covers all points with
$|M|\le\eta m$ by at most
\[
 W(G)\sum_{j\le\eta m}\binom mj 2^j
 \le W(G)\exp\bigl(m\eta\ln(2e/\eta)\bigr)
\]
directions. The sum estimate follows by multiplying each term
by $(\eta/2)^{j-\eta m}\ge1$ and using the binomial theorem.
For $q\ge3$ we have $\ln(400e q\ln q)\le10\ln q$.
Since $\ln(7/6)>0.15$ and $t(G)\ge m/(2q)$, division by $2^m$
gives the first term of \eqref{eq:sparse}.

\subsection{Length gained in a single interval}

For $x\in K$ define
\[
 C(x)=\{z:x+z\in2K,\ x-z\in2K\}.
\]
It contains $K$ by convexity and symmetry. We shall prove
\begin{equation}\label{eq:fiber-gain}
 \frac{\vol C(x)}{\vol K}\ge
 \exp\left(\frac{\lambda |M|}{1024 q^3}\right).
\end{equation}
Reflect to take $x\ge0$. Let $Y$ be uniform on $K$. Given all
coordinates except $j$, the conditional distribution of $Y_j$
is uniform on $[-m_j,m_j]$ where
\[
 m_j=\min_{E\ni j}
 \frac{1-\sum_{l\in E\setminus\{j\}}a_{El}|Y_l|}{a_{Ej}} .
\]
These lengths are positive almost surely. By integration
$\mathbb E(1/m_j)$ equals twice the volume of the projection
deleting $j$ divided by $\vol K$. Indeed this projection equals
the section at zero and the interior of the projection has
positive fiber lengths. At height $s\in[-1,1]$ the section
contains the image of that section at zero obtained by scaling
all $d_j$ neighbors by $1-|s|$. This follows by substitution in
each row through $j$ and by coordinate contraction elsewhere.
Integrating $(1-|s|)^{d_j}$ gives
\[
 \mathbb E(1/m_j)\le d_j+1\le q .
\]
Thus the probability that $|Y_j|$ belongs to any interval of
length at most $l$, determined by the other coordinates, is at
most $lq$.

Fix $i\in M$ and put $\delta=\lambda/(32q^2)$.
For each neighbor $j$ of $i$, compare the two minima in the
formula for $m_i$ over rows containing $j$ and rows omitting
$j$. Both classes are nonempty, using the singleton for the
second. Given the other coordinates, the first minimum decreases
as a function of $|Y_j|$ with speed at least $a$, since each
affine function in the minimum has slope at most $-a$.
The second minimum is constant. Their difference has absolute
value at most $\delta$ on an interval of length at most
$2\delta/a\le4\delta$.

Except on an event of probability at most
$\delta q+5\delta q\Delta\le1/4$ we therefore have
$m_i\ge\delta$, $|Y_j|\ge\delta$ for every neighbor $j$, and
all the preceding pairs of minima differ by more than $\delta$.
Here we used Markov's inequality for $1/m_i$ and the interval
estimate. In this event of high probability, every row through
$i$ whose upper bound for $|Y_i|$ is less than $m_i+\delta$
has exactly the same support set as a minimizing row. Otherwise
a neighbor in their symmetric difference contradicts one of
the comparisons. The assertion concerns supports, so it allows
arbitrary numbers of rows with different weights on that set.

At outside data satisfying these three properties, consider the
point $z$ given by $z_i=m_i+\delta$ and $z_l=Y_l$ for $l\ne i$.
All rows except those through $i$ with upper bound strictly below
$m_i+\delta$ hold at $z$ itself. For each exceptional row the
weighted absolute sum at $z$ is at most $1+\delta$, and the
weighted absolute sum at $x$ is at most one. In $x-z$ there is
cancellation of at least $2a\delta>\delta$ at $i$, since
$x_i\ge\xi>\delta$. For $x+z$, rows having sum at most $1-\delta$
at $x$ already suffice by the triangle inequality. If any exceptional
row has sum greater than $1-\delta$ there, some other site $j$
in it has
\[
 x_j\ge(\xi-\delta)/(q-1)>\delta,
\]
since $x_i\le1-\xi$. Fix such a $j$ using only the magnitudes.
It belongs to every exceptional row by the support comparison.
With probability one half conditional on the magnitudes we have
$Y_j<0$, which supplies cancellation of at least $2a\delta$
in all these rows. Thus with probability at least $3/8$ over
the outside data, $z\in C(x)$.

\subsection{Many simultaneous gains}

Take an independent set $I\subseteq M$ of size at least $|M|/q$,
by greedy deletion of closed neighborhoods. For fixed coordinates
outside $I$, the fibers on $I$ of both $K$ and $C(x)$ are products
of intervals, since no row involves two members of $I$.
Over the outside coordinates of $Y$, write $R_i$ for the length
of the interval of $C(x)$ at $i\in I$ divided by $2m_i$, the
corresponding length for $K$. Both intervals are determined by
coordinates outside $I$ because all rows through $i$ avoid
$I\setminus\{i\}$. Thus the probability estimate just proved
applies to each ratio. We have $R_i\ge1$, and with probability
at least $3/8$ we have $R_i\ge1+\delta/2$, since $m_i\le1$.
Integration over the projection of $K$ and Jensen's inequality
give
\[
 \frac{\vol C(x)}{\vol K}
 \ge \mathbb E\prod_{i\in I}R_i
 \ge \exp\left(\sum_{i\in I}\mathbb E\ln R_i\right)
 \ge \exp(3\delta |I|/32).
\]
Here $\ln(1+\delta/2)\ge\delta/4$ and $R_i\le 2/m_i$ almost
surely. The first inequality allows for a larger projection
of $C(x)$. No independence of the ratios is required. This proves
\eqref{eq:fiber-gain}.

\subsection{Turning the volume gain into directions}

If $d$ is uniform on $K$ then
\[
 \Pr(x+d\in\intr K)=2^{-m}\frac{\vol C(x)}{\vol K}.
\]
Indeed $z=x+2d$ satisfies $x+z=2(x+d)$ and $x-z=-2d$,
and the boundary has volume zero. For $|M|>\eta m$ this
probability is at least
\[
 p_0=2^{-m}\exp\left(\frac{\lambda m}{204800q^4\ln q}\right).
\]
In the norm with ball $K$, put $\rho=1/(4m)$ and take a maximal
$\rho$-separated subset of the points with $|M|>\eta m$.
There are at most $(1+8m)^m$ points, by disjoint open balls of
radius $\rho/2$ inside $(1+\rho/2)K$. Every point of that class
lies within $\rho$ of the chosen set.

At a chosen $x$ contract the successful vectors about $-x/2$
by the factor $1-2\rho$. The image still lies in $K$ and has
probability at least $(1-2\rho)^m p_0\ge p_0/2$ by Bernoulli's
inequality. Adding such a vector to $x$ gives norm strictly
below $1-\rho$, so it also works at every point within $\rho$
of $x$. For $N$ independent samples the probability of missing
at least one of these contracted sets is at most
$(1+8m)^m\exp(-Np_0/2)$. Taking the first integer strictly above
$2m\ln(1+8m)/p_0$ makes this less than one. If the class is
empty no samples are needed. Together with the first list this
proves Theorem~\ref{thm:sparse}.

\part{Products and sums}\label{part:products}

\section{When product contributions add}\label{sec:families}

One can replace the real coordinate at a vertex of a graph by an entire normed
space. This gives a connection between the graph counts of Section~\ref{sec:graphcount}
and illumination of Cartesian products.

Take $n$ origin-symmetric convex bodies $D_i$ in positive dimensions,
with norms $\|\cdot\|_i$. Let $\mathcal A$ be a collection of nonempty
subsets of $[n]=\{1,\ldots,n\}$ covering $[n]$, with no two distinct
members comparable by inclusion. For $M\in\mathcal A$ write
$D_M=\prod_{i\in M}D_i$, embedded by zeros on the remaining factors.
Set
\[
 H=\conv\bigcup_{M\in\mathcal A}D_M,\qquad
 W=\conv\bigcup_{M\in\mathcal A}[-1,1]^M ,
\]
using the same embedding for the boxes. Both bodies contain zero in
their interiors since the factors span the ambient spaces and are
symmetric. Write $\mathbf 1_S$ for the indicator of $S$.

\begin{theorem}\label{thm:families}
We have
\[
 I(H)\le\sum_{M\in\mathcal A} I(D_M).
\]
Equality holds if
\begin{equation}\label{eq:half-difference}
 \tfrac12\mathbf 1_{M\mathbin{\triangle} M'}\in\partial W
 \quad\text{for all distinct }M,M'\in\mathcal A ,
\end{equation}
where $\triangle$ denotes symmetric difference.
When every $D_i=[-1,1]$, this condition is also necessary.
\end{theorem}

\begin{proof}
The projection of $H$ onto the factors of $M$ is exactly $D_M$.
Every relative interior point of the embedded $D_M$ is interior
to $H$, since it is a strict contraction towards zero of another
point of $D_M$. A minimum list for $D_M$, extended by zeros,
therefore serves the entire product of its factor boundaries.
These products of boundaries generate $H$ by convex combinations,
proving the upper bound. Conversely, at least $I(D_M)$ lights are
needed on each such product, by projection and the same generating
property in $D_M$.

For two points $x,x'$ in the respective products of boundaries
over $M,M'$, both in $\partial H$, a common light would imply
$(x-x')/2\in\intr H$. Indeed shorten the steps to the same length,
negate the second interior point and take the midpoint. For
each $i\in M\mathbin{\triangle}M'$ take a linear form of dual
norm one attaining $1$ on the nonzero factor of $x-x'$ there.
For the remaining indices take any form of dual norm one. The
map taking all these forms on their respective factors is
surjective and maps $H$ onto $W$. The image of the interior point
has entries $1/2$ on the symmetric difference. Setting all other
entries to zero keeps the point interior, by averaging sign
changes in $W$. This contradicts \eqref{eq:half-difference}.

In the interval case suppose \eqref{eq:half-difference} fails.
The indicated vector belongs to $W$, by taking the half difference
of $\mathbf 1_M$ and $\mathbf 1_{M'}$ and changing signs. Hence it
is interior. Put $x=\mathbf 1_M$, $x'=\mathbf 1_{M'}$. The common
direction $-(x+x')/2$ at step one gives opposite interior points.
Since $H=W$ is generated by the signed indicators and each product
needs exactly its number of indicators, this saves at least one
light from the sum.
\end{proof}

\begin{corollary}\label{cor:block-graph}
For $\mathcal A=\mathcal M(G)$, the maximal independent sets of
any graph, we have $I(H)=\sum_{M\in\mathcal M(G)}I(D_M)$.
For bipartite $G$ the same formula holds for the body
\[
 \left\{x\in\prod_i D_i:\ \|x_i\|_i+\|x_j\|_j\le1
                         \text{ on every edge }ij\right\}.
\]
\end{corollary}

\begin{proof}
Two distinct maximal independent sets have an edge across their
differences. The two coordinates of this edge have sum at most
one on $W$ and attain one in \eqref{eq:half-difference}. For the
second assertion $H$ lies in the displayed body by convexity.
For the reverse inclusion take an eligible $x$ and write
$r_i=\|x_i\|_i$. With a common parameter $t$ uniform on $(0,1)$,
select $i$ on the first side if $t<r_i$ and on the second if
$t>1-r_i$. These choices give an independent set. Put $x_i/r_i$
on the selected coordinates and zero elsewhere. The result belongs
to $H$, since the selected set extends to a maximal independent
one. Its expectation is $x$, a finite convex combination since
there are only finitely many selections.
\end{proof}

With intervals this recovers the formula of Theorem~\ref{thm:graph-count} for bipartite graphs. With disks in
the hull construction the first assertion of
Corollary~\ref{cor:block-graph} gives the ordinary count in
\cite[Theorem~6]{complex} upon using the polydisc value recalled
in Section~\ref{sec:planar}. The half-difference test extends beyond
edge obstructions. For example take all two-element subsets of
$[4]$ and consider the two disjoint sets $\{1,2\}$ and $\{3,4\}$
in that collection. The sum of all
coordinates is at most two on $W$, so this pair satisfies the
boundary test although every cross pair of coordinates occurs
together in a member. Pairs sharing one element fail the test in
this example, since the half-indicator of their difference is
already interior to its own two-dimensional box relative to
that coordinate plane.

\section{A central section and a product projection}\label{sec:section}

Let $X,Y_1,\ldots,Y_v$ be real vector spaces of positive finite
dimension, with $v\ge1$. Let $K$ be a convex body in
$X\times Y_1\times\cdots\times Y_v$ with projection
$D=D_1\times\cdots\times D_v$ onto the last $v$ spaces, where
each $D_j$ is a convex body with zero in its interior. Write
\[
 K(y)=\{x:(x,y)\in K\},\qquad B=K(0).
\]
The section $B$ is full dimensional in $X$. Indeed one can combine
an interior point of $K$ with a point projecting a short distance
past zero to obtain an interior point over zero.

Let $\rho_j$ be the gauge of $D_j$, so
$\rho_j(t)=\inf\{s>0:t\in sD_j\}$.
For $t\ne0$ its radial normalization $t/\rho_j(t)$ lies on
$\partial D_j$. The gauges are continuous and subadditive by
convexity and the interior condition.

We use the following hypothesis at every $(x,y)\in K$. If a
supporting form $(g,a_1,\ldots,a_v)$ there has $g\ne0$, then
\begin{equation}\label{eq:radial}
 y_j\ne0\quad\Longrightarrow\quad
 a_j\ne0\ \text{ and }\
 a_j\text{ supports }D_j\text{ at }y_j/\rho_j(y_j).
\end{equation}
When the $D_j$ are intervals, it suffices that replacing a nonzero
coordinate by zero puts $x$ in the interior in $X$ of the new section.
Indeed we can then increase $g$ strictly at that section, so the
support inequality gives $a_j(y_j)>0$. In general the same interior
condition suffices if sections depend only on the gauges. For then we
may also replace $y_j$ by any vector of the same gauge while keeping
$x$ fixed, giving the required support at the radial normalization.

\subsection{Lists with a distinguished entry in each row}

A \emph{marked list} for $D_1,\ldots,D_v$ consists of rows
$(e_{r,1},\ldots,e_{r,v})$ of directions in the respective factors,
with a mark $j(r)\in\{1,\ldots,v\}$ in each row. We require that
for every nonempty subset $S$ of the indices and every prescription
of points $t_j\in\partial D_j$ for $j\in S$, there be a row $r$
with $j(r)\in S$ such that $e_{r,j}$ illuminates $t_j$ for all
$j\in S$.

\begin{lemma}\label{lem:marked}
Under \eqref{eq:radial}, a marked list of $m$ rows gives
\[
 I(K)\le I(B)+m .
\]
\end{lemma}

\begin{proof}
Use $I(B)$ directions in $X$ alone. At each boundary point over
zero every nonzero support has $g\ne0$ since $0\in\intr D$.
Moreover $g$ supports $B$ there. Hence these directions illuminate
all boundary points over zero. By openness the unilluminated
remainder of the boundary is compact and disjoint from that section.

For each row use zero in $X$, its marked entry at full magnitude,
and all other entries multiplied by a common $\delta\in(0,1)$.
If these directions fail on the remainder for arbitrarily small
$\delta$, take missed points $(x_k,y^{(k)})$ in it tending to
$(x,y)$ there as $\delta\to0$. The set $S=\{l:y_l\ne0\}$ is
nonempty. Prescribe the points $y_l/\rho_l(y_l)$ on $S$ and take
the promised row $r$, marked at $j\in S$.

Take unit supports $(g_k,a_{k,1},\ldots,a_{k,v})$ at the missed
points pairing nonnegatively with this direction, and pass to a
subsequence converging to a unit support $(g,a_1,\ldots,a_v)$
at the limit. If $g\ne0$, the limiting pairing $a_j(e_{r,j})$
is strictly negative by \eqref{eq:radial}, impossible.

If $g=0$, the remaining form supports the product at $y$.
Each nonzero $a_l$ then supports $D_l$ at $y_l$, in particular
$l\in S$ and $\rho_l(y_l)=1$. Thus
\[
 \sum_l a_l(e_{r,l})<0.
\]
The strict sum persists before taking the limit. Also
$a_{k,j}(e_{r,j})\le0$ for all sufficiently large $k$. Indeed
$y^{(k)}_j$ remains nonzero and $e_{r,j}$ still illuminates its
radial normalization by openness. When $g_k\ne0$ use
\eqref{eq:radial}, and when $g_k=0$ the marked component either
vanishes or supports the factor at that same normalized point.
The pairing
\[
 \delta\sum_l a_{k,l}(e_{r,l})+(1-\delta)a_{k,j}(e_{r,j})
\]
is therefore strictly negative, again a contradiction.
\end{proof}

\begin{theorem}\label{thm:section}
Under \eqref{eq:radial} we have
\[
 I(K)\le I(B)+\prod_{j=1}^v I(D_j).
\]
In particular a projection onto a $v$-cube costs at most $2^v$
additional directions under the interval condition above.
\end{theorem}

\begin{proof}
Take the product of minimum lists on the factors and put the
resulting tuples of indices in the cyclic order of Lemma~\ref{lem:laminar-cycle}, with each consecutive
pair differing in just one position. Every list has at least
two entries.

Mark each tuple at the position where its successor differs.
Given a nonempty prescription, fix one successful list index
in each prescribed factor. The tuples with those indices form
a nonempty proper subset of the cycle. Some such tuple has
successor outside the subset, so its mark belongs to a prescribed
factor. Apply Lemma~\ref{lem:marked}.
\end{proof}

\subsection{Opposite forms with common weights}

Let $R$ be a nonempty compact index space. Suppose the linear forms
$g_r$ on $X$ and positive weights $b_{rj}$ depend continuously on
$r\in R$, with $\sum_j b_{rj}=1$. For every $r$ require a partner
with form $-g_r$ and the same weights. Assume
$B=\{x:g_r(x)\le1\text{ for every }r\}$ is bounded. Put
\begin{equation}\label{eq:paired-body}
 K=\left\{(x,y):y\in D,\quad g_r(x)+\sum_j b_{rj}\rho_j(y_j)\le1
                      \text{ for every }r\in R\right\}.
\end{equation}
This is a convex body by compactness of the family and the strict
inequalities at the origin. Its projections are $B,D$ and its
central section is $B$. Setting any nonzero $y_j$ to zero gains
at least $\rho_j(y_j)\min_r b_{rj}>0$ in all rows, putting $x$
in the interior of the new section. Thus \eqref{eq:radial} holds.

\begin{theorem}\label{thm:paired}
For \eqref{eq:paired-body}, if each $D_j$ is centrally symmetric
about zero, then
\[
 I(B)+I(D)\le I(K)\le I(B)+\prod_{j=1}^v I(D_j).
\]
In particular $I(K)=I(B)+2^v$ when all $D_j=[-1,1]$.
\end{theorem}

\begin{proof}
The upper bound follows from Theorem~\ref{thm:section}.
For the lower bound take the points $(x,0)$ with $x\in\partial B$
and the points $(0,y)$ with $y\in\prod_j\partial D_j$.
Projection requires at least $I(B)$ directions on the first set
and $I(D)$ on the second. For the latter, the product of boundaries
generates $D$ by convex combinations.

These costs add. At a point of the first set some row $r$ is
tight by compactness. A direction $(h,d)$ entering there satisfies
\[
 g_r(h)+\sum_j b_{rj}\rho_j(d_j)<0 .
\]
At any point of the second set the partner row is tight. Entry at
step $s>0$ there requires
\[
 -s g_r(h)+\sum_j b_{rj}\rho_j(y_j+s d_j)<1 .
\]
But $\rho_j(y_j+s d_j)\ge1-s\rho_j(d_j)$ by symmetry and the
triangle inequality, contradicting the first inequality.
\end{proof}

For example take $X=\R^m$ with $m\ge2$, two interval factors
$[-1,1]$, and all Euclidean unit forms $g_r(x)=r\cdot x$.
Set $b_{r1}=.5+.2r_1^2$ and $b_{r2}=1-b_{r1}$. The central
section is a ball. In the section at $y=(1,0)$ the first two
coordinate radii are $.3$ and $.5$, respectively. Indeed testing
the coordinate forms gives the upper bounds, and they are attained
since
\[
 .5-.2r_1^2\ge .3|r_1|,\qquad
 .5-.2r_1^2\ge .5\sqrt{1-r_1^2}.
\]
The second estimate follows from $\sqrt{1-t}\le1-t/2$.
Thus the sections need not be homothetic. The ball needs $m+1$
directions since their convex hull must contain zero in its interior,
and a simplex suffices. The exact count here is $m+5$.

\section{Splitting the directions of a smooth product}\label{sec:split}

A convex body is smooth if each boundary point has a unique supporting
hyperplane. We include intervals. A list of vectors \emph{positively
spans} its space if every vector is a nonnegative linear combination
of members of the list. Equivalently, every nonzero linear form is
strictly negative on some member. For a smooth body this is precisely
the condition for illumination, by applying the supporting form
criterion at each boundary point and taking support points for every
nonzero form.

\begin{theorem}\label{thm:split}
Let $D_1,D_2$ be smooth bodies in spaces of positive dimensions $d,e$.
Given any list $(u_i,v_i)_{i=1}^m$ illuminating $D_1\times D_2$,
after an arbitrarily small perturbation preserving illumination
one can partition the indices into $S,T$ such that $(u_i)_{i\in S}$
illuminates $D_1$ and $(v_i)_{i\in T}$ illuminates $D_2$.
\end{theorem}

\begin{proof}
By openness we may take the list in general position in each
projection. Thus every set of at most $d$ first vectors is linearly
independent, and likewise up to $e$ in the second factor. Call an
index set successful in a factor if its projected vectors illuminate
that factor. For every complementary pair $S,T$, at least one of
$S$ in the first factor and $T$ in the second must be successful.
Otherwise, at a pair of respective missed points no row would work.
Suppose for a contradiction that exactly one is successful for every
such pair.

Both full projections positively span. In a generic list in dimension
$d$ every inclusion-minimal positive spanning sublist is a simplex
of $d+1$ vectors containing the origin in the interior of its convex
hull. Indeed, by Carath\'eodory's theorem the origin lies in the
convex hull of at most $d+1$ vectors. Independence forces exactly
$d+1$, with all coefficients positive, and these already positively
span. Moreover, any vector of the list outside such a simplex, or its
negative, is a positive combination of $d$ simplex vectors. To see
this, take a conic expression and subtract a multiple of the positive
dependence until some coefficient first reaches zero. Independence
excludes fewer than $d$ remaining terms. The same facts hold in
dimension $e$.

Take a positive spanning simplex in the first projection. There
is a row $k$ outside it. Indeed the two strict signs of any nonzero
form on the second factor give disjoint first lists each illuminating
$D_1$, by considering support points for the form and its negative.
Express $u_k$ as a positive combination of $d$ vectors of the simplex.
Those $d$ vectors fail in the first factor, since one form takes
value one on them all. Extend their indices to an inclusion-maximal
failing set $F$ in that factor. A nonzero form nonnegative throughout
$F$ is also nonnegative on $u_k$, so $k\in F$.

By the assumption of exactly one success, the complement $A$ of $F$
is minimally successful in the second factor. It therefore gives a
simplex of $e+1$ vectors. Express $-v_k$ as a positive combination
of $e$ of them, omitting index $h\in A$. Those $e$ independent vectors
together with $v_k$ positively span. Thus $(F\setminus\{k\})\cup\{h\}$
fails in the first factor. A form witnessing this failure is still
nonnegative on $u_k$, by its expression in the original $d$ vectors.
Consequently $F\cup\{h\}$ fails, contradicting maximality.
\end{proof}

Mark the rows of $S$ by $1$ and those of $T$ by $2$. This gives a
marked list in the sense of Lemma~\ref{lem:marked}. For a singleton
prescription use the corresponding sublist, and for a prescription
on both factors use the product illumination property.

More generally, marked lists on disjoint groups of factors combine
at the product of their sizes. Take the Cartesian product of the
lists, with the cyclic order of Theorem~\ref{thm:section}. In each
tuple take the mark from the group changing at the next step of
the cycle. Given a nonempty prescription, in each group meeting it
retain the rows serving the local prescription with a local mark in
the prescribed set. In every other group retain all rows. The
retained tuples form a nonempty proper subset. Indeed, in a
prescribed factor some row fails at the prescribed point, since
the full list must also serve a support point for the negative of
a supporting form there. A retained tuple followed by a discarded
one therefore changes in a prescribed group and gives the required
mark.

\begin{corollary}\label{cor:smooth-add}
Under \eqref{eq:radial}, if $D$ is the product of two smooth factors
and any number of intervals, then
\[
 I(K)\le I(B)+I(D).
\]
For \eqref{eq:paired-body} with all factors centrally symmetric
about zero, equality holds under this same product hypothesis.
\end{corollary}

\begin{proof}
Use Theorem~\ref{thm:split} on a minimum list for the first two
factors and the two marked directions on each interval. Taking a
product with an interval exactly doubles the illumination number,
since the two endpoints require opposite signs and each projected
list must illuminate the other factor. Hence the combined list has
size $I(D)$. Apply Lemma~\ref{lem:marked} and the lower bound in
Theorem~\ref{thm:paired}.
\end{proof}

For example, two Euclidean disks have product illumination number
seven~\cite{RSS}, whereas each disk requires three directions.
Thus in the paired system with these disks and $\dim X=1$ the
exact count is nine. More generally the same product count of seven
holds for any two smooth planar bodies, since all pairs of nonzero
supporting forms must be made strictly negative simultaneously,
and this condition suffices by smoothness.

\section{An optimal marked list for planar factors}\label{sec:planar}

The illumination number of a product of $v$ Euclidean disks is
$2^{v+1}-1$. We use the doubling construction of Rotem, Schejter
and Slomka~\cite{RSS} and recall the upper and lower bounds below.
Our additional step is to include an auxiliary angle and use it
to mark the rows, retaining this count for partial prescriptions.

\begin{lemma}\label{lem:extra}
Let $D_0,D_1,\ldots,D_v$ be convex bodies of positive dimensions,
where $v\ge1$. Suppose a list of rows of directions on these factors
illuminates every product obtained by deleting one factor, using
the corresponding row projections. Then the same rows on factors
$1,\ldots,v$ admit marks as in Lemma~\ref{lem:marked}.
\end{lemma}

\begin{proof}
Any prescription of one boundary point in each of at most $v$
of the $v+1$ factors can be met by one row. For each factor $i$
choose points $p_i^+,p_i^-$ maximizing and minimizing a fixed
nonzero linear form on that factor. No direction illuminates both.

Give each row the smallest mark $j$ with $1\le j<v$ for which its
entry in factor $j-1$ illuminates $p_{j-1}^+$. Use mark $v$ if no
such $j$ exists. Consider prescribed points on any nonempty
$S\subseteq\{1,\ldots,v\}$ and put $j=\min S$. Add prescriptions
$p_i^-$ on $0\le i\le j-2$ to exclude all marks smaller than $j$.
If $S=\{j,\ldots,v\}$ these prescriptions use $v$ factors and every
possible remaining mark belongs to $S$. Otherwise some later factor
is missing, so $j<v$ and we can also prescribe $p_{j-1}^+$, still
using at most $v$ factors. This forces mark $j$. In both cases a
row meeting all the prescriptions has the required mark.
\end{proof}

\begin{theorem}\label{thm:planar-add}
Suppose $D$ is the product of $v\ge1$ smooth planar bodies. Then
there exists a marked list of size $I(D)=2^{v+1}-1$. Consequently
under \eqref{eq:radial},
\[
 I(K)\le I(B)+2^{v+1}-1 .
\]
Equality holds for \eqref{eq:paired-body} when all $D_j$ are
centrally symmetric about zero.
\end{theorem}

\begin{proof}
For smooth planar factors, serving prescribed boundary points is
equivalent to hitting a prescribed open semicircle of directions in
each factor. Every open semicircle arises this way by taking a support
point. Choose Euclidean coordinates and measure angles in turns.

For the lower bound, a single planar factor needs three directions
by positive spanning. In a list illuminating a product of at least
two factors choose a nonzero form on the first plane vanishing on
the first entry of one row. Each strict sign of that form must leave
a list illuminating the remaining product, by taking the two opposite
support points in the first factor. These lists are disjoint and
exclude the chosen row. Doubling the preceding lower bound and adding
one gives the claim by induction.

Set $N=2^{v+1}-1$. Use the angles
\[
 \frac{2^i k}{N}\pmod 1,\qquad 0\le k<N,\quad 0\le i<v ,
\]
of the polydisk construction in~\cite{RSS}. We recall why one row
hits all $v$ prescribed open semicircles. Before testing column $i$
keep $2^{v+1-i}-1=2b+1$ rows with successive circular gaps in that
column at least $\delta=2^i/N$, where $b=2^{v-i}-1$. This holds for
$i=0$. A closed semicircle contains at most
$\lfloor 1/(2\delta)\rfloor+1=b+1$ of these angles. Keep $b$
consecutive angles in the requested open semicircle, in circular
order. Their span along this arc is at most $1-(b+2)\delta$, since
the complementary arc comprises $b+2$ gaps. This span is less than
$1/2-\delta$ because $(b+1)\delta>1/2$. For $b>1$, doubling preserves
the circular order, doubles the internal gaps and leaves the gap
across the ends greater than $2\delta$. This gives the next step.
The last test keeps one row.

Now take $v+1$ columns $i=0,\ldots,v$ with the same formula, using
an auxiliary disk in position zero. Deleting any column leaves $v$
consecutive powers in cyclic order, starting at some index $a$.
Indeed $2^{v+1}\equiv1\pmod N$. Replacing $k$ by $2^a k$ modulo $N$
permutes the rows and gives exactly the preceding construction in
that column order. Every one-column deletion therefore illuminates
the corresponding product. Lemma~\ref{lem:extra} supplies the marks
on the original factors $1,\ldots,v$. Apply Lemma~\ref{lem:marked}
and, for equality, Theorem~\ref{thm:paired}.
\end{proof}

As in Section~\ref{sec:split}, one may append $t$ interval factors.
The marked list and the product illumination number then both have
size $2^t(2^{v+1}-1)$, so the corresponding section bound and paired
equality use this number in place of $2^{v+1}-1$.

\section{Marked directions on products of smooth bodies}\label{sec:mixed}

The choice of a distinguished coordinate in Section~\ref{sec:laminar} also applies when a leaf of
the tree is itself a product. Let $D$ be a product of convex bodies
of positive dimensions. As in Section~\ref{sec:section}, a \emph{marked list} consists of rows of
directions, one direction per factor, with one factor marked in each
row. Given any nonempty subset of factors and a prescribed boundary
point of each of them, some row must illuminate all the prescribed
points in their respective factors and have its mark in the subset.
In particular a marked list illuminates the product.

Call a body smooth if each boundary point has a unique supporting
hyperplane. In this case the allowed directions at a point form an
open linear halfspace, and every such halfspace arises. In dimension
two, we therefore prescribe open semicircles of directions. Angles
below are measured in turns.

\begin{theorem}\label{thm:mixed}
Let $D$ be the product of one smooth body of dimension $d\ge2$ and
$r\ge1$ smooth planar bodies. There is a marked list of length
\[
 N=\begin{cases}
 (d+2)2^r-1 & d\text{ even},\\
 (d+3)2^r-2 & d\text{ odd}.
 \end{cases}
\]
When $d$ is even this equals $I(D)$.
\end{theorem}

For ordinary illumination the planar doubling construction is due
to Rotem, Schejter and Slomka~\cite{RSS}. The mixed count for even
$d$, the upper bound for odd $d$ and the signed moment construction
are given in~\cite{Davis}. We include the arguments to show how to
mark the rows. The issue is to serve partial prescriptions with the
same list size.

\subsection{The planar list and an auxiliary column}

For $s\ge1$ planar factors put $M=2^{s+1}-1$. The planar list of
\cite[Proposition~2.7]{RSS} has angles
\[
 2^i t/M\pmod 1,\qquad 0\le i<s,\quad 0\le t<M.
\]
We record the filtering argument of~\cite{Davis} in a form also used below.
Take $\epsilon=1$ or $2$, an even integer $b>\epsilon$, and
$N=b2^s-\epsilon$. Use angles $2^i k/N$ for $0\le k<N$.
Before column $i$, keep
\[
 b2^{s-i}-\epsilon=2m+\epsilon\quad\text{rows},\qquad
 m=b2^{s-i-1}-\epsilon .
\]
In this column the angles have the cyclic order of increasing
indices and successive gaps at least $\delta=2^i/N$. Also, in
increasing \emph{linear} order the retained indices have consecutive
residues modulo $b$. Both assertions hold initially.

A closed semicircle contains at most
$\lfloor 1/(2\delta)\rfloor+1=m+\epsilon$ of the retained angles,
so we can keep $m$ cyclically consecutive angles inside a prescribed
open semicircle. Any $m$ cyclically consecutive angles have span at
most $1-(m+\epsilon+1)\delta<1/2-\delta$, by counting the gaps in
the complementary arc and using $(m+\epsilon)\delta>1/2$.
Thus doubling preserves their cyclic order and gives gaps at least
$2\delta$, including the gap across the ends, whenever a further
step is needed. In linear order, retaining the block either keeps
an interval or deletes an internal interval of size $m+\epsilon$,
divisible by $b$. Hence the residue assertion persists. The final
list has $b-\epsilon$ rows. At $b=2,\epsilon=1$ this proves the
planar covering statement.

We now mark that planar list. Append column $s$ with the same
formula. Every deletion of one column leaves a list meeting all
prescriptions in the other $s$ columns. Indeed their powers are
consecutive in cyclic order since $2^{s+1}\equiv 1\pmod M$,
and multiplication by a power of two permutes the row indices.
We can designate any column as auxiliary, writing it first in a
new order $0,\ldots,s$, with the actual factors numbered $1,\ldots,s$.

Fix an open semicircle in each column. Give a row the smallest
mark $j$ with $1\le j<s$ for which its angle in column $j-1$ belongs
to the fixed semicircle there. Give it mark $s$ if none exists.
For a prescription on a nonempty set $S$ let $j=\min S$. Prescribe
the opposite semicircles in columns $0,\ldots,j-2$. These exclude
smaller marks. If $S=\{j,\ldots,s\}$, we have prescribed $s$ columns
and every remaining mark works. Otherwise we may also prescribe
the fixed semicircle in column $j-1$, forcing mark $j$, since a
later column is missing. In either case one row meets all the
prescriptions.

We will take the original power $2^s$ as auxiliary. For $s\ge2$ we
can arrange that precisely the even $t$ have mark $1$. In fact the
auxiliary angles are $t/(2M)$ for even $t$ and $1/2+t/(2M)$ for
odd $t$, so an open semicircle separates the two sets. This proves
the marked upper bound for $d=2$ upon taking $s=r+1$.

\subsection{Reserving rows for the planes}

Let $d\ge3$, take $\epsilon=1$ for even $d$ and $2$ for odd $d$,
and put $b=d+1+\epsilon$, $h=b/2$ and $L=2^{r+1}$. Thus
$N=hL-\epsilon$. Use the preceding angles with $s=r$ and the
additional vector
\[
 u_k=(-1)^k(1,k,\ldots,k^{d-1})
\]
in the $d$-dimensional factor, called the first factor. For any
$d+1$ increasing indices of alternating parity these vectors
positively span $\R^d$. Indeed before inserting the signs every
ordered $d$-column minor is positive by the Vandermonde formula.
The cofactor dependence therefore becomes a dependence with all
coefficients of the same sign, and the rank is $d$. Thus the
$d+1=b-\epsilon$ rows left by filtering the planar prescriptions
serve every first-factor prescription, as their residues are
consecutive modulo the even number $b$.

To handle prescriptions on the planes alone reserve the rows
\[
 k(t)=b\lfloor t/2\rfloor+c(t\bmod 2),\qquad
 0\le t\le L-2,\qquad
 c=\begin{cases}1&d\text{ even},\\3&d\text{ odd}.\end{cases}
\]
Here $1\le c\le h$ and $c\ge\epsilon$. In each plane these rows
have the same cyclic order, including antipodes, as the planar
list with denominator $L-1$. To check this, first vary that
denominator to $L-\epsilon/h$. For a positive index difference
$a\le L-2$ a collision up to sign in plane $i$ would require
\[
 a=\frac{q(L-p)}{2^{i+1}},\qquad
 \epsilon/h\le p\le1,\quad 1\le q<2^{i+1}
\]
for an integer $q$. This is impossible since $qL/2^{i+1}$ is an
integer and $0<qp/2^{i+1}<1$.

We now have the angles of grid indices $ht$ with denominator $N$.
Move the odd indices $t$ from $ht$ to $ht-(h-c)$ simultaneously
at constant speed. Only odd differences $a$ between the $t$ indices
change their grid separation. Such a separation starts at $ha$ and
moves by at most $h-c$, so stays at distance at least $c$ from
all even multiples of $h$. But a collision would require separation
\[
 \frac{qN}{2^{i+1}}
 =h\frac{qL}{2^{i+1}}-\frac{q\epsilon}{2^{i+1}},
 \qquad 1\le q<2^{i+1}.
\]
As $i<r$, this is at distance strictly less than $\epsilon$ from
an even multiple of $h$. This proves the order assertion.

The cyclic order of the angles and their antipodes determines the
sets of rows in rotating open semicircles, including at a boundary
event. Thus the marks on the planar list transfer to the reserved
rows. Mark every other row by the first factor.

\subsection{Keeping the first factor available}

It remains to serve prescriptions including the first factor and
missing at least one plane. If all planes are prescribed as well,
every mark works by the ordinary covering argument.

For even $d\ge4$, at one missing plane take the first $m$ and the
last $m$ rows in the current linear order as two separate blocks.
The span argument applies to both, so we can finish filtering them
separately, filling in any other missing prescriptions arbitrarily.
In each resulting list of $b-1$ consecutive residues discard
residues $0,1$. If both occur, they occur consecutively. If just
one occurs, it is at an end. Each list therefore retains at least
$d-1$ alternating entries. All indices in the first precede all
indices in the second. At a cost of at most one entry at the join
we get $2d-3\ge d+1$ alternating entries marked by the first factor.

For odd $d$ we use a cyclic count. Call a row good if it serves
all prescribed planes and its mark belongs to the prescription.
In any cyclically ordered list count the parity changes between
successive good indices, ignoring other indices. This count is
even, is zero for fewer than two good indices, and cannot decrease
when more entries are inserted. A count of at least $q>0$ gives
at least $q$ alternating good indices in increasing linear order,
by taking one entry from each run.

At every missing plane we can double any positive even lower
bound $q$ for the count after the step. Indeed all $m$-term cyclic
windows of the current $2m+2$ rows are admissible choices for that
step. If each window has at least $q$ changes cyclically, each has
at least $q-1$ internally in its traversal order. Each such internal
change is a change between successive good rows of the current list
and is counted by at most $m-1$ windows. Hence the current count
is at least
\[
 \frac{(2m+2)(q-1)}{m-1}>2(q-1),
\]
so it is at least $2q$. At a prescribed plane a lower bound after
the step persists by inclusion. We apply these observations backwards
through the filtering procedure.

In the final $d+1=b-2$ entries we can discard residues $0,3$ and
still have only good entries left. Removing two entries loses at
most four cyclic changes, giving a lower bound $d-3$. For $d\ge7$
one missing plane therefore gives at least $2(d-3)\ge d+1$ changes.
For $d=3$, every four consecutive residues modulo six contain one
of the pairs $1,2$ or $4,5$, giving two changes and hence at least
four before filtering. For $d=5$ the bound of two changes suffices
if at least two planes are missing. If just one is missing and
$r\ge2$, its mark occurs in only one of the two residue classes,
by the even-index choice of mark $1$ on the planar list. Thus
deleting just that class suffices, leaving at least four changes
and giving at least eight before filtering. If $d=5$ and $r=1$
with no prescribed plane, simply delete the three reserved rows
from the initial fourteen, leaving at least eight changes.
In every case $d+1$ alternating good indices suffice.

Finally any illuminating list for the first factor has at least
$d+1$ entries by positive spanning. Each additional planar factor
at least doubles the minimum and adds one. Take a nonzero form on
that plane vanishing on one row. The rows on each strict side must
illuminate the preceding product by considering opposite support
points in the new factor, and both sides omit the chosen row.
This gives the matching lower bound for even $d$ and completes
the proof of Theorem~\ref{thm:mixed}.

\subsection{Using the lists on a laminar family}

\begin{corollary}\label{cor:grouped}
Partition the factors of a Cartesian product of convex bodies,
each containing zero in its interior, into groups. Suppose group
$G$ has a marked list of size $m_G$. Intersect the product with
additional convex body constraints on laminar sets of whole groups.
For each such set take one convex body containing zero in its
interior, with membership depending only on the gauges of the
individual factors in that set. Assume that setting any nonzero
factor there to zero sends the point into the interior of this
constraint. The illumination number of the intersection is at
most $\prod_G m_G$. In particular one can use the lengths of
Theorem~\ref{thm:mixed} for groups of its indicated types.
\end{corollary}

\begin{proof}
Use the inclusion tree of the laminar family, adding all single
groups as leaves and the full set as root if needed. At each leaf
order the factors with the marked factor first. At every internal
node order the children by putting first the child marked by
Lemma~\ref{lem:laminar-cycle} on the tuple of their labels. Each
child label specifies one row per leaf below it. Use arbitrary
fixed orders for the remaining positions and concatenate the
ordered child lists in this order. Every leaf has at least two
labels since its list illuminates a positive-dimensional body.

For a point of the intersection choose a row at each nonzero
leaf serving the radial normalizations of all its nonzero factors
and marked at such a factor. Here the radial normalization of
$y\ne0$ in a factor of gauge $\rho$ is $y/\rho(y)$. At an internal
node with nonzero restriction fix one successful label in every
nonzero child and leave zero children free. The proper subbox in
Lemma~\ref{lem:laminar-cycle} gives a tuple marked at a nonzero
child. By induction every node with nonzero restriction now starts
with a nonzero factor, and every nonzero factor moves in a direction
illuminating its radial normalization.

Use all tuples of leaf labels, multiplying successive factor
directions in their resulting orders by $1,\eta,\eta^2,\ldots$.
If these lists fail for arbitrarily small $\eta>0$, take missed
points converging to a point of the intersection as $\eta\to0$.
Choose the tuple just described at the limit. Along a subsequence
one fixed constraint fails to admit entry in its projected direction
at the missed points, since there are finitely many constraints and
one may shorten steps. Take convergent unit supporting forms there
pairing nonnegatively with this direction. The limit supports the
same constraint at the limit point.

For an individual factor constraint this contradicts illumination
after dividing by its scale. For a node constraint the limiting
restriction is nonzero since zero is interior. Its first factor
is therefore nonzero. The limiting support on that factor takes
a strictly positive value at its entry, by testing the point with
the entry set to zero. Replacing the entry by any vector of the
same gauge is allowed, so this component supports the factor body
at the radial normalization. Dividing by the scale of this first
factor and passing to the limit gives a strictly negative pairing,
again a contradiction.
\end{proof}

\subsection{A limitation of signed moment lists}

\begin{proposition}\label{prop:moment-limit}
For odd $d\ge3$ in Theorem~\ref{thm:mixed}, suppose the directions
in the $d$-dimensional factor are nonzero multiples of
\[
 (1,t,\ldots,t^{d-1}),\qquad t\in\R .
\]
Allow arbitrary real parameters and arbitrary directions in all
planar factors. Even ordinary illumination of the product requires
at least $(d+3)2^r-2$ rows of this form.
\end{proposition}

\begin{proof}
By openness of illumination for a finite list we can perturb the
parameters to be distinct, keeping the signs of the multipliers.
Fix an open semicircle in each planar factor. The rows in all
these semicircles must positively span the first space, by varying
the first supporting form. Their convex hull in that space contains
the origin, so by Carath\'eodory's theorem there is a positive dependence
on a sublist of at most $d+1$ vectors. Vandermonde independence forces
exactly $d+1$. In increasing parameter order the dependence of the
unsigned moment vectors has alternating signs by the cofactor formula.
Hence the signs of the multipliers on these $d+1$ rows alternate.

Each of the two sign classes thus meets every tuple of open
semicircles at least $q=(d+1)/2$ times. Such a list on $r$ planes
needs at least $(q+1)2^r-1$ rows. Indeed the empty tuple needs $q$
rows. At each additional plane choose opposite open semicircles
whose boundaries contain the direction of one row. The two disjoint
sublists must each meet every preceding tuple at least $q$ times,
and both omit that row. This proves the bound by induction.
Adding the two classes gives the claim.
\end{proof}

This establishes optimality within the indicated class of lists.
For odd $d$ and $r>1$ the argument leaves open whether different
first-factor directions can lower the count.

\part{Bodies that contain half of the cube}\label{part:half}

\section{Supporting inequalities and free signs}\label{sec:test}

Let $Q=[-1,1]^n$. In this part $K$ is an arbitrary convex body with $K\subseteq Q$ that contains a translate of $\frac12Q$ lying in the
interior of $Q$. It need not have any symmetry. We give a test for perturbing one direction per sign vector. If the perturbed directions fail,
there are simultaneous supporting inequalities for every signing of a set of coordinates, at the same contact with outer
faces.

Throughout this part our half-scale hypothesis is
\begin{equation}\label{eq:half}
 z+\tfrac12 Q\subseteq K\subseteq Q,\qquad
 \|z\|_\infty<\tfrac12 .
\end{equation}
For a sign vector $w\in\{-1,1\}^n$ write $v_w=z-\tfrac12 w$.
For $x\in K$, call $w$ nearest to $x$ if $w_i x_i\ge0$ in every coordinate.
Then $x+v_w\in z+\tfrac12 Q$. If a larger concentric inner cube
about $z$ were available, this step would already enter the interior.
At the half scale some supports can give equality. We seek a real table
$c(w,i)$ such that, for all sufficiently small $\epsilon>0$, the
$2^n$ directions with entries
\begin{equation}\label{eq:directions}
 (z_i-\tfrac12 w_i)(1+\epsilon c(w,i))
\end{equation}
illuminate $K$. We give sufficient conditions for this conclusion.
We have no statement about the case of equality in this part.

For a nonempty set $P$ of coordinates with prescribed signs
$\sigma_i$ put
\[
 F(P)=\{y\in K:y_i=\sigma_i\ (i\in P)\},\qquad
 D_P(y)=\max_{i\in P}(1-\sigma_i y_i).
\]
We consider signed $P$ with $F(P)\ne\varnothing$ and call this set
a contact. The signs are implicit in $P$. Define $B(P)$ to be the
set of $j\notin P$ for which $|y_j|\le C D_P(y)$ on $K$ for some
finite $C$ depending on $j,P$. Thus these coordinates vanish on the
whole contact. Put $B(\varnothing)=\varnothing$.

For disjoint nonempty $P,J$ and a sign $w$ extending $\sigma$, a
\emph{slope test} is a pair of probability vectors $p,q$ on $P,J$
respectively satisfying
\begin{equation}\label{eq:slope}
 \sum_{j\in J}\frac{q_j(-w_j)y_j}{.5-w_j z_j}
 \ \le\
 \sum_{i\in P}\frac{p_i(1-\sigma_i y_i)}{.5-\sigma_i z_i}
 \qquad(y\in K).
\end{equation}
All denominators are positive by \eqref{eq:half}. We extend the
vectors by zero to other coordinates. We call a slope test bad
for $c$ at $w$ when
\begin{equation}\label{eq:bad}
 \sum_{i\in P}p_i c(w,i)\le\sum_{j\in J}q_j c(w,j).
\end{equation}

\begin{definition}
A \emph{full obstruction} for $c$ consists of a signed contact $P$,
the nonempty set $J=B(P)$, and fixed signs off $J$ extending $\sigma$,
such that every completion $w$ on $J$ admits a bad slope test.
The distributions may depend on the completion. A table \emph{passes
the full test} if it has no full obstruction.
\end{definition}

\begin{theorem}\label{thm:full}
Under \eqref{eq:half}, if the list in \eqref{eq:directions} fails to illuminate $K$ for arbitrarily
small positive $\epsilon$, there is a full obstruction. In fact there
are $P$, a set $Z$ disjoint from $P$ containing $B(P)$, a point
$x\in F(P)$ vanishing on $Z$, and fixed signs off $Z$ such that
every completion on $Z$ is nearest to $x$ and has a bad slope test
with $J=Z$. One may shrink $Z$ to $B(P)$, fixing the removed signs.
In particular a passing table implies $I(K)\le2^n$.
\end{theorem}

\begin{proof}
A nonzero support $u$ at $x$ satisfies $u\cdot x=h_K(u)$, where
$h_K(u)=\max_{y\in K}u\cdot y$. A direction illuminates $x$ exactly
when it has strictly negative product with every such support.
For the nontrivial implication separate the open interior of $K$
from a positive ray at $x$ missing it.

Take $\epsilon_m\downarrow0$ with missed points $x_m$ tending to
$x\in\partial K$ after passage to a subsequence. Pass to a further
subsequence on which the ratios of $1-|x_{m,i}|$ and $|x_{m,i}|$
to $\epsilon_m$ have limits in $[0,\infty]$ for every $i$. Let $P$
be the indices for which the first limit is finite and $Z$ those for
which the second is finite. The sets are disjoint. Off $Z$ fix a
nearest sign of $x_m$ on a subsequence and on $Z$ use arbitrary signs.
All resulting signs $w$ are nearest to $x$.

For each completion, let $b_i=(v_w)_i c(w,i)$. Take a Euclidean unit
support $u_m$ at $x_m$ with $u_m\cdot(v_w+\epsilon_m b)\ge0$.
We can assume the supports converge to a unit support $u$ at $x$
simultaneously for the finitely many completions. Since
$x+v_w\in K$, we have $u\cdot v_w=0$. By the inner inclusion,
\[
 -O(\epsilon_m)\le -\epsilon_m u_m\cdot b
 \le u_m\cdot v_w
 \le L_m:=u_m\cdot(x_m-\tfrac12 w)-\tfrac12\|u_m\|_1 .
\]
A nonzero entry of $u_m$ with sign $w_i$ contributes
$-|u_{m,i}|(1-w_i x_{m,i})$ to $L_m$. One with opposite sign
contributes $-|u_{m,i}|w_i x_{m,i}$. Positive terms occur only on
$Z$ and total $O(\epsilon_m)$. Thus the nonzero entries of $u$ can
only be aligned entries on $P$ and opposite entries on $Z$, since
each other loss per unit magnitude divided by $\epsilon_m$ tends to
infinity. The identity $u\cdot v_w=0$ now reads
\[
 \sum_{i\in P}|u_i|(.5-w_i z_i)
 =\sum_{j\in Z}|u_j|(.5-w_j z_j)>0 .
\]
Both sets are nonempty. In particular $x\in F(P)$ with $\sigma=w|_P$,
$x_j=0$ on $Z$, and $B(P)\subseteq Z$ by the linear bounds at $x_m$.

For each nonzero limiting entry the summand in $L_m$ equals
$u_{m,i}(x_{m,i}-x_i)$ for large $m$. Replacing $u_{m,i}$ by $u_i$
costs $o(\epsilon_m)$ since these displacements are $O(\epsilon_m)$.
The other entries together add at most $o(\epsilon_m)$, since all
positive terms among them are on $Z$ with coefficients tending to zero.
Hence
\[
 L_m\le u\cdot(x_m-x)+o(\epsilon_m)\le o(\epsilon_m)
\]
by support at $x$. We conclude $u\cdot b\ge0$. Normalize the two
displayed positive masses by their common sum to obtain $p,q$.
The inequality $u\cdot(y-x)\le0$ is \eqref{eq:slope}, and
$u\cdot b\ge0$ gives \eqref{eq:bad}.

It remains to keep exactly the linearly forced signs free.
Write $J$ for the current free set, initially $Z$. If
$W=J\setminus B(P)$ is nonempty, there are $y_m\in K$ with
\[
 M_m=\max_{j\in W}|y_{m,j}|>0,\qquad D_P(y_m)/M_m\longrightarrow0 .
\]
Otherwise every member of $W$ would lie in $B(P)$. Pass to a limit
$t$ of $(y_{m,j}/M_m)_{j\in W}$, with $\|t\|_\infty=1$.
Fix $w_j$ opposite the sign of $t_j$ on its nonzero coordinates.
For each surviving completion use its fixed distributions, divide
\eqref{eq:slope} at $y_m$ by $M_m$ and take the limit. All contributions
of $B(P)$ vanish by their linear bounds, as does the right side.
The remaining terms have nonnegative limits. Thus $q$ vanishes on the
support of $t$ for every surviving completion. Removing those indices
from $J$ preserves both inequalities. This process terminates with
$J=B(P)$, which must be nonempty since $q$ has total mass one.
\end{proof}

The last reduction works for any family of bad tests over a free set
containing $B(P)$, without any nearest-sign requirement. For a
coordinate projection $K_A$ onto indices $A$ and $P\subseteq A$ the
forced set in the projection is $B_A(P)=B(P)\cap A$, since the
defining inequalities involve only the coordinates being retained.

\begin{corollary}\label{cor:order}
Draw an arrow $i\to j$ whenever $i\in P$ and $j\in B(P)$ for some
signed contact. If this directed graph is acyclic, $I(K)\le2^n$.
\end{corollary}
\begin{proof}
Use coefficients independent of $w$ and strictly decreasing along
arrows. Every entry on $P$ then exceeds every entry on $B(P)$,
contradicting \eqref{eq:bad} in a full obstruction.
\end{proof}

\begin{corollary}\label{cor:parity}
Suppose $|B(P)|\le1$ at every signed contact. Order the coordinates
so that whenever $B(P)=\{j\}$, there are no two tests
\eqref{eq:slope} on $P,\{j\}$ with opposite signs at $j$ whose
two $p$ supports lie strictly on opposite sides of $j$ in this order.
Then a table passes the full test. In particular this holds if the
two supports always intersect.
\end{corollary}
\begin{proof}
Number coordinates in that order. Put $c(w,i)=R^i$ when
$\prod_l w_l=1$, and $R^{n+1-i}$ otherwise, where $R>1$.
If full obstructions exist for arbitrarily large $R$, pass to a
sequence tending to infinity with signed $P$, $j$ and the outside
signs fixed. The two completions have opposite parity. For positive
parity \eqref{eq:bad} gives $p_i\le R^{j-i}$ when $i>j$, and for
negative parity it gives $p_i\le R^{i-j}$ when $i<j$. Take limits
of both distributions on a subsequence. The slope inequalities
persist by closedness. The supports lie respectively strictly
before and after $j$, which is impossible.
\end{proof}

\section{Selecting a coordinate projection by the signs}\label{sec:select}

Assume \eqref{eq:half}. For a nonempty coordinate set $A$ write
$K_A$ for the coordinate projection of $K$, with inner center $z_A$,
and $B_A(P)$ for the forced set in that projection. For $P\subseteq A$
the contact condition is the same in $K_A$ and $K$, and
\[
 B_A(P)=A\cap B(P).
\]
Indeed all the defining inequalities involve only the retained
coordinates. The same observation applies to \eqref{eq:slope} when
$p,q$ are supported in $A$.

\subsection{Keeping a full set of choices in the projection}

Consider only signed contacts $P$ for which $Z=B(P)$ is nonempty and
\eqref{eq:slope} with $J=Z$ is possible for every signing of $Z$.
Write $H(P)\subseteq P$ for the union of the supports of $p$ over
all these choices and all such slope tests. In the next lemma it
always suffices to replace $H(P)$ by $P$.

\begin{lemma}\label{lem:select-projection}
Assign to each full label $w$ a nonempty set $A(w)$ of coordinates.
Suppose each projected body $K_A$ arising in this way has a table
$d_A$ passing the full test. For every contact under consideration
and any fixed signs off $Z$ extending the prescribed signs on $P$,
suppose there is a single $A$ containing $H(P)$ such that every
signing of $A\cap Z$ extends to a label with those fixed signs and
$A(w)=A$. Then $K$ has a table passing the full test.
\end{lemma}

\begin{proof}
For small $\eta>0$ use the table
\[
 c(w,i)=
 \begin{cases}
   1+\eta d_A(w_A,i)&i\in A,\\
   0&i\notin A,
 \end{cases}
 \qquad A=A(w).
\]
If full obstructions exist along $\eta\downarrow0$, pass to a
subsequence fixing $P,Z$ and the signs off $Z$. Choose $A$ as in
the statement, and for each signing of $A\cap Z$ choose one of the
promised full labels. For the finitely many labels so chosen pass
simultaneously to limits of the witnessing probability vectors.

In \eqref{eq:bad} the contribution from the constant part on the left
is one since $H(P)\subseteq A$, and on the right it is $q(A)\le1$.
Thus the limiting $q$ is supported on $A\cap Z$, which is necessarily
nonempty. Even before taking limits we have
\[
 \sum_{i\in A} p_i d_A(w_A,i)\le \sum_{i\in A} q_i d_A(w_A,i).
\]
This persists in the limit, as does \eqref{eq:slope}. Both distributions
now live in $A$. Hence, with $P'=P\cap A$, we have a projected bad
test for every signing of $A\cap Z$, with common signs on $A\setminus Z$.
Here $P'$ is nonempty because it supports $p$.

If $P\subseteq A$ this is already a full obstruction. In general
$B_A(P')\subseteq A\cap Z$ since $P'\subseteq P$. We can shrink the
free set to $B_A(P')$ by the same argument as in
Theorem~\ref{thm:full}. Indeed, if the remaining indices outside
$B_A(P')$ form a nonempty set $R$, take $y\in K_A$ along a sequence
with $M=\max_{j\in R}|y_j|>0$ and $D_{P'}(y)/M\to0$. Some such
sequence exists by the definition of $B_A(P')$. Pass to a limit of
$y_R/M$ and fix signs opposite that limit on its nonzero entries.
Dividing \eqref{eq:slope} by $M$ shows that $q$ vanishes on these
entries for every remaining completion, since the terms from
$B_A(P')$ tend to zero and all other limiting terms on the left are
nonnegative. Keep the chosen signs fixed and repeat. As $q$ remains
a probability this gives a full obstruction in the projection,
a contradiction.
\end{proof}

\subsection{Mutual constraints along graph edges}

Let $G$ be a simple graph on the coordinates.

We use the independent sets $A(w)$ of Lemma~\ref{lem:sign-recursion}.

\begin{theorem}\label{thm:graph}
Suppose for each edge $ij$ there is a finite constant $C$ such that
\[
 |y_i|\le C(1-|y_j|),\qquad |y_j|\le C(1-|y_i|)\qquad(y\in K).
\]
If the projections indexed by the possible outputs of
Lemma~\ref{lem:sign-recursion} have tables passing the full test,
then so does $K$, and $I(K)\le2^n$.
\end{theorem}

\begin{proof}
Every contact $P$ is independent, and $N(P)\subseteq B(P)$.
Apply Lemmas~\ref{lem:sign-recursion} and~\ref{lem:select-projection},
then Theorem~\ref{thm:full}.
\end{proof}

For a single edge the two possible projections delete one or the
other endpoint. For general graphs one may, for example, apply
Corollary~\ref{cor:parity} separately in each projection. The relevant
parity is then the product of the signs on the selected set.

\begin{corollary}\label{cor:graph-body}
Under \eqref{eq:half}, suppose $K$ satisfies $|y_i|+|y_j|\le1$
on every edge and contains every signed indicator of an independent
set, meaning the vector with arbitrary signs on that set and zeros
elsewhere. Then $I(K)\le2^n$.
\end{corollary}

\begin{proof}
For independent $A$ the projection contains every vertex of its cube,
so it is that cube. Its forced sets are empty, and every table
passes. Apply Theorem~\ref{thm:graph}.
\end{proof}

More generally $B(P)=N(P)$ at every contact suffices under the
edge bounds of Theorem~\ref{thm:graph}. Indeed every projected
contact with $P\subseteq A$ then has $B_A(P)=\varnothing$.
For example, it suffices that each coordinate outside $P\cup N(P)$
be nonzero somewhere on $F(P)$.

\subsection{Choosing between two groups}

\begin{proposition}\label{prop:group-split}
Take two disjoint nonempty groups $C,D$ of coordinates. Suppose
the two projections deleting $C$ and deleting $D$ each have a table
passing the full test. At every contact under consideration, suppose
that if $H(P)$ meets either group, then it misses the other group
and $B(P)$ meets that other group. Then $K$ passes the full test
for some table and $I(K)\le2^n$.
\end{proposition}

\begin{proof}
Drop $C$ if the product of the signs on $C\cup D$ is positive and
drop $D$ otherwise. Let $A(w)$ consist of the retained coordinates.
If $H(P)$ meets one group, drop the opposite group by using a free
sign there to set the parity. If it meets neither, drop any group
containing a free sign, or follow the fixed parity if both groups
are fixed. Thus every free signing on the retained set extends with
the same choice of group. Apply Lemma~\ref{lem:select-projection}
and Theorem~\ref{thm:full}.
\end{proof}

For example, draw an arrow $i\to j$ when
$|y_j|\le L(1-|y_i|)$ on $K$ for some finite $L$. A directed
four-cycle allows the reduction to the two projections deleting
opposite vertices. Put alternate vertices in $C$ and $D$. Every pair
across the split has an arrow, so cannot lie together in $P$,
and each vertex forces a coordinate of the opposite group to zero.

For a concrete example take $n=5$ and impose on $Q$ the inequalities
\[
 |y_i|+\tfrac12|y_{i+1}|+\tfrac12|y_5|\le1
 \qquad (i=1,2,3,4,\ \text{indices cyclic on the first four}).
\]
This body contains $\tfrac12 Q$. Each endpoint among the first four
forces its successor and coordinate $5$ to vanish. No pair forces
each other, since the predecessor and opposite vertex can separately
take value $.5$ at that endpoint, and at $y_5=1$ any one other
coordinate can take value $.5$. In either projection deleting
opposite vertices, setting the deleted coordinates to zero suffices.
The projected half cube lies in the interior, so no slope test on
a nonempty forced set is possible. Indeed \eqref{eq:slope} would
be tight both at a contact point $x$ and at $x+v_w$ in the inner
cube, using a nearest $w$ with the specified free signs.

For an example depending on the endpoint signs, intersect $Q$ in
dimension three with
\[
 \begin{gathered}
  y_1+|y_2|\le1,\qquad -y_1+|y_3|\le1,\\
  |y_2|+\tfrac12|y_1|\le1,\qquad |y_3|+\tfrac12|y_1|\le1 .
 \end{gathered}
\]
The centered half cube is present. An endpoint in $\{2,3\}$ forces
coordinate $1$ to vanish. At the positive endpoint in $1$ only
coordinate $2$ must vanish, and at the negative endpoint only
coordinate $3$ must vanish. The groups $\{1\}$ and $\{2,3\}$ qualify,
and both projections are full cubes.

\section{Tests with binary matrices}\label{sec:matrices}

\subsection{A criterion using the support of a binary vector}

Assume \eqref{eq:half}. For a signed contact $P$ put $Z=B(P)$.
We consider pairs of probability vectors $p,q$ on $P,Z$ satisfying
\eqref{eq:slope}, with any label $w$ extending the prescribed signs
on $P$. No test is needed when $Z$ is empty. Extend $p,q$ by zero
to all coordinates, writing $p(V)=\sum_{i\in V}p_i$ and likewise for
other sets.

Use any partition $U,V$. Let $M$ be a matrix over $\F_2$ with rows
indexed by $V$ and columns by all coordinates, with the identity in
the columns indexed by $V$. For sets of rows $A$ and columns $D$ write
$M[A,D]$ for the corresponding submatrix. Define the subspace
\[
 \mathcal C(P)=\operatorname{im} M[P\cap V,Z\cap U]
       \subseteq\F_2^{P\cap V}.
\]

\begin{theorem}\label{thm:leaf-space}
Suppose that at every such contact each test satisfies both of the
following implications.
\begin{enumerate}
\item If $p(V)=0$, then $q(V)>0$.
\item If $p(V)>0$, then $\mathcal C(P)$ contains a nonzero vector
supported in $V\cap\operatorname{supp}(p)$.
\end{enumerate}
Then $I(K)\le2^n$.
\end{theorem}

\begin{proof}
Write $w_i=(-1)^{b_i}$ with $b_i\in\F_2$. Use coefficients $c(w,i)=0$
on $U$. On $V$ take $c(w,j)=R$ when $(Mb)_j=0$, and $-1$ otherwise.
Call the former coordinates high. Suppose there are full obstructions
of Theorem~\ref{thm:full} for arbitrarily large $R$. Along a sequence
$R\to\infty$ fix $P$, its signs, $Z$ and the signs off $Z$ by passage
to a subsequence. For every completion on $Z$ there must be a test
satisfying \eqref{eq:bad}.

Choose a single completion as follows. On $Z\cap U$ maximize the
number of high coordinates in $P\cap V$. On $Z\cap V$ make all
coordinates low, which preserves the preceding choices by the
identity block. The high subset $A$ of $P\cap V$ meets the support
of every nonzero vector in $\mathcal C(P)$. Indeed changing the free
$U$ bits by a preimage reverses precisely the parities in that support
among the coordinates of $P\cap V$. If all were low this would improve
the maximum.

For this label \eqref{eq:bad} becomes
\[
 (R+1)p(A)+q(V)\le p(V).
\]
Take a convergent subsequence of the distributions. The slope
inequalities are closed, and the limit has $p(A)=0$. If $p(V)>0$
this contradicts the second implication. Otherwise $q(V)=0$ as well,
contrary to the first. Thus a sufficiently large $R$ gives a passing
table and Theorem~\ref{thm:full} applies.
\end{proof}

\paragraph{Checking facets.}
For a polytope it suffices to check the two implications on individual
facet normals at $x\in F(P)$ paired to zero with a nearest direction
$v_w=z-\tfrac12 w$, with coefficients supported on $P\cup Z$,
aligned with $\sigma$ on $P$ and opposite to $w$ on $Z$ wherever
nonzero. Normalize their two masses as in \eqref{eq:slope}.

Indeed a slope test defines a nonzero supporting form at every
$x\in F(P)$, since $x$ vanishes on $Z$. We can change the unused
signs of the test to make $w$ nearest to $x$ without affecting
\eqref{eq:slope} or the two implications. The form pairs to zero with
$v_w$ and is a nonnegative combination of active facet normals.
Every contributing normal pairs nonpositively with $v_w$, since
$x+v_w$ belongs to the inner cube. Thus each of them pairs to zero
and supports the inner cube at this same point. Their nonzero signs
therefore agree wherever they overlap, so no coordinate cancels.
They too are supported on $P\cup Z$. In particular if $p(V)>0$,
some contributing facet has positive $p$ mass on $V$ and gives a
suitable vector. If $p(V)=0$, every contributing facet has positive
$q$ mass on $V$.

For the weighted stars \eqref{eq:weighted-body} use $z=0$ and take the column of $M$
at center $i$ to be the indicator of $L_i$. Outer cube bounds never
pair to zero with a nearest direction where active. For a tied
linear inequality from a weighted row, every coordinate of the row
must be an endpoint or zero. If the center is at an endpoint,
all its leaves are zero, giving $p(V)=0$ and $q(V)=1$. Otherwise
the center is zero and all its leaves are at endpoints because the
weights are positive and sum to one. The center column itself gives
the required vector. The same test permits further linear cuts
containing the half cube whenever the new tied facets also obey the
two implications.

\subsection{Prescribing several signs simultaneously}

Here is another use of a binary matrix. Partition the coordinates
into $S,T$, and take a matrix $M$ over $\F_2$ with rows on $S$ and
columns on $T$. We use the condition
\begin{equation}\label{eq:weight-rank}
 \operatorname{rank} M[P\cap S,B(P)\cap T]=|P\cap S|
 \qquad\text{at every signed contact }P.
\end{equation}
The condition is automatic when there are no rows. Say that a slope
test meets $S$ when $p(S)+q(S)>0$.

\begin{theorem}\label{thm:weight-rank}
Suppose \eqref{eq:weight-rank} holds. If every slope test with
$J=B(P)$ meets $S$, then $I(K)\le2^n$. More generally, the conclusion
holds if there is a fixed order of $T$ in which the last nonzero
entry of $p-q$ is positive for every such test avoiding $S$.
\end{theorem}

\begin{proof}
Give label $w$, with binary vector $b$ as above, the coefficients
\[
 c_0(w,i)=
 \begin{cases}
 (-1)^{b_i+(M b_T)_i}&i\in S,\\
 0&i\in T .
 \end{cases}
\]
In a putative full obstruction, fix the signs on $T$ outside
$B(P)$ as given. By \eqref{eq:weight-rank} choose the signs on
$B(P)\cap T$ to make every coefficient on $P\cap S$ equal to one.
Next choose the signs on $B(P)\cap S$ to make their coefficients
minus one. At this completion the difference of the left and right
sides of \eqref{eq:bad} for $c_0$ is $p(S)+q(S)$, proving the first
assertion by Theorem~\ref{thm:full}.

For the second assertion consider the set of all vectors $p-q$
on $T$ from tests avoiding $S$. It is compact because the signed
contacts and labels are finite in number and the slope inequalities
are closed on products of probability simplices. If it is empty we
are done. Otherwise its convex hull misses zero. Indeed in every
finite convex combination the last coordinate used by a term of
positive weight is positive in the combination. Strict separation
gives a vector $d$ on $T$ such that $p\cdot d>q\cdot d$ on this set.

Extend $d$ by zero and take $c(w,i)=c_0(w,i)+\eta d_i$.
If full obstructions existed for arbitrarily small $\eta>0$,
fix a signed contact and the prescribed signs on a subsequence,
and use the same completion as above. Then
\[
  p(S)+q(S)+\eta(p-q)\cdot d\le0 .
\]
Pass to limits of the distributions as $\eta\to0$. The limiting
test avoids $S$, and $(p-q)\cdot d\le0$ persists since it held even
before taking limits. This contradicts the choice of $d$.
\end{proof}

\paragraph{Example.}
One way to get \eqref{eq:weight-rank} is to associate to each
$i\in S$ a distinct $t_i\in T$ such that
$|y_{t_i}|\le C_i(1-|y_i|)$ throughout $K$. The row at $i$ can then
use just column $t_i$. Simultaneous prescriptions can also work
without distinct columns. In dimension five let $K$ be the intersection
of $Q$ with
\[
 \begin{aligned}
 |y_1|+|y_4|&\le1, & |y_2|+|y_5|&\le1,\\
 |y_3|+\tfrac12(|y_4|+|y_5|)&\le1,
 & \tfrac12(|y_1|+|y_2|+|y_3|)&\le1 .
 \end{aligned}
\]
This contains $\tfrac12 Q$. Use $S=\{1,2,3\}$ and $T=\{4,5\}$,
with rows $(1,0),(0,1),(1,1)$ respectively. Any signed pair of
coordinates of $S$ can be at endpoints together, by setting all
others to zero. No triple can. At each such pair both $T$ coordinates
are linearly forced to zero. For a single member of $S$, at least the
coordinates indicated by its row are linearly forced. Thus
\eqref{eq:weight-rank} holds, though no choice of just one column
per row works at all pairs. Every slope test meets $S$, since the
projection onto $T$ is the full square and a test avoiding $S$ would
violate \eqref{eq:slope} at a vertex of that square matching $\sigma$
on the support of $p$ and $-w$ on the support of $q$.

\section{Combining a binary matrix with a projected test}\label{sec:lift}

We give a variant of the matrix rule of Section~\ref{sec:matrices}.
It uses the geometry of a projected contact to choose signs before
applying the test on that projection.

Let $S,T$ partition the coordinates, with $T$ not empty. For each signed contact $P$ put
\[
 U=P\cap S,\quad H=P\cap T,\quad R=B(H)\cap T,\quad
 V=(B(P)\cap T)\setminus R.
\]
The signs on $H$ are inherited, and $B(\varnothing)=\varnothing$.
Then $R=B_T(H)\subseteq B(P)\cap T$ by the defining linear bound.
Call a signing on $V$ admissible if for every signing on $R$, every
test \eqref{eq:slope} on $H,R\cup V$ has $q(V)=0$. In particular all
signings are admissible when $H$ or $V$ is empty.

For $H\ne\varnothing$ one can produce admissible signings by the
reduction in Theorem~\ref{thm:full} on $K_T$. Start with $R\cup V$
as the free set. At each step fix signs on the support of a normalized
limit on the remaining coordinates outside $R$. The proof uses only
the slope inequality to force each corresponding weight to vanish.
Thus the resulting signs work for every choice on $R$.
In particular if a point of the projected contact has all its $V$
coordinates nonzero, taking their opposite signs works in one step.

\begin{theorem}\label{thm:lift}
Suppose $K_T$ has a table passing the full test. Let $M$ be a binary
matrix on $S$ by $T$ and write $w_i=(-1)^{b_i}$.
Suppose that at every signed contact
\begin{equation}\label{eq:lift-condition}
 M[U,R]=0,\qquad
 \{M[U,V]b_V:w_V\text{ admissible}\}=\F_2^U .
\end{equation}
Then $K$ has a table passing the full test.
\end{theorem}

\begin{proof}
Let $d$ pass on $K_T$ and for $\eta>0$ set
\[
 c(w,i)=
 \begin{cases}
 (-1)^{b_i+(Mb_T)_i}& i\in S,\\
 \eta d(w_T,i)&i\in T.
 \end{cases}
\]
If there were full obstructions for arbitrarily small $\eta$, take a
sequence decreasing to zero and fix the signed contact and signs off
$B(P)$ on a subsequence. Choose one admissible signing on $V$ to
make all coefficients on $U$ equal to one by
\eqref{eq:lift-condition}. It works for every completion on $R$.
For each such completion choose the signs on $B(P)\cap S$ to put
all their coefficients at minus one. The difference of the two
averages in \eqref{eq:bad}, left minus right, is then
\[
 p(S)+q(S)+\eta\left(\sum_{i\in T}p_i d(w_T,i)
                    -\sum_{j\in T}q_j d(w_T,j)\right).
\]
Take limits of the distributions simultaneously for these finitely
many signings. The primary term is nonnegative, hence vanishes in
the limit, and the parenthesis is already nonpositive before taking
limits. The slope inequalities are closed. Thus $p$ is supported
on $H$ and $q$ on $R\cup V$, so $H$ is nonempty. Admissibility gives
$q(V)=0$, forcing $R$ nonempty too. All the inequalities now project
to $K_T$ and give a full obstruction on $H,R$ with fixed signs off
$R$ in $T$, contrary to the choice of $d$.
\end{proof}

If $d$ depends on the label only through its parity, there is a
second option at contacts with $U,H$ both nonempty. The zero block
in \eqref{eq:lift-condition} may be dropped if its image condition
holds after appending a row of ones to $M[U,V]$, with target space
$\F_2^U\times\F_2$. Indeed for each signing on $R$ choose an
admissible signing on $V$ giving the required values on $U$ and one
prescribed parity on $V$. After the limit all $V$ weights vanish,
so replace those signs by one fixed reference pattern of that parity.
This preserves both the slope inequalities and the secondary table.
It gives the same contradiction.

\subsection{An example with opposite signs}
In four coordinates $i,g,a,b$ intersect the cube with
\[
 |y_i|+(|y_a|+|y_b|)/2\le1,\qquad
 |y_g|+|y_a-y_b|/2\le1.
\]
The centered half cube is present. Take $S=\{i\}$, $T=\{g,a,b\}$
and use only column $a$ in the single binary row. At a contact
containing $i$, both $a,b$ vanish linearly. Then $H$ is empty or
$\{g\}$ and $R$ is empty. If $H=\{g\}$ we have $V=\{a,b\}$ and
the projected contact admits $y_a=y_b=1$ and $y_a=y_b=-1$, by
taking $y_i=0$. Thus both equal signings are admissible. If $H$ is
empty all signings work. This proves \eqref{eq:lift-condition}, which
is automatic at contacts missing $i$.

In $K_T$ the only possible nonempty forced set is $\{g\}$, when
$a,b$ are fixed at opposite endpoints. In fact all other feasible
signed contacts extend to cube vertices by setting $a,b$ equal
and choosing the sign of $g$ as needed. In the opposite case
$1-|y_a-y_b|/2$ is bounded by the maximum of the two prescribed
depths. Giving $a,b$ weight one and $g$ weight zero therefore passes
the projected test.

At $y_i=y_g=1$, $y_a=y_b=0$, the witnesses with $p_g=1$ and
$q_a=q_b=1/2$ exist for both opposite signings of $a,b$, by the
second cut. They avoid $S$ but have $q$ entirely outside $R$.
The reverse test with $p_a=p_b=1/2$ and $q_g=1$ occurs at
$y_a=1,y_b=-1,y_i=y_g=0$. No single ordering on $T$ puts the
last nonzero entry of $p-q$ on the positive side in both tests.
The choice of admissible signs is what allows the projection
argument for this split.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}